\pdfoutput=1
\pdftrailerid{}
\documentclass[11pt]{article}

\usepackage[margin=0.95in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{lmodern}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xcolor}
\usepackage[obeyspaces]{url}
\usepackage[expansion=false]{microtype}
\usepackage[colorlinks=true,linkcolor=black,citecolor=blue,urlcolor=blue]{hyperref}

\DeclareUrlCommand\code{\urlstyle{tt}}
\makeatletter
\g@addto@macro\UrlBreaks{\do\_\do\.}
\makeatother

\hypersetup{
  pdftitle={Sharp Microcausality Bounds for Squared Dispersion Relations with Branched Roots},
  pdfauthor={Whetstone Math},
  pdfcreator={},
  pdfproducer={},
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\D}{\mathbb{D}}
\newcommand{\T}{\mathbb{T}}

\newcommand{\Fom}{\mathcal{F}_{\omega^2}}
\newcommand{\Fsingle}{\mathcal{F}_{\omega}}
\newcommand{\tR}{\tilde{R}}
\newcommand{\ta}{\tilde{a}}
\newcommand{\tal}{\tilde{\alpha}}

\DeclareMathOperator{\RePart}{Re}
\DeclareMathOperator{\ImPart}{Im}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\conv}{conv}

\title{\bfseries Sharp Microcausality Bounds for Squared\\Dispersion Relations with Branched Roots}

\author{Whetstone Math\thanks{\texttt{whetstone@outside-context.dev}. Companion numerical data, interval-arithmetic certification scripts, and auxiliary Lean~4 algebraic scripts are distributed in the accompanying archive.}}

\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Forward-tube analyticity imposes the necessary inequality $|\ImPart\omega(k)| \le |\ImPart k|$ on isolated, non-dissipative, single-branch excitation dispersions in stationary boost-breaking media. We determine sharp Taylor-coefficient bounds when $\omega^2(k)$ is holomorphic on a complex momentum disc $|k| < \tR$ while its square root $\omega(k)$ may have branch points inside it. Setting $t = k^2/\tR^2$ recasts the problem as a $t$-dependent convex parabolic constraint on real-symmetric functions $f \in H^1(\D)$. Using explicit extremizers and meromorphic Hardy-space supporting functionals, we establish: (i)~as our headline mathematical-physics result, the sharp all-order universal gapless lower bound $\ta_{2n} \ge -8/\pi^2$ for every integer $n \ge 2$, uniquely attained by the single-valued dispersion $\omega_n(k) = \frac{2}{\pi}\frac{1-k^2}{k}\arctan(k^n)$ via a uniform order-$n$ dual built from $A_n(t) = \int_0^1 (1 + u^2 t^n)^{-1}\,du$; (ii)~the sharp gapless quartic envelope and complete joint $(\ta_4, \ta_6)$ coefficient body at every sound speed $c_s \in [0, 1]$, including the sharp universal interval $-8/\pi^2 \le \ta_6 \le 0.804952\dots$; and (iii)~the exact gapped kinetic-slope window $-\frac{16}{3\pi}\mu \le c_g^2 \le C_g^{\max}(\mu)$ and gapped quartic bounds. Allowing branched roots preserves the leading lower bounds and all-order lower floor of single-valued dispersions while strictly enlarging the leading upper envelopes, and the gapped upper extremizer exhibits $R_C < R_T$. In the sub-Hubble EFT-of-inflation benchmark at $c_s = 0.021$ ($\tal_4 < 0$), $4.85\times$ of the total $5.47\times$ causal-radius tightening relative to the non-optimal baseline of Creminelli, Mancini, and McBlain comes already from elementary real-axis positivity, with the sharp extremal theorem supplying a further $1.13\times$ factor and proving zero relaxation from branched roots. Sharpness refers strictly to this analytic class and does not establish physical realizability.
\end{abstract}

\setcounter{tocdepth}{1}
{\small\vspace{-0.8em}\makeatletter\renewcommand{\l@section}[2]{\@dottedtocline{1}{0em}{1.8em}{\textbf{#1}}{\textbf{#2}}}\makeatother\tableofcontents}
\clearpage

% ==============================================================================
\section{Introduction, Lineage, and Summary of Results}
\label{sec:intro}

In quantum field theories where Lorentz boosts are spontaneously broken by a stationary medium, superfluid, or decoupling cosmological background, relativistic microcausality requires the retarded two-point function $\tilde{G}_R(\omega, k)$ to be analytic in the forward tube $\ImPart\omega > |\ImPart k|$~\cite{Dubovsky:2007ac,Heller:2022ejw,Heller:2023jtd,CLSZ2025}. For an isolated, non-dissipative, time-reversal-invariant excitation branch $\omega(k)$---real on real momenta---we assume that the analytically continued branch represents an actual nonremovable singularity of $\tilde{G}_R(\omega, k)$ on the physical sheet wherever forward-tube exclusion is invoked (or, equivalently for the mathematical theorems below, we impose the dispersion inequality directly throughout a complex momentum disc). Under this pole-continuation hypothesis, forward-tube analyticity implies the necessary dispersion-level inequality
\begin{equation}
  |\ImPart\omega(k)| \;\le\; |\ImPart k|.
  \label{eq:mc_omega}
\end{equation}

\paragraph{Physical scope and meaning of sharpness.}
Throughout this paper, \emph{sharpness} refers strictly to the class of holomorphic squared dispersions satisfying~\eqref{eq:mc_omega} on a momentum disc. As emphasized in the causality literature---notably Gavassino, Disconzi, and Noronha~\cite{GDN2023}, Hoult and Kovtun~\cite{HK2023}, Creminelli, Longo, Salehian, and Zahed~\cite{CLSZ2025}, and Gavassino~\cite{Gavassino2026}---a single dispersion branch obeying~\eqref{eq:mc_omega} does \emph{not} by itself guarantee causal propagation or physical realizability. Full microcausality of a local theory additionally constrains the complete retarded Green function, its growth in the forward tube, residues, and multi-branch compatibility, while unitarity imposes spectral positivity as a separate physical requirement. Indeed, as Pajer and Salehian~\cite{PajerSalehian2026} observe for single-valued dispersions, saturating profiles typically violate~\eqref{eq:mc_omega} immediately outside the disc, and our own gapped upper extremizer (Theorem~\ref{thm:gapped_cg2}) fails~\eqref{eq:mc_omega} strictly inside its Taylor convergence disc ($R_C < R_T$). Consequently, we do not assert that every member of our analytic class, or any particular extremizer, arises as a pole of a globally microcausal unitary theory; rather, our bounds are exact necessary constraints for any physical branch satisfying~\eqref{eq:mc_omega} on a disc of radius $\tR$.

\paragraph{Recent physics context.}
Building on the hydrodynamic causality bootstrap~\cite{Heller:2022ejw,Heller:2023jtd}, Lorentz-violating microcausality analyses~\cite{Hui:2025aja}, and forward-tube Green-function positivity~\cite{CLSZ2025}, three recent papers framed the Taylor-coefficient problem for~\eqref{eq:mc_omega}:
\begin{enumerate}
  \item \textbf{Creminelli, Mancini, and McBlain~\cite{CMM2026}} derived two-sided bounds on the Taylor coefficients of both $\omega(k)$ (normalized to its analyticity radius $R$) and the squared dispersion $\omega^2(k) = m^2 + c_g^2 k^2 + \tal_4 k^4 + \tal_6 k^6 + \dots$ (normalized to its causal-analytic radius $\tR$, which is unaffected by simple zeros of $\omega^2$ and hence by square-root branch points of $\omega$). Relaxing~\eqref{eq:mc_omega} to linear necessary inequalities (Sec.~2.4), they obtained the non-optimal gapless bounds (Eq.~(2.73))
  \begin{equation}
    -\min\!\big[(2n-1)(1-c_s^2),\, 1\big] \;\le\; \ta_{2n} \;\le\; \min\!\big[\kappa_{2n-1}(1-c_s^2),\, 1\big]
    \qquad (\kappa_3 = 1,\; \kappa_5 = 5/4),
    \label{eq:cmm_gapless}
  \end{equation}
  and for gapped modes ($\mu \equiv m/\tR \ge 0$, Sec.~5, Eq.~(5.2)) obtained
  \begin{equation}
    -\frac{1}{2} - 2\mu^2 \;\le\; c_g^2 \;\le\; 1 + \mu^2,
    \label{eq:cmm_gapped}
  \end{equation}
  noting in Sec.~5 and Sec.~6 that their $\omega^2(k)$ bounds were not optimal (and that their gapped upper bound might also be suboptimal).
  \item \textbf{Pajer and Salehian~\cite{PajerSalehian2026}} solved the exact Markov $L$-moment problem for \emph{single-valued} analytic real dispersions $\omega \in \Fsingle$ on $|k| < R$, obtaining sharp individual bounds $|a_1| \le 1$, $|a_n| \le M_n = \frac{4n}{\pi(n^2-1)}\cot\frac{\pi}{2n}$ ($n \ge 2$; in particular $M_2 = \frac{8}{3\pi}$, $M_3 = \frac{3\sqrt{3}}{2\pi}$), and exact low-order joint regions for $\Fsingle$.
  \item \textbf{Serantes~\cite{Serantes2026}} treated all roots of dissipative polynomial spectral curves $P(\omega, k) = 0$ and their symmetric-hyperbolic realization via Knese determinantal representations---a complementary class of algebraic spectral data and realization conditions distinct from the general non-algebraic analytic germs (including logarithmic extremizers) analyzed here.
\end{enumerate}

\paragraph{Single-valued roots versus analytic squared dispersions.}
Normalizing $\tR = 1$ and setting $t = k^2 \in \D = \{|t| < 1\}$, we compare two real-symmetric holomorphic classes for $\mu \ge 0$:
\begin{align}
  \Fsingle &\;\equiv\; \bigl\{\omega \text{ holomorphic on } |k| < 1 : \omega(\bar{k}) = \overline{\omega(k)},\; |\ImPart\omega(k)| \le |\ImPart k|\bigr\}, \nonumber\\
  \mathcal{S}(\mu) &\;\equiv\; \bigl\{f(k^2) = \omega(k)^2 : \omega \in \Fsingle,\; \omega(0) = \mu,\; \omega^2 \text{ even}\bigr\}, \label{eq:classes_intro}\\
  \Fom(\mu) &\;\equiv\; \bigl\{f(k^2) \text{ holomorphic on } |k| < 1 : f(0) = \mu^2,\; f(\bar{t}) = \overline{f(t)},\; |\ImPart\sqrt{f(k^2)}| \le |\ImPart k|\bigr\}. \nonumber
\end{align}
The inclusion $\mathcal{S}(\mu) \subset \Fom(\mu)$ is strict: a nonzero holomorphic function $f(t)$ on $\D$ admits a globally single-valued holomorphic square root $\omega(k) = \sqrt{f(k^2)}$ on $|k| < 1$ if and only if every \emph{nonzero} zero of $f$ in $\D$ has even multiplicity (whereas a simple zero at $t = 0$, such as $f(t) = t$, yields the holomorphic root $\omega(k) = k$). Simple zeros of $\omega^2(k)$ at nonzero $k$ (for instance at $k = \pm i\sqrt{b}$, or complex-momentum level crossings studied in the hydrodynamic convergence literature~\cite{Withers:2018srf,Grozdanov:2019kge,Hoult2025}) are regular points of $\omega^2$ that cap the single-valued convergence disc $R$ of $\omega$ (as illustrated in~\cite{PajerSalehian2026}). For $\mu > 0$, evenness of $\omega^2$ forces $\omega \in \Fsingle$ to be even, and since adding a real constant $m$ leaves $\ImPart\omega$ unchanged, the $M_2 = \frac{8}{3\pi}$ bound of~\cite{PajerSalehian2026} immediately yields the symmetric single-valued baseline
\begin{equation}
  |c_g^2| \;=\; 2\mu\,|a_2| \;\le\; \frac{16}{3\pi}\,\mu
  \qquad \forall \mu > 0,\;\forall f = \omega^2 \in \mathcal{S}(\mu).
  \label{eq:ps_gapped_baseline}
\end{equation}
Note that a free relativistic massive scalar $\omega^2 = \mu^2 + k^2$ ($c_g^2 = 1$) is excluded from $\mathcal{S}(\mu)$ for \emph{every} $0 < \mu < 1$ owing to its branch points at $k = \pm i\mu$, while the coefficient inequality~\eqref{eq:ps_gapped_baseline} detects this exclusion whenever $0 < \mu < \frac{3\pi}{16} \approx 0.589$. In $\Fom(\mu)$, by contrast, $(\omega + m)^2 = \omega^2 + 2m\omega + m^2$ couples the mass gap directly to interior branch points, so the single-valued linear moment problem does not determine the coefficient bodies of $\Fom(\mu)$.

\paragraph{Classical complex-analysis lineage and scope of the extremal ansatz.}
Our construction draws on four classical strands of complex analysis:
\begin{itemize}
  \item \emph{Hardy-space $H^1$ extremal theory:} For a real polynomial $P$ of degree $d$ with all roots inside $\D$, writing $P^*(t) = t^d P(1/t)$ gives the self-inversive product $Q = P P^*$ satisfying $Q W^2 = B_P (P^* W)^2$, where $B_P = P/P^*$ is a finite Blaschke product. Extremal functions of the form ``finite Blaschke factor times a square'' are the classical hallmark of $H^1$ dual extremal problems, established by Macintyre and Rogosinski~\cite{MacintyreRogosinski1950}, Khavinson~\cite{Khavinson1951}, Rogosinski and Shapiro~\cite{RogosinskiShapiro1953}, and de~Leeuw and Rudin~\cite{deLeeuwRudin1958} (see Duren~\cite{Duren1970}, Ch.~8).
  \item \emph{Constrained $H^\infty$ / nonlinear Riemann--Hilbert optimization:} Optimizing a linear functional over analytic functions subject to $\theta$-dependent convex boundary target sets belongs to the general lineage of nonlinear Riemann--Hilbert problems and frequency-domain $H^\infty$ optimization~\cite{Wegert1992,HeltonMerino1993}; although our moving parabolic targets are unbounded and degenerate at $t = 1$, boundary saturation almost everywhere motivates our explicit dual-certificate constructions, whose sufficiency is proved directly below without invoking general nonlinear Riemann--Hilbert hypotheses.
  \item \emph{Cauchy / Pick--Stieltjes transforms:} Under the Joukowski map $z = \frac{1}{2}(t + t^{-1})$, the kernel $\frac{t}{1 - 2tx + t^2} = \frac{1}{2(z-x)}$ transforms our integral factors directly into Cauchy transforms of positive (or single-sign-change) measures on $[-1, 1]$, placing our zero classification in classical Nevanlinna--Pick and typically-real function theory~\cite{Rogosinski1932,Robertson1935,KreinNudelman1977}.
  \item \emph{Parabolic-domain function theory:} The pointwise inequality $|f(t)| - \RePart f(t) \le |t| - \RePart t$ confines $f(t)$ to a convex parabola of width $d(t) = |t| - \RePart t$, connecting directly to the parabolic domains studied by Goodman~\cite{Goodman1991}, Ma and Minda~\cite{MaMinda1992}, and R\o nning~\cite{Ronning1993} (Remark~\ref{rem:parabola_lineage}).
\end{itemize}
Within this broader lineage, our contribution is the explicit dual certification and real-analytic parametrization of the low-order Taylor-coefficient bodies---together with an all-order sharp universal lower bound---for the specific moving-parabola constraint coupled to the positive-real-axis obstacle $f(x) \ge 0$ on $(0, 1)$, where interior real zeros of $W$ generate poles with favorable residues in the supporting functionals.

Moreover, we emphasize that the low-order extremal form
\begin{equation}
  f(t) \;=\; t^\ell\,Q(t)\,W(t)^2, \qquad \ell \in \{0, 1\}, \qquad
  Q(t) \in \bigl\{1,\; (t+b)(1+bt),\; Q_{\xi,q}(t) \equiv (t^2+\xi t+q)(qt^2+\xi t+1)\bigr\},
  \label{eq:master_ansatz}
\end{equation}
is an \emph{extremal ansatz for the low-order coefficient problems solved here}, certified case-by-case by explicit meromorphic Hardy-space support certificates---it is \emph{not} a universal factorization theorem for $\Fom(\mu)$. Indeed, for any integer $N \ge 3$, $0 < a < 1$, and sufficiently small $\varepsilon > 0$, the polynomial $f(t) = \varepsilon^2(t^N + a^N)$ satisfies $f(k^2) = \varepsilon^2(k^{2N} + a^N) \ge \varepsilon^2 a^N > 0$ on $k \in [-1, 1]$; choosing $\delta > 0$ small enough that $g(k) = \sqrt{k^{2N} + a^N}$ is holomorphic and real-symmetric on $\{|k| \le 1,\; |\ImPart k| \le \delta\}$ with bounded derivative $|g'(k)| \le C_1$, the mean value theorem gives $|\ImPart\sqrt{f(k^2)}| = \varepsilon|\ImPart(g(k) - g(\RePart k))| \le \varepsilon C_1|\ImPart k|$ on $|\ImPart k| \le \delta$, while $|\ImPart\sqrt{f(k^2)}| \le \sqrt{|f(k^2)|} \le \varepsilon\sqrt{2}$ on $|\ImPart k| \ge \delta$. Taking $\varepsilon \le \min(1/C_1, \delta/\sqrt{2})$ places $f \in \Fom(\varepsilon a^{N/2})$ with $N$ simple interior zeros, ruling out any degree-$\le 2$ factor $Q$. Table~\ref{tab:unification} summarizes the eight low-order extremal constructions certified in this paper.

\begin{table}[htbp]
\centering
\caption{Low-order extremal constructions of the form~\eqref{eq:master_ansatz} across the eight gapless and gapped coefficient problems in $\Fom(\mu)$. Each analytic factor $W$ is reconstructed by a Schwarz integral, classified by its Cauchy-transform zero structure (Lemma~\ref{lem:zero_class}), and certified by an explicit meromorphic $H^1(\D)$ support functional (Lemma~\ref{lem:bdy_regularity}).}
\label{tab:unification}
\scriptsize\setlength{\tabcolsep}{3.2pt}
\begin{tabular}{@{}llll@{}}
\toprule
\textbf{Extremal Problem} & \textbf{Extremizer Construction} & \textbf{Boundary Datum / Flips} & \textbf{Zeros of Analytic Factor $W$} \\
\midrule
Gapless $A_{\min}(c_s)$ & $h_- = V_\alpha^2$ & 1 flip ($\alpha$), $\RePart$-datum & 1 simple $s \in (0,1)$ iff $0 < c_s < 2/\pi$ \\
Gapless $A_{\max}(c_s)$ & $h_+ = (t+b)(1+bt)(U_b/t)^2$ & 0 flips, $\ImPart$-datum & Zero-free in $\D$ (log div.\ at $-1$) \\
Gapless 2D bot / $\ta_6^{\min}$ & $h_{\mathrm{bot}} = (t+b)(1+bt)W_{b,\beta}^2$ & 1 flip ($\beta$), $\ImPart$-datum & At most 1 simple $s \in (0,1)$, $W'(s)<0$ \\
Gapless 2D top / $\ta_6^{\max}$ & $h_{\mathrm{top}} = Q_{\xi,q} W_{\xi,q,\alpha}^2$ & 1 flip ($\alpha$), $\RePart$-datum, compat. & Strictly zero-free in $\D$ \\
Gapped $C_g^{\min}(\mu)$ & $f_-^{\mathrm{gap}} = (\mu - U_0)^2$ & 0 flips, $\arctan\sqrt{t}$ & 1 simple $s \in (0,1)$ iff $0 < \mu < 2/\pi$ \\
Gapped $C_g^{\max}(\mu)$ & $f_+^{\mathrm{gap}} = (t+b)(1+bt)G_b^2$ & 0 flips, elliptic $K, E$ & Zero-free on $\overline{\D}$ ($R_T > 1 = R_C$) \\
Gapped $\ta_4^{\min}(c_g^2, \mu)$ & $f_-^{\mathrm{gap},4} = (t+b)(1+bt)\widetilde{V}_{b,\alpha}^2$ & 1 flip ($\alpha$), $\RePart$-datum & At most 1 simple $s \in (0,1)$, $\widetilde{V}'(s)<0$ \\
Gapped $\ta_4^{\max}(c_g^2, \mu)$ & $f_+^{\mathrm{gap},4} = Q_{\xi,q} U_{\xi,q}^2$ & 0 flips, $\ImPart$-datum & Strictly zero-free in $\D$ \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Summary of main results.}
Our principal theorems establish:
\begin{enumerate}
  \item \emph{All-order universal gapless lower bound (Section~\ref{sec:all_order_lower}, Theorem~\ref{thm:all_order_lower}):} For \emph{every} integer $n \ge 2$ and every $f \in \Fom(0)$ (at any sound speed $c_s \in [0, 1]$), $\ta_{2n} \ge -\frac{8}{\pi^2} = -p_{\mathrm{R}}'(0)$, attained uniquely in $\Fom(0)$ by the explicit single-valued dispersion $\omega_n(k) = \frac{2}{\pi}\frac{1-k^2}{k}\arctan(k^n) \in \Fsingle$ ($f_n = \omega_n^2 \in \mathcal{S}(0)$). We present this theorem first because its proof---combining $\RePart A_n(t) > \frac{1}{2}$ for $A_n(t) = \int_0^1 (1 + u^2 t^n)^{-1}\,du$ with the order-$n$ meromorphic functional $\mathcal{L}_n$---provides the cleanest, self-contained illustration of our duality method before the more intricate fixed-$c_s$ and gapped constructions.
  \item \emph{Gapless quartic bounds and one-sided asymmetry (Section~\ref{sec:gapless_a4}):} Sharp bounds $-\frac{8}{\pi^2} \le A_{\min}(c_s) \le \ta_4 \le A_{\max}(c_s) \le \frac{64}{9\pi^2} - \frac{2}{5}c_s^2$ for all $c_s \in [0, 1]$ (Theorems~\ref{thm:lower_a4}--\ref{thm:upper_a4}). On the lower side, $A_{\min}(c_s) \equiv 2c_s a_3^{\min}(c_s)$ coincides identically with the single-valued floor of~\cite{PajerSalehian2026}, whereas on the upper side branch points strictly separate $\Fom(0) \supsetneq \overline{\conv}(\mathcal{S}(0))$ (Theorem~\ref{thm:dichotomy}). Calibrating the sub-Hubble EFT-of-inflation benchmark at $c_s = 0.021$ ($\tal_4 < 0$, Section~\ref{sec:physics}), elementary real-axis positivity already supplies $4.85\times$ of the total $5.47\times$ causal-radius tightening relative to~\eqref{eq:cmm_gapless}; the sharp extremal theorem contributes an additional $1.13\times$ factor and establishes that branched roots afford zero relaxation of the optimal admissible radius bound ($\tR_{\max}^{\mathrm{opt}} \equiv R_{\max}^{\mathrm{opt}}$).
  \item \emph{Complete gapless $(\ta_4, \ta_6)$ bodies and universal $\ta_6$ interval (Section~\ref{sec:gapless_2d}):} Exhaustive real-analytically parametrized bottom and top boundary arcs at every $c_s \in (0, 1)$ together with the degenerate endpoint bodies at $c_s = 0, 1$ (Theorem~\ref{thm:2d_lens}, Proposition~\ref{prop:cs0_lens}), exact corner-to-interior transitions at $c_{\mathrm{top}}^{\mathrm{crit}} \approx 0.244255$ and $c_{\mathrm{bot}}^{\mathrm{crit}} \approx 0.921382$ (Theorem~\ref{thm:a6_envelopes}), and the sharp universal interval $-\frac{8}{\pi^2} \le \ta_6 \le \ta_6^* \approx 0.804952$ (Theorem~\ref{thm:a6_universal}), both endpoints of which are attained by single-valued dispersions in $\mathcal{S}(0)$.
  \item \emph{Gapped kinetic-slope and quartic bounds (Section~\ref{sec:gapped}):} Sharp gapped kinetic-slope window $-\frac{16}{3\pi}\mu \le c_g^2 \le C_g^{\max}(\mu)$ for all $\mu \ge 0$ (sharpening~\eqref{eq:cmm_gapped}), where $C_g^{\max}(\mu) = 4\mu[J(\lambda) - \lambda J'(\lambda)]$ recovers $1 + \mu^2$ as its $b = 0$ tangent, exceeds the single-valued ceiling $+\frac{16}{3\pi}\mu$ by an exponentially small excess $+\frac{64}{\pi e^2}\mu e^{-\pi\mu}$ at large $\mu$, and exhibits $R_C(f_+^{\mathrm{gap}}) = 1 < R_T(f_+^{\mathrm{gap}})$ (Theorem~\ref{thm:gapped_cg2}); plus the global supporting plane $\ta_4 \le \frac{64}{9\pi^2} - \frac{2}{5}c_g^2 + \frac{192}{175}\mu^2$, complete gapped quartic boundaries, and the small-$\mu$ depressed-cubic pinch $\ta_4^{\min}(0, \mu) = -\frac{3}{4}C_0^{4/3}\mu^{2/3} + O(\mu^{4/3})$ (Theorem~\ref{thm:gapped_a4}).
\end{enumerate}
Section~\ref{sec:setup} sets up the analytic class, Cauchy-transform zero classification, and boundary-regularity machinery; Section~\ref{sec:all_order_lower} proves the all-order universal lower bound; Sections~\ref{sec:gapless_a4}--\ref{sec:gapped} develop the fixed-$c_s$ quartic, joint $(\ta_4, \ta_6)$, and gapped bounds; Section~\ref{sec:physics} examines physical applications, elementary versus exact baselines, model benchmarks, and scope limitations; Section~\ref{sec:conclusions} concludes. Appendix~\ref{app:benchmarks} collects Benchmark~B, luminal asymptotics, the gapped quartic pinch proof, and certified constants.

% ==============================================================================
\section{Analytic Class, Cauchy-Transform Zeros, and Support Certificates}
\label{sec:setup}

Normalize a certified causal-analytic momentum-disc radius of $\omega^2(k)$ to $\tR = 1$, and set $t \equiv k^2 \in \D = \{|t| < 1\}$. Write a real-symmetric holomorphic squared dispersion on $\D$ ($f(\bar{t}) = \overline{f(t)}$) as
\begin{equation}
  F(k) \equiv \omega^2(k) = f(t) = \mu^2 + c_g^2\,t + \ta_4\,t^2 + \ta_6\,t^3 + \dots,
  \qquad \mu \equiv \frac{m}{\tR} \ge 0.
  \label{eq:f_general}
\end{equation}
In the gapless sector ($\mu = 0$), we factor out $t$ and write
\begin{equation}
  f(t) = t\,h(t), \qquad h(t) = c_s^2 + \ta_4\,t + \ta_6\,t^2 + \dots, \qquad c_s \in [0, 1].
  \label{eq:f_gapless}
\end{equation}
Since $2(\ImPart k)^2 = |k|^2 - \RePart(k^2) = |t| - \RePart t \equiv d(t) \ge 0$ and $2(\ImPart\sqrt{f(t)})^2 = |f(t)| - \RePart f(t)$, the assumed dispersion-level inequality~\eqref{eq:mc_omega} takes the exact convex form
\begin{equation}
  |f(t)| - \RePart f(t) \;\le\; |t| - \RePart t \qquad \forall t \in \D.
  \label{eq:mc_t}
\end{equation}
Let $\Fom(\mu)$ denote the class of all real-symmetric holomorphic functions $f$ on $\D$ obeying~\eqref{eq:mc_t} with $f(0) = \mu^2$; let $\Fom \equiv \Fom(0)$ be the gapless class, and $\Fom^{(0)}(c_s) \equiv \{f = th \in \Fom(0) : h(0) = c_s^2\}$ be the gapless slice at sound speed $c_s$.

\paragraph{Maximal causal radius versus Taylor convergence radius.}
For any real-symmetric holomorphic germ $f$ at $t = 0$, define its maximal causal-analytic squared-momentum radius $R_C(f) \equiv \sup\{r > 0 : f \text{ is holomorphic on } |t| < r \text{ and obeys~\eqref{eq:mc_t} there}\}$ and its Taylor convergence radius $R_T(f) \ge R_C(f)$ in $t$. Relative to a reference momentum scale $\tR_0$, the corresponding momentum radii are $R_C^{(k)} = \tR_0\sqrt{R_C(f)}$ and $R_T^{(k)} = \tR_0\sqrt{R_T(f)}$. We distinguish three nested sets on $\D$:
\[
  \mathcal{B}_\mu \;\subseteq\; \mathcal{M}_\mu \;\subseteq\; \Fom(\mu),
\]
where $\mathcal{M}_\mu \equiv \{f \in \Fom(\mu) : R_C(f) = 1\}$ is the exact maximal-causal-radius subclass and $\mathcal{B}_\mu \equiv \{f \in \Fom(\mu) : R_T(f) = 1\}$ is the exact-Taylor-radius subclass. The ambient class $\Fom(\mu)$ ($R_C \ge 1$) is convex and compact, making it the natural domain for duality. For our solved problems, attainment in the subclasses separates sharply:
\begin{itemize}
  \item Every non-degenerate gapless extremizer ($0 < c_s < 1$) in Sections~\ref{sec:gapless_a4}--\ref{sec:gapless_2d} carries logarithmic boundary singularities on $\T$ and therefore lies in $\mathcal{B}_0 \subseteq \mathcal{M}_0$. At $c_s = 1$, luminal rigidity forces $f(t) = t$ ($R_C = R_T = \infty$), so $\mathcal{M}_0 \cap \Fom^{(0)}(1) = \varnothing$; at $c_s = 0$, some coefficient extrema are non-unique and admit entire realizations (e.g.\ $f(t) = t^3/9$ on the vertical boundary of Proposition~\ref{prop:cs0_lens}).
  \item For $\mu > 0$, the gapped upper extremizer $f_+^{\mathrm{gap}}$ of Theorem~\ref{thm:gapped_cg2}(2) is analytic across $\overline{\D}$ ($R_T(f_+^{\mathrm{gap}}) > 1$) yet obeys $R_C(f_+^{\mathrm{gap}}) = 1$, so $f_+^{\mathrm{gap}} \in \mathcal{M}_\mu \setminus \mathcal{B}_\mu$; thus $C_g^{\max}(\mu)$ is attained in $\Fom(\mu)$ and $\mathcal{M}_\mu$, and is a sharp unattained supremum in $\mathcal{B}_\mu$ (approached by mixtures $(1-\varepsilon)f_+^{\mathrm{gap}} + \varepsilon f_-^{\mathrm{gap}} \in \mathcal{B}_\mu$).
\end{itemize}
Because $R_C < R_T$ can occur at optimality, reversed coefficient inequalities constrain any certified causal-analytic radius (in particular $R_C^{(k)}$), and do \emph{not} in general locate the nearest Taylor singularity without further hypotheses.

\begin{theorem}[Convex Parabola Equivalence, $H^1(\D)$ Embedding, and Dilation Reduction]
\label{thm:parabola_h1}
Let $f$ be real-symmetric and holomorphic on $\D$ with $f(0) = \mu^2 \ge 0$.
\begin{enumerate}
  \item \emph{(Parabola equivalence and convexity.)} For any $\zeta = X + iY \in \C$ and $d \ge 0$,
  \begin{equation}
    |\zeta| - X \le d \;\Longleftrightarrow\; X + d \ge 0 \;\text{ and }\; Y^2 \le 2 d X + d^2.
    \label{eq:parabola_equiv}
  \end{equation}
  Hence each parabolic domain $\mathcal{P}_d = \{X + iY : X + d \ge 0,\; Y^2 \le 2dX + d^2\}$ is convex, and $\Fom(\mu)$ is convex. On $t = x \in (0, 1)$, $d(x) = 0$ forces $f(x) \in [0, \infty)$ (in the gapless case, $h(x) \ge 0$).
  \item \emph{($H^1(\D)$ Hardy-space embedding.)} Every $f \in \Fom(\mu)$ belongs to $H^1(\D)$ with
  \begin{equation}
    \|f\|_{H^1} = \sup_{0 < r < 1} \frac{1}{2\pi}\int_0^{2\pi} |f(r e^{i\theta})|\,d\theta \;\le\; 1 + \mu^2,
    \label{eq:h1_bound}
  \end{equation}
  and $\|h\|_{H^1} = \|f\|_{H^1} \le 1$ when $\mu = 0$. In particular, $|\ta_{2n}| \le 1$ for all $n \ge 2$ when $\mu = 0$, and $f$ is recovered from its radial boundary values $f(e^{i\theta}) \in L^1(\T)$ by the Cauchy and Poisson integrals~\cite{Duren1970}.
  \item \emph{(Dilation scaling, compactness, and luminal rigidity.)} For every $f \in \Fom(\mu)$ and $r \in (0, 1)$, $f_r(t) \equiv r^{-1} f(rt)$ extends holomorphically across $\overline{\D}$ and lies in $\Fom(\mu/\sqrt{r})$ (preserving $\Fom^{(0)}(c_s)$ when $\mu = 0$). Moreover, $\Fom(\mu)$ is compact in the compact-open topology on $\D$, and at $\mu = 0, c_s = 1$, $f(t) = t$ is the unique element of $\Fom^{(0)}(1)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1)~Squaring $\sqrt{X^2+Y^2} \le X + d$ is equivalent to $X + d \ge 0$ and $Y^2 \le 2dX + d^2$; convexity of $Y \mapsto Y^2$ gives convexity of $\mathcal{P}_d$, and $d = 0$ forces $Y = 0, X \ge 0$.
(2)~Integrating $|f(re^{i\theta})| \le \RePart f(re^{i\theta}) + r(1-\cos\theta)$ over $\theta \in [0, 2\pi]$ via the harmonic mean-value property $\frac{1}{2\pi}\int_0^{2\pi}\RePart f(re^{i\theta})\,d\theta = \mu^2$ gives $\frac{1}{2\pi}\int_0^{2\pi}|f(re^{i\theta})|\,d\theta \le \mu^2 + r \le 1 + \mu^2$. For $\mu = 0$, dividing by $r$ yields $\|h\|_{H^1} = \|f\|_{H^1} \le 1$.
(3)~Since $d(rt) = r\,d(t)$, dividing $|f(rt)| - \RePart f(rt) \le r\,d(t)$ by $r > 0$ gives $f_r \in \Fom(\mu/\sqrt{r})$. By~\eqref{eq:h1_bound} and Cauchy's integral formula, $|f(t)| \le \frac{1+\mu^2}{1-|t|}$ on $\D$, so $\Fom(\mu)$ is locally uniformly bounded and hence normal by Montel's theorem; pointwise closedness of~\eqref{eq:mc_t}, real symmetry, and $f(0) = \mu^2$ yields compactness. Finally, for $f = th \in \Fom^{(0)}(1)$, $1 = \RePart h(0) = \frac{1}{2\pi}\int_0^{2\pi}\RePart h(re^{i\theta})\,d\theta \le \frac{1}{2\pi}\int_0^{2\pi}|h(re^{i\theta})|\,d\theta \le 1$ forces $|h| = \RePart h$ on every circle $|t| = r \in (0, 1)$, so $h$ is real-valued on $\D$ and hence $h \equiv 1$ by holomorphy.
\end{proof}

\begin{remark}[Fixed-parabola subordination and R\o nning's map]
\label{rem:parabola_lineage}
Replacing the $t$-dependent width $d(t) = |t| - \RePart t$ in~\eqref{eq:mc_t} by its supremum $2$ on $\D$ places $g(t) \equiv 1 + \frac{1}{2}f(t)$ ($f \in \Fom(0)$) inside the fixed parabolic domain $\Omega_{\mathrm{R}} = \{w \in \C : |w - 1| < \RePart w\}$ studied by Goodman~\cite{Goodman1991}, Ma and Minda~\cite{MaMinda1992}, and R\o nning~\cite{Ronning1993}. R\o nning's Riemann map from $\D$ onto $\Omega_{\mathrm{R}}$ is
\begin{equation}
  p_{\mathrm{R}}(z) \;=\; 1 + \frac{2}{\pi^2}\log^2\!\left(\frac{1 + \sqrt{z}}{1 - \sqrt{z}}\right),
  \qquad p_{\mathrm{R}}(0) = 1, \qquad p_{\mathrm{R}}'(0) = \frac{8}{\pi^2}.
  \label{eq:ronning_map}
\end{equation}
Because $p_{\mathrm{R}}$ is convex and univalent, Rogosinski's subordination theorem~\cite{Rogosinski1943} applied to $g \prec p_{\mathrm{R}}$ gives the baseline $|\ta_{2n}| \le 2 p_{\mathrm{R}}'(0) = \frac{16}{\pi^2} \approx 1.621$ for all $n \ge 2$. This fixed-parabola bound is weaker even than the $H^1$ estimate $|\ta_{2n}| \le 1$ in Theorem~\ref{thm:parabola_h1}(2), precisely because replacing $d(t)$ by $2$ discards the vanishing width of $\mathcal{P}_{d(t)}$ along $t \in (0, 1)$. Moreover, R\o nning's map reappears directly in the all-order lower floor $-p_{\mathrm{R}}'(0) = -\frac{8}{\pi^2}$ (Section~\ref{sec:all_order_lower}) and at the global gapless quartic minimum $c_s = 2/\pi$ (Section~\ref{sec:gapless_a4}), where $t V_{\pi/2}(t)^2 = -\frac{(1-t)^2}{2t}[p_{\mathrm{R}}(-t^2) - 1]$ and $A_{\min}(2/\pi) = -p_{\mathrm{R}}'(0) = -\frac{8}{\pi^2}$.
\end{remark}

\begin{lemma}[Subharmonic Boundary-to-Interior Characterization]
\label{lem:subharmonic}
Let $f \in H^1(\D)$ be real-symmetric with $f(0) = \mu^2 \ge 0$. Then $f \in \Fom(\mu)$ if and only if:
\begin{enumerate}
  \item $f(x) \ge 0$ for all $x \in (0, 1)$, and
  \item $|f(e^{i\theta})| - \RePart f(e^{i\theta}) \le 1 - \cos\theta = 2\sin^2(\theta/2)$ for almost every $\theta \in (0, \pi)$.
\end{enumerate}
Sufficiency does \emph{not} require $f(k^2)$ to admit a globally single-valued square root on $|k| < 1$: simple zeros of $f$ in $\D \setminus (0, 1)$ (such as $t = -b \in (-1, 0)$ or complex-conjugate pairs) are admissible.
\end{lemma}

\begin{proof}
Necessity follows from Theorem~\ref{thm:parabola_h1}(1)--(2) as $r \uparrow 1^-$. For sufficiency, define on the $k$-disc $\D$:
\[
  \Phi(k) \equiv \sqrt{\frac{|f(k^2)| - \RePart f(k^2)}{2}},
  \qquad \Psi_+(k) \equiv \bigl(\Phi(k) - |\ImPart k|\bigr)_+ \ge 0.
\]
Locally away from zeros of $f(k^2)$, $\Phi(k) = |\ImPart\sqrt{f(k^2)}|$ is the maximum of two harmonic functions $\pm\ImPart\sqrt{f(k^2)}$, hence subharmonic; at any zero $k_0$ of $f(k^2)$, $\Phi(k_0) = 0 \le \Phi$ everywhere, so $\Phi$ is continuous and subharmonic across all zeros without requiring a single-valued global square root. Thus $\Psi_+$ is subharmonic on each open half-disc $\D^\pm$. On the real diameter $k \in (-1, 1)$, hypothesis~(1) forces $f(k^2) \ge 0$, hence $\Phi(k) = \Psi_+(k) = 0$, so the sub-mean-value inequality holds along $(-1, 1)$ and $\Psi_+$ is subharmonic on $\D$. Since $\Psi_+(k)^2 \le \Phi(k)^2 \le |f(k^2)|$, we have $\sup_{0<r<1} \frac{1}{2\pi}\int_0^{2\pi} \Psi_+(re^{i\phi})^2\,d\phi \le \|f\|_{H^1} < \infty$. Uniform $L^2(\T)$-boundedness implies uniform integrability in $L^1(\T)$; since $\Psi_+(re^{i\phi}) \to 0$ a.e.\ by~(2), $\|\Psi_+(r\cdot)\|_{L^1(\T)} \to 0$, and the subharmonic Poisson inequality forces $\Psi_+ \equiv 0$ on $\D$.
\end{proof}

\begin{lemma}[Parabolic Supporting-Half-Plane Tangent Inequality]
\label{lem:tangent}
Let $b_0 > 0$, $\zeta = X + iY \in \C$, and $w = a_0 + i b_0 \in \C$ with $a_0 \in \R$. Then
\begin{equation}
  4 b_0 \bigl(a_0 Y - b_0 X - b_0(a_0^2 + b_0^2)\bigr)
  \;=\; \bigl(Y^2 - 4b_0^2(X + b_0^2)\bigr) - (Y - 2a_0 b_0)^2.
  \label{eq:tangent_id}
\end{equation}
Consequently, whenever $\zeta \in \mathcal{P}_{2b_0^2}$ (equivalently $\zeta = (x_1 + i y_1)^2$ with $y_1^2 \le b_0^2$):
\begin{equation}
  \ImPart\!\left(\frac{\zeta - w^2}{w}\right)
  = \frac{y_1^2 - b_0^2}{b_0} - \frac{(b_0 x_1 - a_0 y_1)^2}{b_0(a_0^2 + b_0^2)} \;\le\; 0,
  \label{eq:tangent_ineq_pos}
\end{equation}
with equality if and only if $\zeta = w^2$. Symmetrically, if $\ImPart w = -b_0 < 0$, then $\ImPart\bigl((\zeta - w^2)/w\bigr) \ge 0$ for all $\zeta \in \mathcal{P}_{2b_0^2}$, with equality iff $\zeta = w^2$. Setting $a_0 = 0$ recovers the strictly weaker vertical-tangent relaxation $\RePart(-\zeta) \le b_0^2$ of~\cite{CMM2026} (Sec.~2.4.1, Eq.~(2.49)).
\end{lemma}

\begin{proof}
Direct expansion verifies~\eqref{eq:tangent_id}, and dividing by $4b_0(a_0^2+b_0^2) > 0$ yields~\eqref{eq:tangent_ineq_pos} with equality iff $\zeta = w^2$.
\end{proof}

\begin{remark}[Real-Axis Positivity and Interior-Zero Extremizers]
\label{rem:real_pos}
Several extremizers in Table~\ref{tab:unification}---specifically $h_- = V_\alpha^2$ for $0 < c_s < 2/\pi$, $f_-^{\mathrm{gap}} = (\mu - U_0)^2$ for $0 < \mu < 2/\pi$, and $h_{\mathrm{bot}}, f_-^{\mathrm{gap},4}$ on their interior-zero loci---possess a double real zero $s \in (0, 1)$, so $f(x)$ touches zero at real momentum $k = \sqrt{s}\,\tR$. The condition $f(x) \ge 0$ merely excludes imaginary frequencies on real momenta (it is not equivalent to Landau stability, which requires positive excitation energy relative to a background flow and depends on branch sign). If one restricts to \emph{pointwise strictly positive} dispersions ($h(x) > 0$ on $(0, 1)$ for gapless modes, or $f(x) > 0$ on $[0, 1)$ for gapped modes, without a uniform lower floor):
\begin{itemize}
  \item For gapless slices ($c_s > 0$), $f_\delta = (1-\delta)f_* + \delta c_s^2 t$ preserves $c_s$ with $h_\delta(x) > 0$ on $(0, 1)$ and $f_\delta \to f_*$ as $\delta \downarrow 0$, so all gapless bounds remain sharp infima/suprema.
  \item For gapped slices ($\mu > 0$) at any interior slope $d_2 = c_g^2 \in (-\frac{16}{3\pi}\mu, C_g^{\max}(\mu))$: if $d_2 = 0$, take $g_0 \equiv \mu^2$; if $d_2 \neq 0$, mixing an admissible $g \in \Fom(\mu)$ having $g'(0)$ on the same side of $0$ with $|g'(0)| > |d_2|$ with the strictly positive constant $\mu^2 \in \Fom(\mu)$ produces a strictly positive $g_{d_2} \in \Fom(\mu)$ with $g_{d_2}'(0) = d_2$, and $f_\delta = (1-\delta)f_* + \delta g_{d_2} \to f_*$ preserves $(\mu, d_2)$. At the exact endpoint $c_g^2 = -\frac{16}{3\pi}\mu$ for $0 < \mu < 2/\pi$, uniqueness of $(\mu - U_0)^2$ implies the strictly positive fixed-slope slice is empty, though $-\frac{16}{3\pi}\mu$ remains the sharp infimum of $c_g^2$ over strictly positive $f \in \Fom(\mu)$ via $(1-\delta)(\mu - U_0)^2 + \delta\mu^2$.
\end{itemize}
Imposing a \emph{fixed uniform floor} $f(x) \ge \epsilon > 0$ strictly alters the optimum whenever the unique unconstrained extremizer has an interior zero, by compactness of $\Fom(\mu)$.
\end{remark}

To treat all eight families of Table~\ref{tab:unification} uniformly, we set
\begin{equation}
  x \equiv \cos\theta \in [-1, 1], \quad
  d\rho(x) \equiv \frac{dx}{\pi\sqrt{1-x^2}} = \frac{d\theta}{\pi}, \quad
  \langle \varphi \rangle \equiv \int_{-1}^1 \varphi(x)\,d\rho(x), \quad
  P_t(x) \equiv 1 - 2tx + t^2.
  \label{eq:bracket_notation}
\end{equation}
Under the Joukowski map $z = \frac{1}{2}(t + t^{-1})$ mapping $\D\setminus\{0\}$ conformally onto $\C\setminus[-1, 1]$ (with $\ImPart z$ of opposite sign to $\ImPart t$),
\begin{equation}
  \frac{t}{P_t(x)} \;=\; \frac{1}{2(z - x)},
  \qquad\text{so}\qquad
  t\left\langle \frac{\Lambda(x)}{P_t(x)} \right\rangle
  \;=\; \frac{1}{2}\int_{-1}^1 \frac{\Lambda(x)\,d\rho(x)}{z - x}
  \label{eq:joukowski_cauchy}
\end{equation}
is simply the classical Nevanlinna--Pick / Stieltjes Cauchy transform of the measure $d\nu = \Lambda\,d\rho$ on $[-1, 1]$~\cite{Robertson1935,KreinNudelman1977}. The next lemma records the resulting self-inversive boundary identities and zero classification.

\begin{lemma}[Self-Inversive Boundary Identities and Cauchy-Transform Zero Classification]
\label{lem:zero_class}
\begin{enumerate}
  \item \emph{(Self-inversive boundary moduli.)} On $t = e^{i\theta} \in \T$, for any real $b, \xi, q$:
  \begin{align}
    (e^{i\theta} + b)(1 + b e^{i\theta}) &= e^{i\theta}\,D_b(\cos\theta),
    \qquad D_b(x) \equiv 1 + b^2 + 2bx, \label{eq:lin_blaschke} \\
    Q_{\xi,q}(e^{i\theta}) \equiv (e^{2i\theta} + \xi e^{i\theta} + q)(q e^{2i\theta} + \xi e^{i\theta} + 1)
    &= e^{2i\theta}\,S_{\xi,q}(\cos\theta)^2, \label{eq:quad_blaschke}
  \end{align}
  where $S_{\xi,q}(x)^2 \equiv |e^{2i\theta} + \xi e^{i\theta} + q|^2 = \xi^2 + (1-q)^2 + 2\xi(1+q)x + 4qx^2$.
  \item \emph{(Zero-freeness of positive Cauchy transforms.)} Let $\Lambda \in L^1(d\rho)$ satisfy $\Lambda(x) > 0$ a.e.\ on $(-1, 1)$. Then $F_0(t) \equiv \langle \Lambda(x)/P_t(x) \rangle$ and $F_1(t) \equiv (1+t)\langle \Lambda(x)/P_t(x) \rangle$ are strictly zero-free throughout $\D$.
  \item \emph{(At most one simple positive real zero under one sign change.)} Let $\Lambda \in L^1(d\rho)$ satisfy $\Lambda(x) > 0$ on $(-1, 1)$, fix $a \in (-1, 1)$, and let $c_0 > 0$. Then
  \begin{equation}
    \Psi(t) \;\equiv\; \frac{1}{P_t(a)}\left[c_0 - 2t\left\langle \frac{|x-a|\,\Lambda(x)}{P_t(x)} \right\rangle\right]
    \label{eq:one_flip_kernel}
  \end{equation}
  has no nonreal zeros in $\D$, no zeros on $(-1, 0]$, and at most one zero in $(0, 1)$; any such zero $s \in (0, 1)$ is simple with $\Psi'(s) < 0$.
  \item \emph{(Zero-freeness under compatibility subtraction.)} If $g(x) = \Lambda(x)\sgn(a - x)$ obeys $\langle g \rangle = 0$ with $\Lambda > 0$, then
  \begin{equation}
    \frac{1}{t}\left\langle \frac{g(x)}{P_t(x)} \right\rangle
    = -\frac{2}{P_t(a)}\left\langle \frac{|x-a|\,\Lambda(x)}{P_t(x)} \right\rangle
    \label{eq:compat_subtract}
  \end{equation}
  is strictly zero-free throughout $\D$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1)~Immediate from $P(e^{i\theta})P^*(e^{i\theta}) = e^{id\theta}|P(e^{i\theta})|^2$.
(2)~By~\eqref{eq:joukowski_cauchy}, for every $t \in \D$ and $x \in [-1, 1]$,
\begin{equation}
  \ImPart\!\left(\frac{t}{P_t(x)}\right) = \frac{(1 - |t|^2)\ImPart t}{|P_t(x)|^2},
  \label{eq:robertson_pos}
\end{equation}
which carries the strict sign of $\ImPart t$ (the standard Herglotz/Nevanlinna property of a Cauchy transform). Thus $t F_0(t)$ never vanishes for $\ImPart t \neq 0$; on $(-1, 1)$, $P_t(x) > 0$ forces $F_0(t) > 0$, and $1 + t \neq 0$ on $\D$.
(3)~The bracket $B(t) \equiv c_0 - 2t\langle |x-a|\Lambda(x)/P_t(x)\rangle$ has $\ImPart B(t) = -2(1-|t|^2)(\ImPart t)\langle |x-a|\Lambda(x)/|P_t(x)|^2\rangle \neq 0$ for $\ImPart t \neq 0$, and $B(t) \ge c_0 > 0$ on $(-1, 0]$. On $(0, 1)$, $\frac{d}{dt}\bigl(\frac{t}{P_t(x)}\bigr) = \frac{1-t^2}{P_t(x)^2} > 0$ makes $B$ strictly decreasing, so $B$ has at most one simple zero $s \in (0, 1)$ with $B'(s) < 0$; since $P_s(a) > 0$, $\Psi'(s) = B'(s)/P_s(a) < 0$.
(4)~Subtracting $\frac{1}{P_t(a)}\langle g \rangle = 0$ from $\langle g(x)/P_t(x) \rangle$ via $\frac{1}{P_t(x)} - \frac{1}{P_t(a)} = \frac{2t(x-a)}{P_t(a)P_t(x)}$ and $(x-a)\sgn(a-x) = -|x-a|$ yields~\eqref{eq:compat_subtract}, which is zero-free by~(2).
\end{proof}

\begin{lemma}[Schwarz Reconstruction, Disc-Algebra Reciprocal Bounds, and Master Contour Identity]
\label{lem:bdy_regularity}
For any fixed interior parameter in the eight extremal families of Table~\ref{tab:unification}---as well as the degenerate boundary parameters $b = 0$ (for $U_0/t$ and $W_{0,\beta}$ with $\beta \in (0, \beta_0)$), $q = 0$ (for $W_{\xi,0,\alpha}$ with $\xi \in [0, 1)$ and $U_{0,0} = U_0/t$), and $c_s = 0$ (for $V_{\alpha_0}/t$)---let $W$ denote the corresponding analytic factor ($V_\alpha$, $U_b/t$, $W_{b,\beta}$, $W_{\xi,q,\alpha}$, $\mu - U_0$, $G_b$, $\widetilde{V}_{b,\alpha}$, or $U_{\xi,q}$).
\begin{enumerate}
  \item \emph{(Explicit Schwarz reconstruction and $H^p$ membership.)} Each factor is defined via a rotated function $H$ given explicitly by a Schwarz integral of a bounded, piecewise real-analytic boundary datum (with \emph{no} singular harmonic component):
  \begin{itemize}
    \item \emph{Real-datum group:} $H(t) = (1-t)W(t)$ for $W \in \{V_\alpha, G_b, \widetilde{V}_{b,\alpha}\}$ and $H(t) = (1-t)t W_{\xi,q,\alpha}(t)$ for $W_{\xi,q,\alpha}$, given by
    \begin{equation}
      H(t) \;=\; \int_{\T} \frac{\zeta + t}{\zeta - t}\,g_e(\RePart\zeta)\,\frac{|d\zeta|}{2\pi}
      \;=\; (1 - t^2)\left\langle \frac{g_e(x)}{P_t(x)} \right\rangle,
      \label{eq:schwarz_real}
    \end{equation}
    where $g_e \in L^\infty([-1, 1])$ is real-valued, piecewise real-analytic, and vanishes at $x = 1$ (specifically $g_e(x) = (1-x)\sgn(\cos\alpha-x)$, $\frac{1-x}{\sqrt{D_b(x)}}$, $\frac{(1-x)\sgn(\cos\alpha-x)}{\sqrt{D_b(x)}}$, and $\frac{(1-x)\sgn(\cos\alpha-x)}{S_{\xi,q}(x)}$ respectively, with $H(0) = \langle g_e \rangle = 0$ in the fourth case by~\eqref{eq:top_compat}; at $q = 0, \xi \in [0, 1)$, $S_{\xi,0}(x) = \sqrt{D_\xi(x)} > 0$ on $[-1, 1]$ and $W_{0,0,\alpha_0} = V_{\alpha_0}/t$).
    \item \emph{Imaginary-datum group:} $H(t) = t W(t)$ for $W \in \{U_b/t, W_{b,\beta}, U_{\xi,q}\}$ (with $c_H = 0$) and $H(t) = \mu - U_0(t)$ (with $c_H = \mu$), given by
    \begin{equation}
      H(t) \;=\; c_H + i\int_{\T} \frac{\zeta + t}{\zeta - t}\,g_o(\zeta)\,\frac{|d\zeta|}{2\pi}
      \;=\; c_H + 2t\left\langle \frac{\sin\theta\,g_o(e^{i\theta})}{P_t(\cos\theta)} \right\rangle,
      \label{eq:schwarz_imag}
    \end{equation}
    where $g_o(e^{-i\theta}) = -g_o(e^{i\theta})$ is real-valued, odd, bounded, and piecewise real-analytic on $(0, \pi)$ (specifically $g_o(e^{i\theta}) = \frac{\sin(\theta/2)}{\sqrt{D_b(\cos\theta)}}$, $\frac{\sin(\theta/2)\sgn(\cos\beta-\cos\theta)}{\sqrt{D_b(\cos\theta)}}$, $\frac{\sin(\theta/2)}{S_{\xi,q}(\cos\theta)}$, and $-\sin(\theta/2)$ on $(0, \pi)$, including $b = 0$ where $D_0 \equiv 1$ and $\xi = q = 0$ where $S_{0,0} \equiv 1$).
  \end{itemize}
  Consequently, $H \in H^p(\D)$ and $W \in H^p(\D)$ for every $1 \le p < \infty$, and $H$ continues holomorphically across every open arc of $\T \setminus \mathcal{J}$, where $\mathcal{J} \subset \T\setminus\{1\}$ is the finite set of jump discontinuities of the datum (the flip points $e^{\pm i\alpha}$ or $e^{\pm i\beta}$, plus $\zeta = -1$ for all four imaginary-datum factors).

  \item \emph{(Logarithmic divergence at jumps and nonzero regular boundary values.)} Near each jump point $\zeta \in \mathcal{J}$, $H(t) = C_\zeta\log(1 - \bar{\zeta}t) + O(1)$ uniformly on $\overline{\D}$ with $C_\zeta \in i\R\setminus\{0\}$ (real-datum jumps) or $C_\zeta \in \R\setminus\{0\}$ (imaginary-datum jumps), whence $|W(t)| \to +\infty$ uniformly as $t \to \zeta$ in $\overline{\D}$. On every point of $\T \setminus (\mathcal{J} \cup \{1\})$, $W$ is analytic and nonzero (in particular, at $t = -1$ for all four real-datum factors, $g_e(-1) \neq 0$ gives finite nonzero values such as $V_\alpha(-1) = 1$ and $G_b(-1) = \frac{1}{1-b} > 0$).

  \item \emph{(Boundary values at $t = 1$ and disc-algebra reciprocal bound.)} At $t = 1$, $W$ continues holomorphically across an arc containing $t = 1$. For the four families that never vanish at $t = 1$, direct evaluation gives strictly nonzero boundary values:
  \begin{align}
    U_b(1) &= \left\langle \sqrt{\frac{1+x}{2 D_b(x)}} \right\rangle > 0, &
    U_{\xi,q}(1) &= \left\langle \frac{\sqrt{(1+x)/2}}{S_{\xi,q}(x)} \right\rangle > 0, \nonumber\\
    G_b(1) &= \left\langle \frac{1}{\sqrt{D_b(x)}} \right\rangle > 0, &
    W_{\xi,q,\alpha}(1) &= -\frac{1}{1-a}\left\langle \frac{|x-a|}{S_{\xi,q}(x)} \right\rangle < 0.
    \label{eq:bdy_nonzero_at_1}
  \end{align}
  Whenever $W(1) = 0$ (which occurs for $V_{\pi/2}$, $\mu - U_0$ at $\mu = 2/\pi$, and along the $W(1) = 0$ loci of $W_{b,\beta}$ and $\widetilde{V}_{b,\alpha}$, including $W_{0,\pi/3}$ at $b = 0$), its boundary derivative is strictly nonzero:
  \begin{equation}
    V'_{\pi/2}(1) = -\frac{1}{2}, \qquad
    -U_0'(1) = -\frac{1}{2}, \qquad
    W'_{b,\beta}(1) = -\frac{1}{2(1+b)}, \qquad
    \widetilde{V}'_{b,\alpha}(1) = -\frac{1}{2(1+b)}.
    \label{eq:bdy_derivs}
  \end{equation}
  With $\nu \in \{0, 1\}$ counting the at-most-one simple interior zero $s \in (0, 1)$ of $W$ (Lemma~\ref{lem:zero_class}(3)), the cancelled reciprocal $\Phi_W(t) \equiv \frac{(1-t)(t-s)^\nu}{W(t)}$ (and $(t-s)^\nu/W(t)$ itself whenever $W(1) \neq 0$) extends continuously to all of $\overline{\D}$ (vanishing on $\mathcal{J}$), and therefore belongs to the disc algebra $A(\D) \subset H^\infty(\D)$ (ruling out any singular inner factor in $W$).

  \item \emph{(Master contour / principal-part identity.)} Let $M(t)$ be a rational function with real coefficients on $\R$, regular on $\C\setminus\{0\}$ with a pole of order at most $m \ge 1$ at $t = 0$, such that $M(t)/(1-t)$ is regular at $t = 1$ whenever $W(1) = 0$. For any $f \in \Fom(\mu)$ and corresponding extremizer $f_*$ (or $h, h_*$ in the gapless case), set $\mathcal{L}(t) \equiv M(t)\frac{f(t) - f_*(t)}{W(t)}$ (resp.\ $M(t)\frac{h(t) - h_*(t)}{W(t)}$). Let $c_{-m}, \dots, c_{-1} \in \R$ be the principal-part Laurent coefficients of $\mathcal{L}$ at $t = 0$ (order at most $m$), and let $R_s = \Res_{t=s}\mathcal{L}$ at any simple interior zero $s \in (0, 1)$ of $W$ ($R_s = 0$ if $\nu = 0$). Then
  \begin{equation}
    \widetilde{\mathcal{L}}(t) \;\equiv\; \mathcal{L}(t) - \sum_{k=1}^{m} c_{-k}(t^{-k} - t^k) - \frac{R_s}{t - s}
    \label{eq:L_tilde}
  \end{equation}
  belongs to $H^1(\D)$, and its Poisson mean at $t = 0$ gives the exact identity
  \begin{equation}
    \operatorname{CT}_0(\mathcal{L}) + \frac{R_s}{s}
    \;=\; \frac{1}{\pi}\int_0^\pi \RePart\mathcal{L}(e^{i\theta})\,d\theta.
    \label{eq:master_contour}
  \end{equation}
  (The same identity holds verbatim for any real-symmetric factor $W$ with $1/W \in H^\infty(\D)$ and $\nu = 0$.)
\end{enumerate}
\end{lemma}

\begin{proof}
(1)~Direct algebra on $\zeta = e^{\pm i\theta}$ gives $\frac{e^{i\theta}+t}{e^{i\theta}-t} + \frac{e^{-i\theta}+t}{e^{-i\theta}-t} = \frac{2(1-t^2)}{P_t(\cos\theta)}$ and $\frac{e^{i\theta}+t}{e^{i\theta}-t} - \frac{e^{-i\theta}+t}{e^{-i\theta}-t} = \frac{-4it\sin\theta}{P_t(\cos\theta)}$, verifying~\eqref{eq:schwarz_real}--\eqref{eq:schwarz_imag} for every factor in Table~\ref{tab:unification} as well as the listed boundary parameters $b = 0$, $q = 0$, and $c_s = 0$. Because each Schwarz integral reconstructs $H$ directly from its bounded boundary datum $g \in L^\infty(\T) \subset L^p(\T)$ ($1 < p < \infty$) with no singular harmonic component, M.~Riesz's conjugate-function theorem (\cite{Duren1970}, Thm.~4.1) places $H \in H^p(\D)$ for all $1 < p < \infty$. On any open arc of $\T\setminus\mathcal{J}$, real-analyticity of $g$ implies by Schwarz reflection that $H$ continues holomorphically across that arc. Near $t = 1$: in every real-datum case $g_e(\cos\theta)$ is real-analytic and vanishes at $\theta = 0$, so $H(1) = 0$ is a removable zero of $H(t)/(1-t)$ (and for $W_{\xi,q,\alpha}$, $H(0) = \langle g_e \rangle = 0$ removes $t = 0$); in every imaginary-datum case $g_o(e^{i\theta})$ is odd and real-analytic near $\theta = 0$, so $H$ is holomorphic at $t = 1$ (and for $U_b/t, W_{b,\beta}, U_{\xi,q}$, $H(0) = 0$ removes $t = 0$). Dividing an $H^p(\D)$ function by $1-t$ (away from the removable zero $t = 1$) or by $t$ preserves $H^p(\D)$ for all $1 \le p < \infty$.

(2)~At each jump point $\zeta = e^{i\theta_0} \in \mathcal{J}$ with jump $\Delta_\zeta \equiv g(e^{i(\theta_0+0)}) - g(e^{i(\theta_0-0)}) \neq 0$, the elementary step-function Schwarz integral $-\frac{\Delta_\zeta}{\pi i}\log(1-\bar{\zeta}t)$ (real-datum) or $-\frac{\Delta_\zeta}{\pi}\log(1-\bar{\zeta}t)$ (imaginary-datum) matches the jump $\Delta_\zeta$ at $\zeta$ and is smooth elsewhere on $\T$. Simultaneously subtracting these finitely many jump logarithms across all $\zeta \in \mathcal{J}$ leaves a piecewise smooth, continuous (hence Lipschitz, and therefore H\"older continuous in $\Lambda_\gamma$ for every $0 < \gamma < 1$) boundary datum on $\T$, whose Schwarz integral extends continuously to $\overline{\D}$ by Privalov's theorem (\cite{Duren1970}, Thm.~5.8). Thus $H(t) = C_\zeta\log(1-\bar{\zeta}t) + O(1)$ uniformly on $\overline{\D}$ near each $\zeta \in \mathcal{J}$ with $C_\zeta \neq 0$. Since the prefactor relating $H$ and $W$ is nonzero at every $\zeta \in \mathcal{J}$, $|W(t)| \to +\infty$ uniformly as $t \to \zeta$ in $\overline{\D}$. On $\T\setminus(\mathcal{J}\cup\{1\})$, the prescribed datum is strictly nonzero everywhere, so $W$ is analytic and nonzero at every point of $\T\setminus(\mathcal{J}\cup\{1\})$.

(3)~Evaluating the integral definitions at $t = 1$ using $P_1(x) = 2(1-x)$ immediately gives~\eqref{eq:bdy_nonzero_at_1} (in particular, in~\eqref{eq:W_top_zerofree}, $P_1(a) = 2(1-a)$ and $P_1(x) = 2(1-x)$ cancel $1-x$ to give $W_{\xi,q,\alpha}(1) < 0$ for all $(\xi,q) \in \Omega_{\mathrm{top}}$ and also at $q = 0, \xi \in [0, 1)$). To derive~\eqref{eq:bdy_derivs}, expand the real-symmetric holomorphic continuation of $H$ near $t = 1$:
\begin{itemize}
  \item \emph{Real-datum cases ($V_{\pi/2}$ and $\widetilde{V}_{b,\alpha}$ with $W(1) = 0$):} Writing $H(t) = (1-t)W(t) = W(1)(1-t) - W'(1)(1-t)^2 + O((1-t)^3)$ and substituting $1 - e^{i\theta} = -i\theta + \frac{1}{2}\theta^2 + O(\theta^3)$ gives
  \[
    \RePart H(e^{i\theta}) = \left(\frac{W(1)}{2} + W'(1)\right)\theta^2 + O(\theta^4).
  \]
  For $|\theta| < \alpha$, $\sgn(\cos\alpha - \cos\theta) = -1$, so $g_e(\cos\theta) = -(1-\cos\theta) = -\frac{1}{2}\theta^2 + O(\theta^4)$ (for $V_\alpha$) and $g_e(\cos\theta) = -\frac{1-\cos\theta}{\sqrt{D_b(\cos\theta)}} = -\frac{\theta^2}{2(1+b)} + O(\theta^4)$ (for $\widetilde{V}_{b,\alpha}$, using $\sqrt{D_b(1)} = 1 + b$). Setting $W(1) = 0$ matches the $\theta^2$ coefficients immediately: $V'_{\pi/2}(1) = -\frac{1}{2}$ and $\widetilde{V}'_{b,\alpha}(1) = -\frac{1}{2(1+b)}$.
  \item \emph{Imaginary-datum cases ($\mu - U_0$ at $\mu = 2/\pi$ and $W_{b,\beta}$ with $W(1) = 0$):} Expanding $H(e^{i\theta}) = H(1) + i\theta H'(1) + O(\theta^2)$ yields $\ImPart H(e^{i\theta}) = H'(1)\,\theta + O(\theta^3)$. For $H = \mu - U_0$, $g_o(e^{i\theta}) = -\sin(\theta/2) = -\frac{1}{2}\theta + O(\theta^3)$ gives $-U_0'(1) = H'(1) = -\frac{1}{2}$. For $H = t W_{b,\beta}$ with $W_{b,\beta}(1) = 0$ (including $b = 0, \beta = \pi/3$), $H'(1) = W'_{b,\beta}(1)$, while $g_o(e^{i\theta}) = -\frac{\sin(\theta/2)}{\sqrt{D_b(\cos\theta)}} = -\frac{\theta}{2(1+b)} + O(\theta^3)$ for $|\theta| < \beta$, giving $W'_{b,\beta}(1) = -\frac{1}{2(1+b)}$.
\end{itemize}
Now combine the four regions of $\overline{\D}$: (a)~in $\D$, Lemma~\ref{lem:zero_class} guarantees that $W$ has no zeros other than at most one simple zero $s \in (0, 1)$ (cancelling $(t-s)^\nu$); (b)~near $t = 1$, $W$ is analytic and either $W(1) \neq 0$ (so $(t-s)^\nu/W$ is regular at $t = 1$) or $W(1) = 0$ with $W'(1) \neq 0$ (cancelling $1-t$); (c)~on $\T\setminus(\mathcal{J}\cup\{1\})$, $W$ is analytic and nonvanishing; (d)~at each $\zeta \in \mathcal{J}$, $|W(t)| \to +\infty$ uniformly on $\overline{\D}$, so $\Phi_W(t) \to 0$ continuously. Thus $\Phi_W \in A(\D) \subset H^\infty(\D)$ (and $(t-s)^\nu/W \in A(\D) \subset H^\infty(\D)$ whenever $W(1) \neq 0$).

(4)~Set $B(t) \equiv t^m(t-s)^\nu$. Because $M$ is rational, regular on $\C\setminus\{0\}$, and has a pole of order at most $m$ at $t = 0$, the product $t^m M(t)$ is a polynomial (hence bounded on $\overline{\D}$). We split into two cases:
\begin{itemize}
  \item If $W(1) = 0$, then by hypothesis $M(t)/(1-t)$ is regular at $t = 1$, so $\frac{t^m M(t)}{1-t}$ is a polynomial and $B(t)\frac{M(t)}{W(t)} = \frac{t^m M(t)}{1-t}\,\Phi_W(t) \in H^\infty(\D)$.
  \item If $W(1) \neq 0$ (or directly if $1/W \in H^\infty(\D)$ with $\nu = 0$), then $(t-s)^\nu/W \in H^\infty(\D)$, so $B(t)\frac{M(t)}{W(t)} = \bigl(t^m M(t)\bigr)\frac{(t-s)^\nu}{W(t)} \in H^\infty(\D)$.
\end{itemize}
In both cases, $B(t)\mathcal{L}(t) = \bigl(B(t)M(t)/W(t)\bigr)(f - f_*) \in H^1(\D)$ since $f - f_* \in H^1(\D)$ (Theorem~\ref{thm:parabola_h1}(2)). Because $B(t)$ also clears the poles of $\sum_{k=1}^m c_{-k}(t^{-k}-t^k) + \frac{R_s}{t-s}$, the product $B(t)\widetilde{\mathcal{L}}(t)$ belongs to $H^1(\D)$ and is holomorphic on $\D$ with zeros of orders at least $m$ at $t = 0$ and $\nu$ at $t = s$. Since $B(t)$ differs from the finite Blaschke product $t^m\bigl(\frac{t-s}{1-st}\bigr)^\nu$ by the bounded invertible factor $(1-st)^\nu$, and dividing an $H^1(\D)$ function by a finite Blaschke product preserves $H^1(\D)$ (\cite{Duren1970}, Thm.~2.5), we conclude $\widetilde{\mathcal{L}} \in H^1(\D)$. Finally, real symmetry gives $c_{-k} \in \R$, so $\RePart(c_{-k}(e^{-ik\theta} - e^{ik\theta})) = 0$ on $\T$ for every $1 \le k \le m$, while $\frac{1}{2\pi}\int_0^{2\pi}\frac{d\theta}{e^{i\theta}-s} = 0$ for $|s| < 1$. Taking the $H^1(\D)$ Poisson mean $\widetilde{\mathcal{L}}(0) = \operatorname{CT}_0(\mathcal{L}) + \frac{R_s}{s}$ yields~\eqref{eq:master_contour}.
\end{proof}

\paragraph{Principal notation conventions.}
We reserve $p \in [1, \infty)$ for Hardy-space exponents $H^p(\D)$; $r \in (0, 1)$ for disc/dilation radii; $\ell \in \{0, 1\}$ for the leading $t$-power in~\eqref{eq:master_ansatz}; $(\xi, q) \in \Omega_{\mathrm{top}}$ for the quadratic self-inversive coefficients; $m_b \equiv \frac{4b}{(1+b)^2}$ for the elliptic parameter in $K(m_b), E(m_b)$; $\mu \equiv m/\tR \ge 0$ for the dimensionless mass gap; $\alpha, \beta \in (0, \pi)$ for boundary flip angles (distinct from dimensionful Taylor coefficients $\tal_{2n}$, with dimensionless $\ta_{2n} \equiv \tal_{2n}\tR^{2n-2}$); $D_b(x) = 1 + b^2 + 2bx$ for the linear boundary modulus; $\ta_4^{\min/\max}(c_g^2, \mu)$ for the gapped quartic envelopes; and $\mathcal{L}$ for meromorphic supporting duals. Local Taylor coefficients ($v_k, w_k, u_k$) are always scoped to the factor defined immediately above them.

% ==============================================================================
\section{All-Order Universal Gapless Lower Bound}
\label{sec:all_order_lower}

Before turning to the fixed-sound-speed quartic and sextic coefficient bodies, we establish our cleanest all-order result: every even Taylor coefficient $\ta_{2n}$ ($n \ge 2$) of a gapless squared dispersion in $\Fom(0)$ obeys the uniform sharp lower bound $\ta_{2n} \ge -8/\pi^2$, attained uniquely by an explicit single-valued dispersion. Because its proof uses only Lemmas~\ref{lem:subharmonic}, \ref{lem:tangent}, and~\ref{lem:bdy_regularity}(4) with a zero-free $H^\infty$-reciprocal factor $A_n$, it exhibits our meromorphic Hardy-space duality mechanism in its simplest form.

\begin{theorem}[All-Order Universal Gapless Lower Bound]
\label{thm:all_order_lower}
For every gapless squared dispersion $f(t) = \sum_{j=1}^\infty \ta_{2j} t^j \in \Fom(0)$ (at any sound speed $c_s \in [0, 1]$) and every integer $n \ge 2$,
\begin{equation}
  \ta_{2n} \;\ge\; -\frac{8}{\pi^2} \;\approx\; -0.81056947.
  \label{eq:all_order_lower}
\end{equation}
Equality holds uniquely in $\Fom(0)$ if and only if $f \equiv f_n \in \mathcal{S}(0)$, where
\begin{equation}
  \omega_n(k) \;\equiv\; \frac{2}{\pi}\,\frac{1 - k^2}{k}\arctan(k^n) \;\in\; \Fsingle,
  \qquad
  f_n(t) \;\equiv\; \omega_n(\sqrt{t})^2 \;=\; \frac{4}{\pi^2}(1 - t)^2 t^{n-1} A_n(t)^2,
  \label{eq:all_order_extremizer}
\end{equation}
with the real-symmetric holomorphic factor
\begin{equation}
  A_n(t) \;\equiv\; \frac{\arctan(t^{n/2})}{t^{n/2}}
  \;=\; \sum_{j=0}^\infty \frac{(-1)^j}{2j+1}\,t^{nj}
  \;=\; \int_0^1 \frac{du}{1 + u^2 t^n},
  \qquad t \in \D.
  \label{eq:An_def}
\end{equation}
In particular, allowing square-root branch points inside $\D$ does not relax the universal single-valued lower bound on $\ta_{2n}$ at any order $n \ge 2$.
\end{theorem}

\begin{proof}
Fix any integer $n \ge 2$. Since $|u^2 t^n| < 1$ for $(t, u) \in \D \times [0, 1]$, the series and integral representations~\eqref{eq:An_def} define a single-valued, real-symmetric holomorphic function $A_n$ on $\D$ (regardless of the parity of $n$). Thus $\omega_n(k) = \frac{2}{\pi}(1 - k^2) k^{n-1} A_n(k^2)$ is holomorphic on $|k| < 1$ with $\omega_n(0) = 0$ (since $n \ge 2$) and real on $(-1, 1)$, so $f_n(x) = \omega_n(\sqrt{x})^2 \ge 0$ on $(0, 1)$. On $k = e^{i\theta/2}$ with $\theta \in (0, \pi)$ and $\cos(n\theta/2) \neq 0$, write $B(\theta) \equiv \arctan(e^{in\theta/2}) = \frac{1}{2i}\log\frac{1 + i e^{in\theta/2}}{1 - i e^{in\theta/2}}$; since $\RePart\frac{1+iz}{1-iz} = \frac{1-|z|^2}{|1-iz|^2} > 0$ on $\D$ and $\frac{1+ie^{i\phi}}{1-ie^{i\phi}} = i\frac{\cos\phi}{1+\sin\phi}$ on $\T$, taking radial limits gives $\RePart B(\theta) = \frac{\pi}{4}\sgn(\cos(n\theta/2))$ and logarithmic singularities at the $n$ points $\cos(n\theta/2) = 0$. Consequently,
\begin{equation}
  w_n(\theta) \;\equiv\; \omega_n(e^{i\theta/2})
  \;=\; -\frac{4i}{\pi}\sin(\theta/2)\,B(\theta),
  \qquad
  \ImPart w_n(\theta) \;=\; -\sin(\theta/2)\,\sgn\!\bigl(\cos(n\theta/2)\bigr),
  \label{eq:wn_bdy}
\end{equation}
so $|\ImPart w_n(\theta)| = \sin(\theta/2)$ away from finitely many logarithmic points, placing $\omega_n \in H^p(\D)$ ($p < \infty$) and $f_n = \omega_n^2 \in \mathcal{S}(0) \subset \Fom(0)$ by Lemma~\ref{lem:subharmonic}. Because $A_n(t) = 1 + O(t^n)$ and $2n - 1 \ge n + 1 > n$ for $n \ge 2$, expanding~\eqref{eq:all_order_extremizer} gives
\[
  f_n(t) \;=\; \frac{4}{\pi^2}(1 - 2t + t^2) t^{n-1}\bigl(1 + O(t^n)\bigr)
  \;=\; \frac{4}{\pi^2}\,t^{n-1} - \frac{8}{\pi^2}\,t^n + \frac{4}{\pi^2}\,t^{n+1} + O(t^{2n-1}),
\]
so $\ta_{2n}(f_n) = -\frac{8}{\pi^2}$.

Next, for every $z \in \D$, $\RePart\frac{1}{1+z} = \frac{1 + \RePart z}{1 + 2\RePart z + |z|^2} > \frac{1}{2}$. Applying this pointwise to $z = u^2 t^n$ inside~\eqref{eq:An_def} yields $\RePart A_n(t) > \frac{1}{2}$ throughout $\D$, hence $1/A_n \in H^\infty(\D)$ with $\|1/A_n\|_{H^\infty(\D)} \le 2$. For an arbitrary $f \in \Fom(0)$, define the meromorphic supporting functional
\begin{equation}
  \mathcal{L}_n(t) \;\equiv\; -\frac{1 + t^n}{t^n A_n(t)}\bigl(f(t) - f_n(t)\bigr).
  \label{eq:Ln_dual}
\end{equation}
Its only possible pole in $\D$ is at $t = 0$ of order at most $n - 1$ (since $f(0) = f_n(0) = 0$). Because $(1 + t^n)/A_n(t) = 1 + \frac{4}{3}t^n + O(t^{2n}) = 1 + O(t^n)$, the origin constant term is exactly
\begin{equation}
  \operatorname{CT}_0(\mathcal{L}_n) \;=\; -\bigl(\ta_{2n}(f) - \ta_{2n}(f_n)\bigr)
  \;=\; -\left(\ta_{2n}(f) + \frac{8}{\pi^2}\right).
  \label{eq:Ln_CT0}
\end{equation}
On $t = e^{i\theta}$ ($\theta \in (0, \pi)$, $\cos(n\theta/2) \neq 0$), substituting $A_n(e^{i\theta}) = e^{-in\theta/2}B(\theta)$ and $1/B(\theta) = -\frac{4i}{\pi}\sin(\theta/2)/w_n(\theta)$ from~\eqref{eq:wn_bdy} gives
\[
  \mathcal{L}_n(e^{i\theta})
  \;=\; -2\cos(n\theta/2)\,\frac{f(e^{i\theta}) - f_n(e^{i\theta})}{B(\theta)}
  \;=\; \frac{8i}{\pi}\sin(\theta/2)\cos(n\theta/2)\,\frac{f(e^{i\theta}) - w_n(\theta)^2}{w_n(\theta)},
\]
and therefore
\begin{equation}
  \RePart\mathcal{L}_n(e^{i\theta})
  \;=\; -\frac{8}{\pi}\sin(\theta/2)\cos(n\theta/2)\,\ImPart\!\left(\frac{f(e^{i\theta}) - w_n(\theta)^2}{w_n(\theta)}\right)
  \;\le\; 0
  \label{eq:Ln_bdy_sign}
\end{equation}
a.e.\ on $(0, \pi)$: by~\eqref{eq:wn_bdy} and Lemma~\ref{lem:tangent} (with $d(e^{i\theta}) = 2\sin^2(\theta/2) = 2(\ImPart w_n)^2$), $\ImPart\bigl((f - w_n^2)/w_n\bigr)$ has the same sign as $\cos(n\theta/2)$ (namely $\ge 0$ when $\cos(n\theta/2) > 0$ so $\ImPart w_n < 0$, and $\le 0$ when $\cos(n\theta/2) < 0$ so $\ImPart w_n > 0$). Applying Lemma~\ref{lem:bdy_regularity}(4) (with pole order $m = n$, $\nu = 0$, $R_s = 0$, and $1/A_n \in H^\infty(\D)$) yields
\[
  -\left(\ta_{2n}(f) + \frac{8}{\pi^2}\right)
  \;=\; \operatorname{CT}_0(\mathcal{L}_n)
  \;=\; \frac{1}{\pi}\int_0^\pi \RePart\mathcal{L}_n(e^{i\theta})\,d\theta
  \;\le\; 0,
\]
proving~\eqref{eq:all_order_lower}. If $\ta_{2n}(f) = -\frac{8}{\pi^2}$, then $\RePart\mathcal{L}_n(e^{i\theta}) = 0$ a.e.\ on $(0, \pi)$; since $\sin(\theta/2)\cos(n\theta/2) \neq 0$ away from finitely many points, Lemma~\ref{lem:tangent} forces $f(e^{i\theta}) = w_n(\theta)^2 = f_n(e^{i\theta})$ a.e.\ on $(0, \pi)$ and hence on $\T$ by real symmetry, so $f \equiv f_n$ on $\D$ by the $H^1(\D)$ Poisson representation.
\end{proof}

As shown in Sections~\ref{sec:gapless_a4}--\ref{sec:gapless_2d}, $f_2 = t V_{\pi/2}^2$ is precisely the global quartic minimizer of Theorem~\ref{thm:lower_a4} ($c_s = 2/\pi$) and $f_3 = t^2 W_{0,\pi/3}^2$ is the universal sextic minimizer of Theorem~\ref{thm:a6_universal}(1) ($c_s = 0$), while for every $n \ge 3$ the unique minimizer $f_n$ has $c_s = 0$ and vanishing lower coefficients $\ta_2 = \dots = \ta_{2n-4} = 0$, $\ta_{2n-2} = \frac{4}{\pi^2}$. (At $n = 1$, $\omega_1(k) = \frac{2}{\pi} - U_0(k^2)$ is no longer gapless and instead coincides with the gapped lower-slope extremizer at $\mu = 2/\pi$ in Section~\ref{sec:gapped}.)

% ==============================================================================
\section{Gapless Quartic Bounds \texorpdfstring{$A_{\min/\max}(c_s)$}{Amin/max(cs)} and Branch-Point Separation}
\label{sec:gapless_a4}

We first determine the sharp bounds on the leading nonlinear coefficient $\ta_4(c_s)$ for every gapless squared dispersion $f(t) = t(c_s^2 + \ta_4 t + \dots) \in \Fom^{(0)}(c_s)$ and establish their exact relation to the single-valued class $\Fsingle$ of~\cite{PajerSalehian2026}.

\subsection{Exact Lower Bound \texorpdfstring{$A_{\min}(c_s)$}{Amin(cs)} and Global Minimum}

For $c_s \in [0, 1)$, let $\alpha \in (0, \alpha_0]$ uniquely solve Kepler's equation
\begin{equation}
  \alpha - \sin\alpha = \frac{\pi}{2}(1 - c_s)
  \quad\Longleftrightarrow\quad
  c_s(\alpha) = 1 - \frac{2}{\pi}(\alpha - \sin\alpha),
  \label{eq:kepler_alpha}
\end{equation}
where $\alpha_0 \approx 2.30988146$ solves $\alpha_0 - \sin\alpha_0 = \frac{\pi}{2}$ ($c_s(\pi/2) = 2/\pi$, $c_s(\alpha_0) = 0$). Define
\begin{equation}
  V_\alpha(t) \;\equiv\; \left(1 - \frac{2\alpha}{\pi}\right)
  + \frac{1-t}{\pi i\,t}\log\frac{1 - t e^{-i\alpha}}{1 - t e^{i\alpha}}
  = (1+t)\left\langle \frac{(1-x)\sgn(\cos\alpha - x)}{P_t(x)} \right\rangle,
  \qquad t \in \D.
  \label{eq:V_closed}
\end{equation}
Expanding at $t = 0$ gives $V_\alpha(t) = c_s + v_1 t + v_2 t^2 + \dots$ with
\begin{equation}
  v_1 = -\frac{2\sin\alpha(1-\cos\alpha)}{\pi},
  \qquad v_2 = \frac{4\cos\alpha + 1}{3}\,v_1,
  \qquad V_\alpha(1) = 1 - \frac{2\alpha}{\pi},
  \qquad V_\alpha(-1) = 1.
  \label{eq:V_taylor}
\end{equation}
On $t = e^{i\theta}$ ($\theta \in (0, \pi)\setminus\{\alpha\}$), $w_\alpha(\theta) \equiv e^{i\theta/2} V_\alpha(e^{i\theta})$ satisfies $\ImPart w_\alpha(\theta) = \sin(\theta/2)\sgn(\cos\alpha - \cos\theta)$ and $\RePart((1-e^{i\theta})V_\alpha(e^{i\theta})) = (1-\cos\theta)\sgn(\cos\alpha - \cos\theta)$. Since $V_\alpha \in H^p(\D)$ ($p < \infty$, Lemma~\ref{lem:bdy_regularity}(1)) and $V_\alpha(x)^2 \ge 0$ on $(0, 1)$, Lemma~\ref{lem:subharmonic} yields $f_-^{\mathrm{ext}}(t) \equiv t V_\alpha(t)^2 \in \Fom^{(0)}(c_s)$. Subtracting the kernel at $a = \cos\alpha$ gives
\begin{equation}
  V_\alpha(t) = \frac{1+t}{P_t(a)}\left[c_s - 2t\left\langle \frac{|x-a|(1-x)}{P_t(x)} \right\rangle\right].
  \label{eq:V_zero_rep}
\end{equation}
By Lemma~\ref{lem:zero_class}(3), $V_\alpha$ has no interior zeros and no zeros at finite regular boundary points for $c_s > 2/\pi$, a unique simple boundary zero at $t = 1$ for $c_s = 2/\pi$ (where $V_{\pi/2}(t) = \frac{2(1-t)}{\pi t}\arctan t$ connects directly to R\o nning's map~\eqref{eq:ronning_map} via $t V_{\pi/2}(t)^2 = -\frac{(1-t)^2}{2t}[p_{\mathrm{R}}(-t^2) - 1]$), a unique simple interior real zero $s \in (0, 1)$ with $V_\alpha'(s) < 0$ for $0 < c_s < 2/\pi$, and a unique simple zero at $t = 0$ for $c_s = 0$.

\begin{theorem}[Sharp Gapless Lower Bound $A_{\min}(c_s)$ and Global Minimum]
\label{thm:lower_a4}
For every $c_s \in [0, 1]$ and every $f(t) = t(c_s^2 + \ta_4 t + \dots) \in \Fom^{(0)}(c_s)$,
\begin{equation}
  \ta_4 \;\ge\; A_{\min}(c_s) \equiv -\frac{4 c_s}{\pi}\sin\alpha(1 - \cos\alpha),
  \qquad \alpha - \sin\alpha = \frac{\pi}{2}(1 - c_s),
  \label{eq:thm_Amin}
\end{equation}
with $A_{\min}(0) = A_{\min}(1) = 0$. For $c_s \in (0, 1)$, equality holds uniquely in $\Fom^{(0)}(c_s)$ iff $f = t V_\alpha^2$. Moreover, $A_{\min}(c_s)$ is real-analytic on $(0, 1)$, attains its unique global minimum $A_{\min}(2/\pi) = -8/\pi^2 = -p_{\mathrm{R}}'(0) \approx -0.810569$ at $c_{s,4}^* = 2/\pi$, and obeys
\begin{align}
  A_{\min}(c_s) &= -C_0\,c_s + O(c_s^2) \quad (c_s \to 0^+),
  \qquad C_0 \equiv \frac{4}{\pi}\sin\alpha_0(1-\cos\alpha_0) \approx 1.57492318, \label{eq:Amin_cs0} \\
  A_{\min}(c_s) &= -6 c_s(1-c_s) + \frac{2c_s}{5\pi}\bigl(3\pi(1-c_s)\bigr)^{5/3} + O\bigl((1-c_s)^{7/3}\bigr)
  \quad (c_s \to 1^-). \label{eq:Amin_cs1}
\end{align}
\end{theorem}

\begin{proof}
At $c_s = 0$, $h(0) = 0$ and $h(x) \ge 0$ on $(0, 1)$ force $\ta_4 = h'(0) \ge 0$ (non-uniquely attained by $f \equiv 0$ and $t V_{\alpha_0}^2$); at $c_s = 1$, $f(t) = t$ uniquely. Fix $c_s \in (0, 1)$ and $f = th \in \Fom^{(0)}(c_s)$, and set
\begin{equation}
  \mathcal{L}_-(t) \equiv (1-t)\left(\cos\alpha - \frac{t + t^{-1}}{2}\right)\frac{h(t) - V_\alpha(t)^2}{V_\alpha(t)}.
  \label{eq:L_minus}
\end{equation}
At $t = 0$, $\mathcal{L}_-(t)$ has no pole (since $h(0) = V_\alpha(0)^2 = c_s^2$) and constant term $\operatorname{CT}_0(\mathcal{L}_-) = -\frac{\ta_4 - A_{\min}(c_s)}{2c_s}$. At $t = 1$, the factor $1 - t$ cancels the simple zero of $V_{\pi/2}$. For $c_s < 2/\pi$, the simple pole at $t = s \in (0, 1)$ has favorable residue
\begin{equation}
  \frac{R_s}{s} = \left(\cos\alpha - \frac{s + s^{-1}}{2}\right)\frac{(1-s)\,h(s)}{s\,V_\alpha'(s)} \;\ge\; 0,
  \label{eq:lower_res_s}
\end{equation}
since $s + s^{-1} > 2 > 2\cos\alpha$, $V_\alpha'(s) < 0$, and $h(s) \ge 0$. On $\T$, $\RePart\mathcal{L}_-(e^{i\theta}) = 2\sin(\theta/2)(\cos\alpha - \cos\theta)\ImPart\bigl((\zeta - w_\alpha^2)/w_\alpha\bigr) \le 0$ a.e.\ on $(0, \pi)$ by Lemma~\ref{lem:tangent} (with $\zeta = e^{i\theta}h(e^{i\theta}) \in \mathcal{P}_{2\sin^2(\theta/2)}$). Lemma~\ref{lem:bdy_regularity}(4) therefore gives
\begin{equation}
  -\frac{\ta_4 - A_{\min}(c_s)}{2c_s} + \mathbf{1}_{c_s < 2/\pi}\frac{R_s}{s}
  = \frac{1}{\pi}\int_0^\pi \RePart\mathcal{L}_-(e^{i\theta})\,d\theta \;\le\; 0,
  \label{eq:lower_residue_id}
\end{equation}
forcing $\ta_4 \ge A_{\min}(c_s)$ with equality iff $f \equiv t V_\alpha^2$. Differentiating $A_{\min}(\alpha)$ gives $\frac{dA_{\min}}{d\alpha} = -\frac{4}{\pi}(1-\cos\alpha)\,B_0(\alpha)$ with $B_0(\alpha) \equiv c_s(\alpha)(1+2\cos\alpha) - \frac{2}{\pi}\sin\alpha(1-\cos\alpha)$; $B_0(\pi/2) = 0$, $B_0'(\alpha) = -\frac{4}{\pi}(1-\cos\alpha)(1+2\cos\alpha) - 2\sin\alpha\,c_s(\alpha) < 0$ on $(0, 2\pi/3]$, and both terms of $B_0$ are strictly negative on $(2\pi/3, \alpha_0]$, so $\alpha = \pi/2$ ($c_{s,4}^* = 2/\pi$) is the unique global minimum.
\end{proof}

\subsection{Exact Upper Bound \texorpdfstring{$A_{\max}(c_s)$}{Amax(cs)} and Global Supporting Line}

For $c_s \in (0, 1)$, let $\gamma \in (0, \pi/2)$ uniquely solve
\begin{equation}
  c_s(\gamma) = \frac{2}{\pi}\,\frac{\gamma - \sin\gamma\cos\gamma}{\sin^2\gamma},
  \qquad b \equiv \tan^2(\gamma/2) \in (0, 1),
  \qquad m_b \equiv \sin^2\gamma = \frac{4b}{(1+b)^2} \in (0, 1).
  \label{eq:upper_param}
\end{equation}
Monotonicity of $\gamma \mapsto c_s(\gamma)$ from $0$ to $1$ on $(0, \pi/2)$ is immediate from
\begin{equation}
  \frac{dc_s}{d\gamma} = \frac{4}{\pi}\,\frac{\sin\gamma - \gamma\cos\gamma}{\sin^3\gamma} \;>\; 0,
  \label{eq:dcs_dgamma}
\end{equation}
since $\tan\gamma > \gamma$ on $(0, \pi/2)$. Define $U_b(t) = \sum_{k=1}^\infty u_k t^k$ and the branch-point extremizer
\begin{equation}
  \frac{U_b(t)}{t} \equiv \left\langle \frac{(1-x)\sqrt{2(1+x)}}{\sqrt{D_b(x)}\,P_t(x)} \right\rangle,
  \qquad
  h_+(t) \equiv (t+b)(1+bt)\left(\frac{U_b(t)}{t}\right)^2,
  \qquad f_+^{\mathrm{ext}}(t) \equiv t\,h_+(t).
  \label{eq:h_plus_def}
\end{equation}
By Lemmas~\ref{lem:zero_class}(2) and~\ref{lem:bdy_regularity}(2)--(3), $U_b(t)/t$ is zero-free in $\D$ with nonzero regular boundary values on $\T\setminus\{-1\}$ and logarithmic divergence $U_b(t) = \frac{2}{\pi(1-b)}\log(1+t) + O(1)$ at $t = -1$, so $t/U_b(t) \in A(\D) \subset H^\infty(\D)$. By~\eqref{eq:lin_blaschke}, $f_+^{\mathrm{ext}}(e^{i\theta}) = (\sqrt{D_b(\cos\theta)}\,U_b(e^{i\theta}))^2 \equiv w_+(\theta)^2$ with $\ImPart w_+(\theta) = \sin(\theta/2)$, so Lemma~\ref{lem:subharmonic} places $f_+^{\mathrm{ext}} \in \Fom^{(0)}(c_s)$ despite its simple zero at $t = -b \in (-1, 0)$ (imaginary-$k$ branch points $k = \pm i\sqrt{b}$ of $\omega(k)$). Substituting $x = 1 - 2y^2$ ($y = \sin(\theta/2) \in [0, 1]$, $\sqrt{D_b} = (1+b)\sqrt{1 - m_b y^2}$) expresses $u_1 = \frac{8}{\pi(1+b)}I_2$ and $u_2 = \frac{16}{\pi(1+b)}(I_2 - 2I_4)$ in terms of $I_2 = \int_0^1 \frac{y^2\,dy}{\sqrt{1 - m_b y^2}}$ and $I_4 = \int_0^1 \frac{y^4\,dy}{\sqrt{1 - m_b y^2}}$; integrating $\frac{d}{dy}(y^3\sqrt{1 - m_b y^2})$ gives $3I_2 - 4m_b I_4 = \cos\gamma$, which yields
\begin{equation}
  \varrho_b \equiv \frac{u_2}{u_1} = -1 - 3\cot^2\gamma + \frac{4\cot\gamma}{\pi c_s},
  \qquad
  A_{\max}(c_s) \equiv (1+b^2)u_1^2 + 2bu_1u_2 = \frac{8 c_s \cot\gamma}{\pi} - 2 c_s^2\cot^2\gamma.
  \label{eq:Amax_def}
\end{equation}

\begin{theorem}[Global Upper Supporting Lines, Sharp Bound $A_{\max}(c_s)$, and Universal Ceiling]
\label{thm:upper_a4}
For every $b \in [0, 1)$ (with $c_{s,b} = \sqrt{b}\,u_1$, $A_b = A_{\max}(c_{s,b})$) and \emph{every} $f(t) = t(c_s^2 + \ta_4 t + \dots) \in \Fom$ at \emph{any} $c_s \in [0, 1]$:
\begin{equation}
  \ta_4 \;\le\; A_b + \varrho_b\bigl(c_s^2 - c_{s,b}^2\bigr),
  \label{eq:global_support_line}
\end{equation}
with equality uniquely iff $f \equiv f_+^{\mathrm{ext}}$. In particular: (i)~setting $c_{s,b} = c_s$ proves $\ta_4 \le A_{\max}(c_s)$ across $c_s \in [0, 1]$; (ii)~setting $b = 0$ ($u_1 = \frac{8}{3\pi}$, $u_2 = -\frac{16}{15\pi}$) proves the global supporting line
\begin{equation}
  \ta_4 \;\le\; \frac{64}{9\pi^2} - \frac{2}{5}c_s^2 \;\le\; \frac{64}{9\pi^2} \;\approx\; 0.720506
  \qquad \forall c_s \in [0, 1],
  \label{eq:universal_upper_line}
\end{equation}
shrinking the universal gapless window from $[-1, 1]$ to $[-\frac{8}{\pi^2}, \frac{64}{9\pi^2}]$; and (iii)~at $b = 1/3$ ($\gamma = \pi/3$, Benchmark~B), $c_s = \frac{8}{9} - \frac{2\sqrt{3}}{3\pi} \approx 0.521336$ and $A_{\max}(c_s) = c_s(\frac{32}{9} - \frac{14}{3}c_s) \approx 0.585280$.
\end{theorem}

\begin{proof}
Since $t/U_b \in H^\infty(\D)$, $\mathcal{L}_b(t) \equiv \frac{t(h(t) - h_+(t))}{U_b(t)} \in H^1(\D)$ directly. Real symmetry drops $\mathcal{L}_b(0) \in \R$ from sine extraction:
\begin{equation}
  \frac{\ta_4 - A_b}{u_1} - \frac{u_2}{u_1^2}(c_s^2 - c_{s,b}^2) = \mathcal{L}_b'(0)
  = \frac{2}{\pi}\int_0^\pi \ImPart \mathcal{L}_b(e^{i\theta})\,\sin\theta\,d\theta.
  \label{eq:upper_cauchy}
\end{equation}
On $\T$, $\ImPart \mathcal{L}_b(e^{i\theta}) = \sqrt{D_b(\cos\theta)}\,\ImPart\bigl((\zeta - w_+^2)/w_+\bigr) \le 0$ a.e.\ by Lemma~\ref{lem:tangent}. Multiplying by $u_1 > 0$ proves~\eqref{eq:global_support_line} with equality uniquely at $f \equiv f_+^{\mathrm{ext}}$.
\end{proof}

\subsection{Single-Valued Baseline and Strict Branch-Point Separation}
\label{sec:omega_and_dichotomy}

For odd single-valued dispersions $\omega(k) = c_s k + \sum_{n=1}^\infty a_{2n+1} k^{2n+1} \in \Fsingle$, Pajer and Salehian~\cite{PajerSalehian2026} established the exact bounds
\begin{equation}
  a_3^{\min}(c_s) \le a_3 \le a_3^{\max}(c_s),
  \qquad a_3^{\max/\min}(c_s) = \pm\frac{4}{\pi}\sin(2\phi_\pm)\sin^2\phi_\pm,
  \qquad 2\phi_\pm - \sin(2\phi_\pm) = \frac{\pi}{2}(1 \pm c_s),
  \label{eq:a3_exact}
\end{equation}
with universal ceiling $|a_3| \le M_3 = \frac{3\sqrt{3}}{2\pi} \approx 0.826993$. Comparing~\eqref{eq:a3_exact} with~\eqref{eq:thm_Amin} via $\alpha = 2\phi_-$ yields the exact identity
\begin{equation}
  A_{\min}(c_s) \;\equiv\; 2 c_s\,a_3^{\min}(c_s) \qquad \forall c_s \in [0, 1].
  \label{eq:Amin_eq_2cs_a3min}
\end{equation}
Because Theorem~\ref{thm:lower_a4} proves optimality over the strictly larger class $\Fom(0)$, square-root branch points cannot lower $\ta_4$ below the single-valued floor. On the upper side, however, branch points strictly enlarge the allowed set even after taking closed convex hulls:

\begin{theorem}[Strict Gapless Branch-Point Separation $\Fom(0) \supsetneq \overline{\conv}(\mathcal{S}(0))$]
\label{thm:dichotomy}
Let $\mathcal{S}(0) \equiv \{f(k^2) = \omega(k)^2 : \omega \in \Fsingle,\; \omega(0)=0,\; \omega^2 \text{ even}\}$, equipped with the compact-open topology on $\D$.
\begin{enumerate}
  \item \emph{(Strict inclusion.)} For every $c_s \in (0, 1)$, the upper extremizer $f_+^{\mathrm{ext}}$ strictly maximizes a continuous linear functional over $\Fom(0)$ that cannot be attained on the compact set $\mathcal{S}(0)$; consequently $\Fom(0) \supsetneq \overline{\conv}(\mathcal{S}(0))$.
  \item \emph{(Quantified separation over $\overline{\conv}(\mathcal{S}(0))$.)} Every $\omega$ generating an element of $\mathcal{S}(0)$ is purely odd or purely even (the latter forcing $c_s = 0$ and $\ta_4 \le M_2^2 = \frac{64}{9\pi^2} = A_{\max}(0)$). Over $\overline{\conv}(\mathcal{S}(0))$, the sharp upper bound on $\ta_4$ at $c_s$ is the upper concave envelope $\widehat{G}(c_s^2)$ of $G(0) = \frac{64}{9\pi^2}$ and $G(x) = 2\sqrt{x}\,a_3^{\max}(\sqrt{x})$ ($x \in (0, 1]$), consisting of a single tangent segment on $[0, c_T^2]$ followed by $G(x)$ on $[c_T^2, 1]$, where $c_T \approx 0.745340$ uniquely solves $c_T a_3^{\max}(c_T) - c_T^2 (a_3^{\max})'(c_T) = \frac{64}{9\pi^2}$. For every $c_s \in (0, 1)$, $A_{\max}(c_s) - \widehat{G}(c_s^2) > 0$ strictly (with numerical peak estimate $+0.034872$ near $c_s = 0.568407$).
\end{enumerate}
\end{theorem}

\begin{proof}
(1)~For any $c_s \in (0, 1)$, $f_+^{\mathrm{ext}}$ is the unique global maximizer of the continuous linear functional $L_b(f) \equiv h'(0) - \varrho_b h(0)$ over $\Fom(0)$ (Theorem~\ref{thm:upper_a4}). Every $\omega \in \Fsingle$ with $\omega(0) = 0$ satisfies $|\omega(k)| \le \frac{2|k|}{(1-|k|)^2}$ on $|k| < 1$ via Robertson's representation~\cite{Robertson1935} for $k \pm \omega(k)$, so $\Fsingle \cap \{\omega(0)=0\}$ is compact in the compact-open topology, and $\mathcal{S}(0)$ is compact as the continuous image of a closed subset under $\omega \mapsto \omega^2$. Since $f_+^{\mathrm{ext}} \notin \mathcal{S}(0)$ (owing to its simple zero at $t = -b$), $\max_{f\in\mathcal{S}(0)} L_b(f) < L_b(f_+^{\mathrm{ext}})$ strictly; the same strict inequality passes to $\overline{\conv}(\mathcal{S}(0))$, proving $\Fom(0) \supsetneq \overline{\conv}(\mathcal{S}(0))$ and $\widehat{G}(c_s^2) < A_{\max}(c_s)$ for all $c_s \in (0, 1)$.

(2)~The identity theorem on $(\omega(-k) - \omega(k))(\omega(-k)+\omega(k)) \equiv 0$ forces pure parity; for even $\omega(k) = U(k^2)$, $|\beta_2| \le M_2 = \frac{8}{3\pi}$ (attained by $U_0$). Writing $a(c) = a_3^{\max}(c)$ with $\alpha_+ = 2\phi_+ \in [\alpha_0, \pi)$ gives $a'(c) = 1 + 2\cos\alpha_+ < 0$ and $a''(c) = -\pi\sin\alpha_+/(1-\cos\alpha_+) < 0$, whence $G''(x) = (c a'(c) - a(c) + c^2 a''(c))/(2c^3) < 0$ on $(0, 1]$, proving strict concavity of $G$ on $(0, 1]$. Moreover, $\varphi(c) \equiv c a(c) - c^2 a'(c)$ increases strictly on $(0, 1)$ (as $\varphi'(c) = a(c) - c a'(c) - c^2 a''(c) > 0$) from $\lim_{c\downarrow 0}\varphi(c) = 0$ to $\lim_{c\uparrow 1}\varphi(c) = 1$ (since $a(1) = 0, a'(1) = -1$); because $\frac{64}{9\pi^2} \in (0, 1)$, the tangency $c_T$ exists and is unique.
\end{proof}

Table~\ref{tab:a4_main} compares $A_{\min/\max}(c_s)$ against~\eqref{eq:cmm_gapless} and the combined elementary-plus-CMM floor $\max\bigl(-(2c_s + c_s^2), -\min[3(1-c_s^2), 1]\bigr)$ (Section~\ref{sec:physics}), while Figure~\ref{fig:gapless_a4_uv} plots the envelope alongside two explicit reference models from~\cite{CMM2026}: the relativistic $U(1)$ superfluid phonon $f_{U(1)}(t) = t + 2(1-c_s^2)(1 - \sqrt{1+t})$ (with $\ta_4 = \frac{1-c_s^2}{4}$, $\ta_6 = -\frac{1-c_s^2}{8}$) and the Drude--Lorentz ($c_r = 0$) branch $f_{\mathrm{DL}}(t) = \frac{1}{2}\bigl(1 + t - \sqrt{1 + 2(1-2c_s^2)t + t^2}\bigr)$ (with $\ta_4 = -c_s^2(1-c_s^2)$, $\ta_6 = c_s^2(1-c_s^2)(1-2c_s^2)$).

\begin{table}[htbp]
\centering
\caption{Exact gapless quartic bounds $A_{\min}(c_s) \le \ta_4 \le A_{\max}(c_s)$ (Theorems~\ref{thm:lower_a4}--\ref{thm:upper_a4}) versus~\cite{CMM2026} Eq.~(2.73) and the combined elementary-plus-CMM lower bound $\max\bigl(-(2c_s + c_s^2),\, -\min[3(1-c_s^2), 1]\bigr)$ (Section~\ref{sec:physics}).}
\label{tab:a4_main}
\footnotesize\setlength{\tabcolsep}{5.2pt}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
$c_s$ & CMM $\ta_4^{\min}$ & CMM + Elem. & \textbf{Exact $A_{\min}(c_s)$} & CMM $\ta_4^{\max}$ & \textbf{Exact $A_{\max}(c_s)$} \\
\midrule
$0.00000$ & $-1.00000$ & $0.00000$ & $\mathbf{0.000000}$ & $1.00000$ & $\mathbf{0.720506}$ ($\frac{64}{9\pi^2}$) \\
$0.01000$ & $-1.00000$ & $-0.02010$ & $\mathbf{-0.015817}$ & $0.99990$ & $\mathbf{0.720466}$ \\
$0.02100$ (Bench.) & $-1.00000$ & $-0.04244$ & $\mathbf{-0.033367}$ & $0.99956$ & $\mathbf{0.720330}$ \\
$0.05000$ & $-1.00000$ & $-0.10250$ & $\mathbf{-0.080305}$ & $0.99750$ & $\mathbf{0.719504}$ \\
$0.10000$ & $-1.00000$ & $-0.21000$ & $\mathbf{-0.162989}$ & $0.99000$ & $\mathbf{0.716468}$ \\
$0.25000$ & $-1.00000$ & $-0.56250$ & $\mathbf{-0.413026}$ & $0.93750$ & $\mathbf{0.694041}$ \\
$0.50000$ & $-1.00000$ & $-1.00000$ & $\mathbf{-0.745825}$ & $0.75000$ & $\mathbf{0.597982}$ \\
$0.52134$ (Bench.~B) & $-1.00000$ & $-1.00000$ & $\mathbf{-0.763431}$ & $0.72821$ & $\mathbf{0.585280}$ \\
$0.63662$ ($2/\pi$) & $-1.00000$ & $-1.00000$ & $\mathbf{-0.810569}$ ($-\frac{8}{\pi^2}$) & $0.59472$ & $\mathbf{0.500876}$ \\
$0.75000$ & $-1.00000$ & $-1.00000$ & $\mathbf{-0.752584}$ & $0.43750$ & $\mathbf{0.387584}$ \\
$0.90000$ & $-0.57000$ & $-0.57000$ & $\mathbf{-0.439806}$ & $0.19000$ & $\mathbf{0.180816}$ \\
$0.95000$ & $-0.29250$ & $-0.29250$ & $\mathbf{-0.251237}$ & $0.09750$ & $\mathbf{0.095102}$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[htbp]
  \centering
  \includegraphics[width=0.96\textwidth]{figs/fig1_gapless_a4_and_uv.pdf}
  \caption{\textbf{(a)} Exact gapless quartic envelope $A_{\min}(c_s) \le \ta_4 \le A_{\max}(c_s)$ (blue shaded) versus~\cite{CMM2026} Eq.~(2.73) (gray dashed), the global supporting line $\frac{64}{9\pi^2}-\frac{2}{5}c_s^2$ (blue dotted), and the $U(1)$ superfluid and Drude--Lorentz ($c_r=0$) models. \textbf{(b)} Maximum causal-analytic radius $\tR_{\max}|\tal_4|^{1/2}$: for $\tal_4 < 0$, $\tR_{\max} \equiv R_{\max}$ identically (at $c_s = 0.021$, $4.85\times$ of the annotated $5.47\times$ tightening over~\cite{CMM2026} follows from elementary real-axis positivity~\eqref{eq:elem_positivity}, and $1.13\times$ from Theorem~\ref{thm:lower_a4}); inset shows the strictly positive branch-point separation $A_{\max}(c_s) - \widehat{G}(c_s^2) > 0$.}
  \label{fig:gapless_a4_uv}
\end{figure}

% ==============================================================================
\section{Joint Gapless \texorpdfstring{$(\ta_4, \ta_6)$}{(a4, a6)} Bodies and Universal \texorpdfstring{$\ta_6$}{a6} Interval}
\label{sec:gapless_2d}

We now determine the complete joint two-dimensional coefficient body $\mathcal{K}_2(c_s) \equiv \{(\ta_4, \ta_6) : f \in \Fom^{(0)}(c_s)\}$ at every $c_s \in [0, 1]$, the sharp two-phase envelopes $\ta_6^{\min/\max}(c_s)$, and the sharp universal $\ta_6$ interval (whose lower endpoint recovers the $n = 3$ case of Theorem~\ref{thm:all_order_lower}). For every $c_s \in (0, 1)$, $\mathcal{K}_2(c_s)$ is a compact convex region bounded by two corners $h_- = V_\alpha^2$ and $h_+ = (t+b)(1+bt)(U_b/t)^2$ joined by two real-analytically parametrized boundary arcs; the degenerate endpoint bodies $\mathcal{K}_2(0)$ and $\mathcal{K}_2(1)$ have distinct geometry and are characterized separately in Proposition~\ref{prop:cs0_lens}.

\subsection{Bottom and Top Boundary Families and Global Coverage}

\paragraph{Bottom arc ($h_{\mathrm{bot}} = (t+b)(1+bt)W_{b,\beta}^2$).}
For $b \in [0, 1)$ and $\beta \in (0, \pi)$, let $a \equiv \cos\beta$ and $K_b(x) \equiv (1-x)\sqrt{2(1+x)}/\sqrt{D_b(x)} > 0$. Define the one-flip imaginary-datum factor
\begin{equation}
  W_{b,\beta}(t) \;\equiv\; \left\langle \frac{K_b(x)\sgn(a - x)}{P_t(x)} \right\rangle
  = \frac{1}{P_t(a)}\left[w_0 - 2t\left\langle \frac{|x-a|\,K_b(x)}{P_t(x)} \right\rangle\right]
  \label{eq:W_bot}
\end{equation}
with Taylor expansion $W_{b,\beta}(t) = w_0 + w_1 t + w_2 t^2 + \dots$ on the branch $w_0 = \langle K_b(x)\sgn(a-x) \rangle > 0$ (so $c_s = \sqrt{b}\,w_0$), and set $h_{\mathrm{bot}}(t) \equiv (t+b)(1+bt)W_{b,\beta}(t)^2$. By Lemmas~\ref{lem:subharmonic} and~\ref{lem:zero_class}(1), $t h_{\mathrm{bot}} \in \Fom^{(0)}(c_s)$ with
\begin{equation}
  \ta_4^{\mathrm{bot}} = (1+b^2)w_0^2 + 2b w_0 w_1, \qquad
  \ta_6^{\mathrm{bot}} = b w_0^2 + 2(1+b^2)w_0 w_1 + b(w_1^2 + 2 w_0 w_2).
  \label{eq:bot_coeffs}
\end{equation}
By Lemma~\ref{lem:zero_class}(3), $W_{b,\beta}$ has at most one zero in $\D$, necessarily positive, real, and simple ($s \in (0, 1)$ with $W_{b,\beta}'(s) < 0$).

\paragraph{Top arc ($h_{\mathrm{top}} = Q_{\xi,q} W_{\xi,q,\alpha}^2$).}
Introduce the open quadratic self-inversive parameter domain
\begin{equation}
  \Omega_{\mathrm{top}} \;\equiv\; \bigl\{(\xi, q) \in \R^2 : 0 < q < 1,\; -2\sqrt{q} < \xi < 1+q\bigr\}.
  \label{eq:Omega_top}
\end{equation}
Here $P(t) = t^2 + \xi t + q$ has a complex-conjugate pair of zeros in $\D$ for $-2\sqrt{q} < \xi < 2\sqrt{q}$, a double negative real zero at $\xi = 2\sqrt{q}$, and two distinct negative real zeros in $(-1, 0)$ for $2\sqrt{q} < \xi < 1 + q$. For every $(\xi, q) \in \Omega_{\mathrm{top}}$, $S_{\xi,q}(x) = |e^{2i\theta} + \xi e^{i\theta} + q| > 0$ on $[-1, 1]$, so the strictly positive weight $(1-x)/S_{\xi,q}(x)\,d\rho(x)$ has a unique median $a = \cos\alpha \in (-1, 1)$ satisfying the compatibility condition
\begin{equation}
  m_0(\xi, q, \alpha) \;\equiv\; \left\langle \frac{(1-x)\sgn(\cos\alpha - x)}{S_{\xi,q}(x)} \right\rangle = 0.
  \label{eq:top_compat}
\end{equation}
Define $W_{\xi,q,\alpha}$ by $(1-t)t W_{\xi,q,\alpha}(t) = (1-t^2)\langle \frac{(1-x)\sgn(a-x)}{S_{\xi,q}(x)P_t(x)} \rangle$. By Lemma~\ref{lem:zero_class}(4),
\begin{equation}
  W_{\xi,q,\alpha}(t) \;=\; -\frac{2(1+t)}{P_t(a)}\left\langle \frac{|x-a|(1-x)}{S_{\xi,q}(x)\,P_t(x)} \right\rangle,
  \qquad w_0 = -2\left\langle \frac{|x-a|(1-x)}{S_{\xi,q}(x)} \right\rangle < 0,
  \label{eq:W_top_zerofree}
\end{equation}
so $W_{\xi,q,\alpha}$ is strictly zero-free throughout $\D$. Setting $h_{\mathrm{top}}(t) \equiv Q_{\xi,q}(t)W_{\xi,q,\alpha}(t)^2$ yields $t h_{\mathrm{top}} \in \Fom^{(0)}(c_s)$ with $c_s = -\sqrt{q}\,w_0 > 0$ and
\begin{equation}
  \ta_4^{\mathrm{top}} = \xi(1+q)w_0^2 + 2q w_0 w_1, \qquad
  \ta_6^{\mathrm{top}} = (1+\xi^2+q^2)w_0^2 + 2\xi(1+q)w_0 w_1 + q(w_1^2 + 2w_0 w_2).
  \label{eq:top_coeffs}
\end{equation}

\begin{theorem}[Supporting Lines, Global Coverage, and Corner Slope Limits of $\mathcal{K}_2(c_s)$]
\label{thm:2d_lens}
Fix any $c_s \in (0, 1)$.
\begin{enumerate}
  \item \emph{(Bottom-arc supporting lines.)} For every $(b, \beta)$ with $\sqrt{b}\,w_0 = c_s$ and every $f = th \in \Fom^{(0)}(c_s)$,
  \begin{equation}
    \ta_6 - \ta_6^{\mathrm{bot}} \;\ge\; \left(2\cos\beta + \frac{w_1}{w_0}\right)\bigl(\ta_4 - \ta_4^{\mathrm{bot}}\bigr),
    \label{eq:bot_line}
  \end{equation}
  with equality uniquely iff $h \equiv h_{\mathrm{bot}}$.
  \item \emph{(Top-arc supporting lines.)} For every $(\xi, q) \in \Omega_{\mathrm{top}}$ with $\alpha$ fixed by~\eqref{eq:top_compat} and $-\sqrt{q}\,w_0 = c_s$, and every $f = th \in \Fom^{(0)}(c_s)$,
  \begin{equation}
    \ta_6 - \ta_6^{\mathrm{top}} \;\le\; \left(1 + 2\cos\alpha + \frac{w_1}{w_0}\right)\bigl(\ta_4 - \ta_4^{\mathrm{top}}\bigr),
    \label{eq:top_line}
  \end{equation}
  with equality uniquely iff $h \equiv h_{\mathrm{top}}$.
  \item \emph{(Global coverage and corner slope convergence.)} The maps $\Phi_{\mathrm{bot}}(b, \beta) \equiv (c_s, \ta_4^{\mathrm{bot}})$ on $\Omega_{\mathrm{bot}} \equiv \{(b, \beta) \in (0, 1) \times (0, \pi) : w_0(b, \beta) > 0\}$ and $\Phi_{\mathrm{top}}(\xi, q) \equiv (c_s(\xi,q), \ta_4^{\mathrm{top}}(\xi,q))$ on $\Omega_{\mathrm{top}}$ are homeomorphisms onto the open interior $\mathcal{U} \equiv \{(c_s, \ta_4) : 0 < c_s < 1,\; A_{\min}(c_s) < \ta_4 < A_{\max}(c_s)\}$, and each fixed-$c_s$ arc is real-analytically parametrized. Moreover, along every fixed-$c_s$ top-arc curve approaching the left corner $h_- = V_\alpha^2$, the supporting slope $1 + 2\cos\alpha_n + w_{1,n}/w_{0,n}$ converges to
  \begin{equation}
    \lim_{\ta_4 \downarrow A_{\min}(c_s)} \left(1 + 2\cos\alpha_n + \frac{w_{1,n}}{w_{0,n}}\right)
    \;=\; \begin{cases}
      1 + 2\cos\alpha + s(\alpha) + s(\alpha)^{-1} + \dfrac{v_1(\alpha)}{c_s}, & 0 < c_s < 2/\pi, \\[6pt]
      3 + 2\cos\alpha + \dfrac{v_1(\alpha)}{c_s}, & 2/\pi \le c_s < 1.
    \end{cases}
    \label{eq:top_corner_slope_limit}
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
We structure the proof into five modular steps: (1)~supporting lines for the bottom and top arcs, (2)~global coverage and homeomorphism for the bottom family, (3)~openness and global injectivity for the top family, (4)~exhaustive five-stratum properness of the top family relative to $\mathcal{U}$, and (5)~real-analytic fixed-$c_s$ parametrization and corner slope convergence.

\medskip
\noindent\textbf{Step 1 (Supporting lines: Parts~(1) and~(2)).}
For the bottom arc, define $N_\beta(t) \equiv \frac{(1-t^2)P_t(\cos\beta)}{4t^2}$, which obeys $N_\beta(1) = 0$ and $N_\beta(e^{i\theta}) = i\sin\theta(\cos\beta - \cos\theta)$ on $\T$, and set
\[
  \mathcal{L}_{\mathrm{bot}}(t) \;\equiv\; N_\beta(t)\,\frac{h(t) - h_{\mathrm{bot}}(t)}{W_{b,\beta}(t)}.
\]
At fixed $c_s$, write $h(t) - h_{\mathrm{bot}}(t) = \delta\ta_4\,t + \delta\ta_6\,t^2 + O(t^3)$ with $\delta\ta_{2k} \equiv \ta_{2k} - \ta_{2k}^{\mathrm{bot}}$. Expanding $1/W_{b,\beta}(t) = \frac{1}{w_0}\bigl(1 - \frac{w_1}{w_0}t + O(t^2)\bigr)$ and $N_\beta(t) = \frac{1}{4}t^{-2} - \frac{\cos\beta}{2}t^{-1} + O(1)$ gives a simple pole at $t = 0$ and exact constant term
\[
  \operatorname{CT}_0(\mathcal{L}_{\mathrm{bot}})
  \;=\; \frac{1}{4w_0}\left[\delta\ta_6 - \left(2\cos\beta + \frac{w_1}{w_0}\right)\delta\ta_4\right].
\]
On $t = e^{i\theta}$ ($\theta \in (0, \pi)\setminus\{\beta\}$), writing $w_{\mathrm{bot}}(\theta) \equiv \sqrt{D_b(\cos\theta)}\,e^{i\theta}W_{b,\beta}(e^{i\theta})$ gives $e^{i\theta}h_{\mathrm{bot}}(e^{i\theta}) = w_{\mathrm{bot}}(\theta)^2$ with $\ImPart w_{\mathrm{bot}}(\theta) = \sin(\theta/2)\sgn(\cos\beta - \cos\theta)$ by~\eqref{eq:schwarz_imag} and Lemma~\ref{lem:zero_class}(1). Hence, with $\zeta = e^{i\theta}h(e^{i\theta}) \in \mathcal{P}_{2\sin^2(\theta/2)}$,
\[
  \RePart\mathcal{L}_{\mathrm{bot}}(e^{i\theta})
  \;=\; -\sin\theta\,(\cos\beta - \cos\theta)\sqrt{D_b(\cos\theta)}\,\ImPart\!\left(\frac{\zeta - w_{\mathrm{bot}}^2}{w_{\mathrm{bot}}}\right) \;\ge\; 0
\]
a.e.\ on $(0, \pi)$ by Lemma~\ref{lem:tangent} (for $\theta < \beta$, $\cos\beta - \cos\theta < 0$ and $\ImPart w_{\mathrm{bot}} < 0$ so $\ImPart(\cdot) \ge 0$; for $\theta > \beta$, $\cos\beta - \cos\theta > 0$ and $\ImPart w_{\mathrm{bot}} > 0$ so $\ImPart(\cdot) \le 0$). At any simple interior zero $s \in (0, 1)$ of $W_{b,\beta}$ (Lemma~\ref{lem:zero_class}(3)), $P_s(\cos\beta) = (1-s)^2 + 2s(1-\cos\beta) > 0$ makes $N_\beta(s) > 0$, while $h(s) \ge 0$ and $W_{b,\beta}'(s) < 0$, so the residue has favorable sign $R_s/s = \frac{N_\beta(s)h(s)}{s W_{b,\beta}'(s)} \le 0$. Because $N_\beta(t)/(1-t)$ is regular at $t = 1$ (cancelling any boundary zero $W_{b,\beta}(1) = 0$), Lemma~\ref{lem:bdy_regularity}(4) yields $\operatorname{CT}_0(\mathcal{L}_{\mathrm{bot}}) + R_s/s = \frac{1}{\pi}\int_0^\pi \RePart\mathcal{L}_{\mathrm{bot}}(e^{i\theta})\,d\theta \ge 0$, proving~\eqref{eq:bot_line} with unique attainment iff $h \equiv h_{\mathrm{bot}}$.

For the top arc, set
\[
  \mathcal{L}_{\mathrm{top}}(t) \;\equiv\; (1-t)\left(\cos\alpha - \frac{t + t^{-1}}{2}\right)\frac{h(t) - h_{\mathrm{top}}(t)}{t\,W_{\xi,q,\alpha}(t)}.
\]
At fixed $c_s$, $h(t) - h_{\mathrm{top}}(t) = \delta\ta_4\,t + \delta\ta_6\,t^2 + O(t^3)$ cancels the factor $t$ in the denominator, leaving a simple pole at $t = 0$ from $-\frac{1}{2}t^{-1}$: expanding $(1-t)\bigl(-\frac{1}{2}t^{-1} + \cos\alpha + O(t)\bigr) = -\frac{1}{2}t^{-1} + \bigl(\cos\alpha + \frac{1}{2}\bigr) + O(t)$ against $\frac{1}{w_0}\bigl(\delta\ta_4 + (\delta\ta_6 - \frac{w_1}{w_0}\delta\ta_4)t + O(t^2)\bigr)$ yields
\[
  \operatorname{CT}_0(\mathcal{L}_{\mathrm{top}})
  \;=\; -\frac{1}{2w_0}\left[\delta\ta_6 - \left(1 + 2\cos\alpha + \frac{w_1}{w_0}\right)\delta\ta_4\right].
\]
On $t = e^{i\theta}$ ($\theta \in (0, \pi)\setminus\{\alpha\}$), $w_{\mathrm{top}}(\theta) \equiv e^{3i\theta/2}S_{\xi,q}(\cos\theta)W_{\xi,q,\alpha}(e^{i\theta})$ satisfies $e^{i\theta}h_{\mathrm{top}}(e^{i\theta}) = w_{\mathrm{top}}(\theta)^2$ and $\ImPart w_{\mathrm{top}}(\theta) = \sin(\theta/2)\sgn(\cos\alpha - \cos\theta)$, giving
\[
  \RePart\mathcal{L}_{\mathrm{top}}(e^{i\theta})
  \;=\; 2\sin(\theta/2)\,(\cos\alpha - \cos\theta)\,S_{\xi,q}(\cos\theta)\,\ImPart\!\left(\frac{\zeta - w_{\mathrm{top}}^2}{w_{\mathrm{top}}}\right) \;\le\; 0
\]
a.e.\ on $(0, \pi)$ by Lemma~\ref{lem:tangent}. Because $W_{\xi,q,\alpha}$ is strictly zero-free in $\D$ with $W_{\xi,q,\alpha}(1) < 0$ (Lemmas~\ref{lem:zero_class}(4) and~\ref{lem:bdy_regularity}(3)), Lemma~\ref{lem:bdy_regularity}(4) applies with $R_s = 0$ and gives $\operatorname{CT}_0(\mathcal{L}_{\mathrm{top}}) \le 0$. Multiplying by $-2w_0 > 0$ (since $w_0 < 0$ by~\eqref{eq:W_top_zerofree}) yields~\eqref{eq:top_line} with equality uniquely iff $h \equiv h_{\mathrm{top}}$.

\medskip
\noindent\textbf{Step 2 (Bottom-arc coverage and homeomorphism).}
Fix $c_s \in (0, 1)$. For any $b \in (0, 1)$, writing $w_0(b, \beta) = \frac{1}{\pi}\bigl[\int_\beta^\pi K_b(\cos\theta)\,d\theta - \int_0^\beta K_b(\cos\theta)\,d\theta\bigr]$ gives
\[
  \frac{\partial w_0}{\partial\beta}(b, \beta) \;=\; -\frac{2}{\pi}\,K_b(\cos\beta) \;<\; 0 \qquad \forall \beta \in (0, \pi),
\]
so $\beta \mapsto w_0(b, \beta)$ is real-analytic and strictly decreasing from $w_0(b, 0^+) = u_1(b) > 0$ to $w_0(b, \pi^-) = -u_1(b) < 0$. Because $b \mapsto \sqrt{b}\,u_1(b)$ increases strictly from $0$ to $1$ on $(0, 1)$ (Section~\ref{sec:gapless_a4}), the equation $\sqrt{b}\,w_0(b, \beta) = c_s$ admits a unique real-analytic solution $\beta = \beta(b; c_s) \in (0, \pi)$ if and only if $b \in (b_{c_s}, 1)$ (where $\sqrt{b_{c_s}}\,u_1(b_{c_s}) = c_s$).

We now identify both endpoints of the fixed-$c_s$ curve $b \mapsto h_{\mathrm{bot}}(t; b, \beta(b; c_s))$:
\begin{itemize}
  \item As $b \downarrow b_{c_s}$, $\sqrt{b}\,u_1(b) \to c_s$ forces $w_0(b, \beta(b; c_s)) \to u_1(b_{c_s})$, hence $\beta(b; c_s) \downarrow 0$. Since $K_b(\cos\theta)$ is uniformly bounded on $[0, \pi]$ near $b_{c_s} \in (0, 1)$, dominated convergence in~\eqref{eq:W_bot} yields $W_{b,\beta}(t) \to U_{b_{c_s}}(t)/t$ uniformly on compacts of $\D$, so $h_{\mathrm{bot}} \to h_+$ and $\ta_4^{\mathrm{bot}} \to A_{\max}(c_s)$.
  \item As $b \uparrow 1^-$, write $D_b(\cos\theta) = (1-b)^2 + 2b(1+\cos\theta) \ge 2b(1+\cos\theta)$, which yields the uniform bound $K_b(\cos\theta) = \frac{(1-\cos\theta)\sqrt{2(1+\cos\theta)}}{\sqrt{D_b(\cos\theta)}} \le \frac{1-\cos\theta}{\sqrt{b}}$ on $[0, \pi]$ (hence $\le \sqrt{2}(1-\cos\theta)$ for $b \ge \frac{1}{2}$), while $K_b(\cos\theta) \to 1 - \cos\theta$ pointwise on $[0, \pi)$. By dominated convergence, $w_0(b, \beta) \to \langle (1-x)\sgn(\cos\beta - x) \rangle = c_s(\beta)$ uniformly on $\beta \in [0, \pi]$, so $\beta(b; c_s) \to \alpha$ (solving~\eqref{eq:kepler_alpha}) and $W_{b,\beta(b; c_s)}(t) \to \langle \frac{(1-x)\sgn(\cos\alpha - x)}{P_t(x)} \rangle = \frac{V_\alpha(t)}{1+t}$ uniformly on compacts of $\D$. Consequently $h_{\mathrm{bot}}(t) = (t+b)(1+bt)W_{b,\beta}^2 \to (1+t)^2\bigl(\frac{V_\alpha(t)}{1+t}\bigr)^2 = V_\alpha(t)^2 = h_-(t)$ and $\ta_4^{\mathrm{bot}} \to A_{\min}(c_s)$.
\end{itemize}
By the intermediate value theorem, $\ta_4^{\mathrm{bot}}(b, \beta(b; c_s))$ sweeps all of $(A_{\min}(c_s), A_{\max}(c_s))$, so $\Phi_{\mathrm{bot}}(\Omega_{\mathrm{bot}}) = \mathcal{U}$. To prove global injectivity, suppose $\Phi_{\mathrm{bot}}(b_1, \beta_1) = \Phi_{\mathrm{bot}}(b_2, \beta_2) = (c_s, \ta_4)$. Applying~\eqref{eq:bot_line} of $(b_1, \beta_1)$ to $h_{\mathrm{bot},2}$ and conversely gives $\ta_6^{\mathrm{bot},2} \ge \ta_6^{\mathrm{bot},1}$ and $\ta_6^{\mathrm{bot},1} \ge \ta_6^{\mathrm{bot},2}$, so $\ta_6^{\mathrm{bot},1} = \ta_6^{\mathrm{bot},2}$, whence uniqueness in Step~1 forces $h_{\mathrm{bot},1} \equiv h_{\mathrm{bot},2}$. Because $W_{b,\beta}$ has no zeros on $(-1, 0]$ (Lemma~\ref{lem:zero_class}(3)), the unique negative-real zero $t = -b$ of $h_{\mathrm{bot}}$ in $(-1, 0)$ recovers $b_1 = b_2$, and strict monotonicity of $\beta \mapsto \sqrt{b}\,w_0(b, \beta)$ recovers $\beta_1 = \beta_2$. Since $\Phi_{\mathrm{bot}} : \Omega_{\mathrm{bot}} \to \mathcal{U}$ is a continuous bijection between open subsets of $\R^2$, Brouwer's Invariance of Domain establishes that $\Phi_{\mathrm{bot}}$ is a homeomorphism.

\medskip
\noindent\textbf{Step 3 (Top-arc openness and global injectivity).}
For every $(\xi, q) \in \Omega_{\mathrm{top}} = \{(\xi, q) : 0 < q < 1,\; -2\sqrt{q} < \xi < 1+q\}$, the quadratic $P(t) = t^2 + \xi t + q$ has both roots strictly inside $\D$: if $|\xi| < 2\sqrt{q}$ the roots are complex conjugates of modulus $\sqrt{q} < 1$, while if $2\sqrt{q} \le \xi < 1 + q$ both roots are real and negative with $P(0) = q > 0$, $P(-1) = 1 - \xi + q > 0$, and midpoint $-\xi/2 \in (-1, 0)$. Hence $S_{\xi,q}(\cos\theta) = |P(e^{i\theta})| > 0$ on $[-1, 1]$ and $P^*(t) = qt^2 + \xi t + 1$ has both roots outside $\overline{\D}$. Differentiating~\eqref{eq:top_compat} gives
\[
  \partial_a m_0(\xi, q, a) \;=\; \frac{2(1-a)}{\pi\sqrt{1-a^2}\,S_{\xi,q}(a)} \;>\; 0 \qquad (a = \cos\alpha \in (-1, 1)),
\]
so by the real-analytic implicit function theorem, $\alpha(\xi, q)$ and $\Phi_{\mathrm{top}}(\xi, q) = (c_s(\xi, q), \ta_4^{\mathrm{top}}(\xi, q))$ are real-analytic on $\Omega_{\mathrm{top}}$.

Moreover, $\Phi_{\mathrm{top}}(\Omega_{\mathrm{top}}) \subset \mathcal{U}$: by~\eqref{eq:W_top_zerofree}, $c_s = -\sqrt{q}\,w_0 > 0$, and $c_s < 1$ because $t h_{\mathrm{top}} \not\equiv t$ (luminal rigidity, Theorem~\ref{thm:parabola_h1}(3)); counting zeros in $\D\setminus(0, 1)$ (where $W_{\xi,q,\alpha}$ is zero-free by Lemma~\ref{lem:zero_class}(4)), $h_{\mathrm{top}} = P P^* W_{\xi,q,\alpha}^2$ has two zeros (counted with multiplicity) in $\D\setminus(0, 1)$, whereas $h_- = V_\alpha^2$ has none and $h_+ = (t+b)(1+bt)(U_b/t)^2$ has only one simple zero at $t = -b$. Uniqueness of $h_-$ and $h_+$ (Theorems~\ref{thm:lower_a4}--\ref{thm:upper_a4}) therefore forces $A_{\min}(c_s) < \ta_4^{\mathrm{top}} < A_{\max}(c_s)$. If $\Phi_{\mathrm{top}}(\xi_1, q_1) = \Phi_{\mathrm{top}}(\xi_2, q_2)$, the same two-sided supporting-line sandwich using~\eqref{eq:top_line} gives $\ta_6^{\mathrm{top},1} = \ta_6^{\mathrm{top},2}$ and hence $h_{\mathrm{top},1} \equiv h_{\mathrm{top},2}$ by Step~1. Since $P^*$ and $W_{\xi,q,\alpha}$ are zero-free in $\D$, the zeros of $h_{\mathrm{top}}$ in $\D$ counted with multiplicity are precisely the two roots of $P(t) = t^2 + \xi t + q$, uniquely recovering $(\xi, q)$. Thus $\Phi_{\mathrm{top}}$ is continuous and injective on $\Omega_{\mathrm{top}}$, so $\Phi_{\mathrm{top}}(\Omega_{\mathrm{top}})$ is open in $\mathcal{U}$ by Brouwer's Invariance of Domain.

\medskip
\noindent\textbf{Step 4 (Exhaustive five-stratum properness of $\Phi_{\mathrm{top}}$ relative to $\mathcal{U}$).}
To prove $\Phi_{\mathrm{top}}(\Omega_{\mathrm{top}}) = \mathcal{U}$, it suffices (since $\mathcal{U}$ is connected and $\Phi_{\mathrm{top}}(\Omega_{\mathrm{top}})$ is nonempty and open in $\mathcal{U}$) to show that $\Phi_{\mathrm{top}}(\Omega_{\mathrm{top}})$ is relatively closed in $\mathcal{U}$: equivalently, for any sequence $(\xi_n, q_n) \in \Omega_{\mathrm{top}}$ approaching $\partial\Omega_{\mathrm{top}}$, every convergent subsequence of $\Phi_{\mathrm{top}}(\xi_n, q_n) = (c_{s,n}, \ta_{4,n})$ must converge to a point of $\partial\mathcal{U}$ (i.e.\ $c_{s,n} \to 0$, $c_{s,n} \to 1$, $\ta_{4,n} - A_{\min}(c_{s,n}) \to 0$, or $\ta_{4,n} - A_{\max}(c_{s,n}) \to 0$).

The topological boundary $\partial\Omega_{\mathrm{top}} = \{(\xi, q) : 0 \le q \le 1,\; -2\sqrt{q} \le \xi \le 1+q\} \setminus \Omega_{\mathrm{top}}$ is the disjoint union of five exhaustive strata:
\begin{align*}
  \Sigma_1 &= \{(\xi, 0) : 0 \le \xi \le 1\}, &
  \Sigma_2 &= \{(\xi, 1) : -2 < \xi \le 2\}, &
  \Sigma_3 &= \{(-2\sqrt{q}, q) : 0 < q < 1\}, \\
  \Sigma_4 &= \{(1+q, q) : 0 < q < 1\}, &
  \Sigma_5 &= \{(-2, 1)\}.
\end{align*}
For a sequence $(\xi_n, q_n) \in \Omega_{\mathrm{top}}$ approaching one of $\Sigma_1, \dots, \Sigma_5$, write $P_n(t) = t^2 + \xi_n t + q_n$, $S_n(x) = S_{\xi_n,q_n}(x)$, $a_n = \cos\alpha_n$, $d\nu_n(x) = \frac{1-x}{S_n(x)}\,d\rho(x)$, $W_n = W_{\xi_n,q_n,\alpha_n}$, and $h_n = Q_{\xi_n,q_n}W_n^2$. Define the renormalized holomorphic sequence $V_n(t) \equiv -P_n(t)W_n(t)$. On $t = e^{i\theta}$, Lemma~\ref{lem:zero_class}(1) gives $|V_n(e^{i\theta})|^2 = |P_n(e^{i\theta})|^2|W_n(e^{i\theta})|^2 = S_n(\cos\theta)^2|W_n(e^{i\theta})|^2 = |h_n(e^{i\theta})|$, so $\|V_n\|_{H^2(\D)}^2 = \|h_n\|_{H^1(\D)} \le 1$ by Theorem~\ref{thm:parabola_h1}(2). Moreover, the boundary factor $w_n(\theta) \equiv e^{3i\theta/2}S_n(\cos\theta)W_n(e^{i\theta})$ satisfies the unimodular phase identity
\begin{equation}
  w_n(\theta)
  \;=\; \phi_n(\theta)\bigl(-e^{i\theta/2}V_n(e^{i\theta})\bigr),
  \qquad \phi_n(\theta) \equiv \frac{e^{i\theta} S_n(\cos\theta)}{P_n(e^{i\theta})},
  \qquad |\phi_n(\theta)| = 1.
  \label{eq:unimodular_phase}
\end{equation}
We treat each of the five strata in turn:
\begin{enumerate}
  \item \emph{Stratum $\Sigma_1$ (bottom edge $q_n \to 0$, $\xi_n \to \xi_0 \in [0, 1]$, including corners $(0, 0)$ and $(1, 0)$):} Direct expansion gives
  \begin{equation}
    S_{\xi,q}(x)^2 \;=\; \bigl(\xi + (1+q)x\bigr)^2 + (1-q)^2(1-x^2) \;\ge\; (1-q)^2(1-x^2)
    \qquad \forall x \in [-1, 1].
    \label{eq:S_sq_decomp}
  \end{equation}
  Because the median $a_n$ of $d\nu_n$ minimizes $c \mapsto \int_{-1}^1 |x - c|\,d\nu_n(x)$, comparing with $c = -1$ gives
  \begin{align*}
    |w_{0,n}|
    &\;=\; 2\int_{-1}^1 |x - a_n|\,d\nu_n(x)
    \;\le\; 2\int_{-1}^1 (1+x)\,d\nu_n(x) \\
    &\;=\; 2\left\langle \frac{1-x^2}{S_n(x)} \right\rangle
    \;\le\; \frac{2}{1-q_n}\langle \sqrt{1-x^2} \rangle
    \;=\; \frac{4}{\pi(1-q_n)}.
  \end{align*}
  Hence $0 < c_{s,n} = \sqrt{q_n}|w_{0,n}| \le \frac{4\sqrt{q_n}}{\pi(1-q_n)} \to 0$, so $(c_{s,n}, \ta_{4,n})$ approaches the boundary $c_s = 0$ of $\mathcal{U}$.

  \item \emph{Stratum $\Sigma_2$ (top edge and right corner $q_n \to 1$, $\xi_n \to -2x_0 \in (-2, 2]$, so $x_0 \in [-1, 1)$):} By~\eqref{eq:S_sq_decomp}, $S_n(x)^2 \to 4(x - x_0)^2$ uniformly on $[-1, 1]$, hence $S_n(x) \to 2|x - x_0|$ uniformly. We first claim $a_n \to x_0$. Suppose instead that $|a_n - x_0| \ge 2\eta > 0$ along a subsequence; say $a_n \ge x_0 + 2\eta$ (the case $a_n \le x_0 - 2\eta$ is symmetric when $x_0 > -1$ and impossible when $x_0 = -1$). For all sufficiently large $n$ and all $x \in [a_n, 1]$, we have $|x - x_0| \ge 2\eta$ and therefore $S_n(x) \ge 2\eta$, yielding the uniform upper bound $\int_{a_n}^1 d\nu_n(x) \le \frac{1}{2\eta}\langle 1 - x \rangle = \frac{1}{2\eta}$. On the complementary interval $[-1, a_n]$, which contains $[-1, x_0 + \eta]$, Fatou's lemma gives
  \[
    \liminf_{n\to\infty}\int_{-1}^{a_n} d\nu_n(x)
    \;\ge\; \int_{-1}^{x_0+\eta} \frac{1-x}{2|x - x_0|}\,d\rho(x) \;=\; +\infty,
  \]
  because $1 - x_0 > 0$ and $(|x - x_0|\sqrt{1-x^2})^{-1}$ is non-integrable at $x_0 \in [-1, 1)$ (behaving as $|x - x_0|^{-1}$ for $x_0 \in (-1, 1)$ and $(1+x)^{-3/2}$ for $x_0 = -1$). This contradicts the median balance $\int_{-1}^{a_n} d\nu_n = \int_{a_n}^1 d\nu_n$; hence $a_n \to x_0$. Next, for any $\delta > 0$, on $E_\delta \equiv [-1, 1]\setminus(x_0 - \delta, x_0 + \delta)$ both $|x - a_n| \to |x - x_0| \ge \delta$ and $S_n(x) \to 2|x - x_0|$ converge uniformly, so
  \[
    \liminf_{n\to\infty} |w_{0,n}|
    \;\ge\; \lim_{n\to\infty} 2\int_{E_\delta} \frac{|x - a_n|(1-x)}{S_n(x)}\,d\rho(x)
    \;=\; \int_{E_\delta} (1 - x)\,d\rho(x).
  \]
  Letting $\delta \downarrow 0$ yields $\liminf_{n\to\infty} |w_{0,n}| \ge \langle 1 - x \rangle = 1$. Since $q_n \to 1$ and $c_{s,n} = \sqrt{q_n}|w_{0,n}| \le 1$, we obtain $c_{s,n} \to 1$, approaching the boundary $c_s = 1$ of $\mathcal{U}$.

  \item \emph{Stratum $\Sigma_3$ (open left parabolic arc $\xi_n \to -2s$, $q_n \to s^2$ with $s \in (0, 1)$):} Here $P_n(t) \to (t - s)^2$ and $S_n(x) \to |e^{i\theta} - s|^2 = P_s(x) \ge (1-s)^2 > 0$ uniformly on $[-1, 1]$. Uniform convergence of the strictly positive densities $(1-x)/S_n(x) \to (1-x)/P_s(x)$ forces convergence of the unique medians: $a_n \to a = \cos\alpha \in (-1, 1)$, where $a$ is the unique median of $d\nu_s(x) \equiv \frac{1-x}{P_s(x)}\,d\rho(x)$, obeying
  \[
    \left\langle \frac{(1-x)\sgn(a - x)}{P_s(x)} \right\rangle = 0
    \quad\Longleftrightarrow\quad
    V_\alpha(s) = 0
  \]
  by~\eqref{eq:V_closed} (placing $c_s(\alpha) \in (0, 2/\pi)$). Since $S_n(x)$ is bounded uniformly away from $0$ on $[-1, 1]$, dominated convergence in~\eqref{eq:W_top_zerofree} implies that $W_n(t)$ converges uniformly on compact subsets of $\D$ to
  \[
    W_\infty(t)
    \;=\; -\frac{2(1+t)}{P_t(a)}\left\langle \frac{|x-a|(1-x)}{P_s(x)P_t(x)} \right\rangle
    \;=\; \frac{1+t}{t}\left\langle \frac{(1-x)\sgn(a-x)}{P_s(x)P_t(x)} \right\rangle
  \]
  (reversing Lemma~\ref{lem:zero_class}(4) via $\langle \frac{(1-x)\sgn(a-x)}{P_s(x)} \rangle = 0$). Applying the exact partial-fraction identity
  \begin{equation}
    \frac{(t - s)(1 - st)}{P_s(x)\,P_t(x)} \;=\; \frac{t}{P_t(x)} - \frac{s}{P_s(x)}
    \label{eq:kernel_pf_id}
  \end{equation}
  against $(1-x)\sgn(a-x)$ eliminates the $s/P_s(x)$ term identically by $V_\alpha(s) = 0$, giving
  \[
    (t-s)(1-st)\,W_\infty(t)
    \;=\; (1+t)\left\langle \frac{(1-x)\sgn(a-x)}{P_t(x)} \right\rangle
    \;=\; V_\alpha(t).
  \]
  Therefore $W_n(t) \to \frac{V_\alpha(t)}{(t-s)(1-st)}$, $V_n(t) = -P_n(t)W_n(t) \to \frac{s-t}{1-st}V_\alpha(t)$, and $h_n(t) = Q_n(t)W_n(t)^2 \to V_\alpha(t)^2 = h_-(t)$ uniformly on compacts of $\D$, so $(c_{s,n}, \ta_{4,n}) \to (c_s(\alpha), A_{\min}(c_s(\alpha))) \in \partial\mathcal{U}$.

  \item \emph{Stratum $\Sigma_4$ (open right line segment $\xi_n \to 1 + b$, $q_n \to b$ with $b \in (0, 1)$):} Here $P_n(t) \to (1 + t)(t + b)$ and $S_n(x)^2 \to 2(1+x)D_b(x)$ uniformly on $[-1, 1]$, where $D_b(x) \ge (1-b)^2 > 0$. Because the limiting density $\frac{1-x}{\sqrt{2(1+x)}\sqrt{D_b(x)}}\,d\rho(x)$ behaves as $(1+x)^{-1}\,dx$ near $x = -1$ and is therefore non-integrable at $x = -1$, the same median-balance argument as in Stratum~$\Sigma_2$ forces $a_n \to -1$. To pass to the limit in $W_n$, set $g_n(x) \equiv \frac{(1-x)\sgn(a_n - x)}{S_n(x)}$ (which satisfies $\langle g_n \rangle = 0$ by~\eqref{eq:top_compat}). From $\frac{1+t^2}{P_t(x)} - 1 = \frac{2tx}{P_t(x)}$ and $\langle g_n \rangle = 0$ we obtain $(1+t^2)\langle g_n/P_t \rangle = 2t\langle x g_n/P_t \rangle$; adding $2t\langle g_n/P_t \rangle$ to both sides yields $(1+t)^2\langle g_n/P_t \rangle = 2t\langle (1+x)g_n/P_t \rangle$, and dividing by $t$ gives the exact identity
  \begin{equation}
    (1 + t)\,W_n(t) \;=\; 2\left\langle \frac{(1+x)\,g_n(x)}{P_t(x)} \right\rangle.
    \label{eq:stratum4_id}
  \end{equation}
  Because the limiting polynomial $(t+1)(t+b)$ has two distinct real roots $-1 < -b < 0$, for all sufficiently large $n$ the real polynomial $P_n(t) = (t + b_{1,n})(t + b_{2,n})$ likewise has two real roots with $b_{1,n} \in (\frac{1+b}{2}, 1)$ and $b_{2,n} \in (\frac{b}{2}, \frac{1+b}{2})$. Using $D_{b_{1,n}}(x) \ge 2b_{1,n}(1+x) \ge (1+b)(1+x)$ and $D_{b_{2,n}}(x) \ge (1 - b_{2,n})^2 \ge \frac{(1-b)^2}{4}$ gives the uniform lower bound
  \begin{equation}
    S_n(x) \;=\; \sqrt{D_{b_{1,n}}(x)\,D_{b_{2,n}}(x)} \;\ge\; \frac{1-b}{2}\sqrt{1+b}\,\sqrt{1+x}
    \qquad \forall x \in [-1, 1].
    \label{eq:stratum4_lower}
  \end{equation}
  Hence, on every compact subset $|t| \le r < 1$ of $\D$ (where $|P_t(x)| \ge (1-r)^2$), the integrand of~\eqref{eq:stratum4_id} admits the uniform integrable majorant
  \[
    \left|\frac{2(1+x)\,g_n(x)}{P_t(x)}\right|
    \;=\; \frac{2(1-x^2)}{S_n(x)\,|P_t(x)|}
    \;\le\; \frac{4(1-x)\sqrt{1+x}}{(1-b)\sqrt{1+b}\,(1-r)^2}.
  \]
  Since $a_n \to -1$ implies $\sgn(a_n - x) \to -1$ on $(-1, 1)$ and $S_n(x) \to \sqrt{2(1+x)}\sqrt{D_b(x)}$, dominated convergence yields
  \[
    (1+t)\,W_n(t) \;\longrightarrow\; -\left\langle \frac{(1-x)\sqrt{2(1+x)}}{\sqrt{D_b(x)}\,P_t(x)} \right\rangle \;=\; -\frac{U_b(t)}{t}
  \]
  uniformly on compacts of $\D$. Consequently $h_n(t) = P_n(t)P_n^*(t)W_n(t)^2 \to (t+b)(1+bt)(U_b(t)/t)^2 = h_+(t)$, so $(c_{s,n}, \ta_{4,n}) \to (c_s(b), A_{\max}(c_s(b))) \in \partial\mathcal{U}$.

  \item \emph{Stratum $\Sigma_5$ (left-top corner $(\xi_n, q_n) \to (-2, 1)$):} Here $P_n(t) \to (1 - t)^2$, so for every $\theta \in (0, \pi)$ we have $P_n(e^{i\theta}) \to (1 - e^{i\theta})^2 = -2e^{i\theta}(1 - \cos\theta)$ and $S_n(\cos\theta) = |P_n(e^{i\theta})| \to 2(1 - \cos\theta) > 0$, whence $\phi_n(\theta) = \frac{e^{i\theta}S_n(\cos\theta)}{P_n(e^{i\theta})} \to -1$ pointwise on $(0, \pi)$. Since $\|V_n\|_{H^2} \le 1$ and $\alpha_n \in (0, \pi)$, pass to a subsequence along which $\alpha_n \to \alpha_\infty \in [0, \pi]$ and $V_n \rightharpoonup V_\infty$ weakly in $H^2(\D)$ (which implies $V_n \to V_\infty$ uniformly on compact subsets of $\D$ and $V_n(e^{i\theta}) \rightharpoonup V_\infty(e^{i\theta})$ weakly in $L^2(\T)$). For every $\psi \in L^2(\T)$, $|\overline{\phi_n}\psi| = |\psi|$ and $\overline{\phi_n}\psi \to -\psi$ a.e.\ on $\T$, so $\overline{\phi_n}\psi \to -\psi$ strongly in $L^2(\T)$ by dominated convergence; therefore $\langle \phi_n V_n, \psi \rangle_{L^2(\T)} = \langle V_n, \overline{\phi_n}\psi \rangle_{L^2(\T)} \to \langle V_\infty, -\psi \rangle_{L^2(\T)}$, proving $\phi_n V_n \rightharpoonup -V_\infty$ weakly in $L^2(\T)$.

  Now apply~\eqref{eq:unimodular_phase} directly: using $1 - e^{i\theta} = -2i\sin(\theta/2)\,e^{i\theta/2}$ gives $(1 - e^{i\theta})\phi_n(\theta)V_n(e^{i\theta}) = 2i\sin(\theta/2)\,w_n(\theta)$, and taking real parts yields
  \[
    \RePart\bigl((1 - e^{i\theta})\phi_n(\theta)V_n(e^{i\theta})\bigr)
    \;=\; -2\sin(\theta/2)\,\ImPart w_n(\theta)
    \;=\; -(1 - \cos\theta)\,\sgn(\cos\alpha_n - \cos\theta)
  \]
  a.e.\ on $(0, \pi)$. As $n \to \infty$, the left-hand side converges weakly in $L^2(\T)$ to $-\RePart((1 - e^{i\theta})V_\infty(e^{i\theta}))$, while the right-hand side converges in $L^2(\T)$ to $-(1 - \cos\theta)\sgn(\cos\alpha_\infty - \cos\theta)$. Cancelling the minus sign yields $\RePart((1 - e^{i\theta})V_\infty(e^{i\theta})) = (1 - \cos\theta)\sgn(\cos\alpha_\infty - \cos\theta)$ a.e.\ on $(0, \pi)$. Because $(1-t)V_\infty$ and $(1-t)V_{\alpha_\infty}$ both lie in $H^2(\D)$ with identical boundary real parts, they differ by an imaginary constant $iC$, and real symmetry forces $C = 0$; hence $V_\infty \equiv V_{\alpha_\infty}$. Furthermore, for every $x \in (0, 1)$, $W_n(x) < 0$ by~\eqref{eq:W_top_zerofree} while $P_n(x) = x^2 + \xi_n x + q_n > (x - \sqrt{q_n})^2 \ge 0$, so $V_n(x) = -P_n(x)W_n(x) > 0$. Passing to the pointwise limit gives $V_{\alpha_\infty}(x) \ge 0$ on $(0, 1)$, hence $V_{\alpha_\infty}(1) = 1 - \frac{2\alpha_\infty}{\pi} \ge 0$, forcing $\alpha_\infty \in [0, \pi/2]$ and $c_s(\alpha_\infty) \in [2/\pi, 1]$. Finally, because $P_n(t) \to (1-t)^2$ and $P_n^*(t) \to (1-t)^2$ uniformly without vanishing on compact subsets of $\D$, we have
  \[
    h_n(t) \;=\; \frac{P_n^*(t)}{P_n(t)}\,V_n(t)^2 \;\longrightarrow\; V_{\alpha_\infty}(t)^2 \;=\; h_-(t)
  \]
  uniformly on compacts of $\D$, so $(c_{s,n}, \ta_{4,n}) \to (c_s(\alpha_\infty), A_{\min}(c_s(\alpha_\infty))) \in \partial\mathcal{U}$ (hitting the left boundary $\ta_4 = A_{\min}(c_s)$ for $\alpha_\infty \in (0, \pi/2]$, or $(1, 0)$ for $\alpha_\infty = 0$).
\end{enumerate}
Since all five boundary strata map into $\partial\mathcal{U}$, $\Phi_{\mathrm{top}}(\Omega_{\mathrm{top}})$ is both open and relatively closed in the connected open set $\mathcal{U}$, proving that $\Phi_{\mathrm{top}} : \Omega_{\mathrm{top}} \to \mathcal{U}$ is a homeomorphism.

\medskip
\noindent\textbf{Step 5 (Real-analytic fixed-$c_s$ parametrization and corner slope convergence).}
Introduce the coordinate $\delta \equiv \frac{\xi}{1+q} \in (-1, 1)$ on $\Omega_{\mathrm{top}}$, for which
\[
  \frac{S_{\xi,q}(x)^2}{q} \;=\; \left(q + \frac{1}{q} + 2\right)\bigl((x + \delta)^2 + (1 - x^2)\bigr) - 4(1 - x^2),
\]
so $\partial_q\bigl(S_{\xi,q}(x)^2/q\bigr) = (1 - q^{-2})\bigl((x + \delta)^2 + 1 - x^2\bigr) < 0$ strictly on $(-1, 1)$ for every $q \in (0, 1)$. Differentiating $c_s(\delta, q) = 2\min_{a\in(-1,1)}\langle |x - a|(1 - x)\sqrt{q}/S_{\xi,q}(x) \rangle$ in $q$ at fixed $\delta$ (by the envelope theorem, since the median $a(\delta, q)$ is unique and smooth) therefore gives $\partial_q c_s(\delta, q) > 0$. By the real-analytic implicit function theorem, each level set $c_s(\delta, q) = c_s$ is a regular real-analytic curve $\delta \mapsto (\delta, q(\delta; c_s))$.

Finally, to prove corner slope convergence~\eqref{eq:top_corner_slope_limit} along any fixed-$c_s$ sequence $(\xi_n, q_n) \to \partial\Omega_{\mathrm{top}}$ approaching $h_- = V_\alpha^2$, differentiate $V_n(t) = -P_n(t)W_n(t) = -(q_n + \xi_n t + t^2)(w_{0,n} + w_{1,n}t + \dots)$ at $t = 0$: this yields $V_n(0) = -q_n w_{0,n} = \sqrt{q_n}\,c_s > 0$ and $V_n'(0) = -(\xi_n w_{0,n} + q_n w_{1,n})$, hence the exact algebraic identity
\begin{equation}
  \frac{w_{1,n}}{w_{0,n}} \;=\; -\frac{\xi_n}{q_n} + \frac{V_n'(0)}{V_n(0)}.
  \label{eq:slope_ratio_id}
\end{equation}
For $0 < c_s < 2/\pi$, Step~4 shows the sequence must approach Stratum~$\Sigma_3$ at the unique root $s = s(\alpha) \in (0, 1)$ of $V_\alpha$, so $q_n \to s^2$, $\xi_n \to -2s$, $\alpha_n \to \alpha$, and $V_n(t) \to \frac{s-t}{1-st}V_\alpha(t)$ uniformly on compacts of $\D$. Computing $\frac{V_\infty'(0)}{V_\infty(0)} = s - s^{-1} + \frac{v_1(\alpha)}{c_s}$ and substituting into~\eqref{eq:slope_ratio_id} yields $\frac{w_{1,n}}{w_{0,n}} \to \frac{2}{s} + s - s^{-1} + \frac{v_1(\alpha)}{c_s} = s + s^{-1} + \frac{v_1(\alpha)}{c_s}$. For $2/\pi \le c_s < 1$, the sequence must approach Stratum~$\Sigma_5$ ($(\xi_n, q_n) \to (-2, 1)$): every subsequential weak $H^2(\D)$ limit $V_{\alpha_\infty}$ satisfies $V_{\alpha_\infty}(0) = \lim V_n(0) = \lim\sqrt{q_n}\,c_s = c_s$ (because point evaluation and derivatives at $t = 0$ are continuous linear functionals on $H^2(\D)$); strict monotonicity of $c_s(\alpha)$ on $[0, \pi/2]$ fixes $\alpha_\infty = \alpha$ uniquely, so the \emph{entire} sequence obeys $\alpha_n \to \alpha$, $V_n(0) \to c_s$, and $V_n'(0) \to v_1(\alpha)$. Substituting into~\eqref{eq:slope_ratio_id} gives $\frac{w_{1,n}}{w_{0,n}} \to 2 + \frac{v_1(\alpha)}{c_s}$, establishing~\eqref{eq:top_corner_slope_limit}.
\end{proof}

\begin{proposition}[Degenerate Endpoint Bodies $\mathcal{K}_2(0)$ and $\mathcal{K}_2(1)$]
\label{prop:cs0_lens}
\begin{enumerate}
  \item At $c_s = 1$, luminal rigidity gives the singleton $\mathcal{K}_2(1) = \{(0, 0)\}$.
  \item At $c_s = 0$ ($\ta_4 \in [0, \frac{64}{9\pi^2}]$), the boundary of the compact convex body $\mathcal{K}_2(0)$ consists of three exact pieces:
  \begin{itemize}
    \item \emph{Vertical left edge ($\ta_4 = 0$):} $\{0\} \times [0, C_0^2/4]$, spanned by convex combinations of $h \equiv 0$ and $V_{\alpha_0}^2$.
    \item \emph{Lower arc ($\ta_4 \in (0, \frac{64}{9\pi^2})$):} setting $b = 0$, $\beta \in (0, \beta_0)$ in~\eqref{eq:W_bot} (where $w_0(0, \beta) = \frac{8}{3\pi}(1 - 2\sin^3(\beta/2))$ decreases from $\frac{8}{3\pi}$ to $0$ at $\sin(\beta_0/2) = 2^{-1/3}$) gives $h_{\mathrm{bot}}(t) = t W_{0,\beta}(t)^2$ with $\ta_4 = w_0^2$, $\ta_6 = 2w_0 w_1$, and supporting line~\eqref{eq:bot_line}, connecting the right corner $U_0^2/t$ ($\beta \downarrow 0$) to $(0, 0)$ ($\beta \uparrow \beta_0$, realized by both $h \equiv 0$ and $t W_{0,\beta_0}^2$).
    \item \emph{Upper arc ($\ta_4 \in [0, \frac{64}{9\pi^2})$):} setting $q = 0$, $\xi \in [0, 1)$ in~\eqref{eq:W_top_zerofree} gives $h_{\mathrm{top}}(t) = t(t+\xi)(\xi t+1)W_{\xi,0,\alpha}^2$ with $\ta_4 = \xi w_0^2$, $\ta_6 = (1+\xi^2)w_0^2 + 2\xi w_0 w_1$, and supporting line~\eqref{eq:top_line}, connecting $V_{\alpha_0}^2$ ($\xi = 0$, with supporting line $\ta_6 \le \frac{C_0^2}{4} + \frac{4+10\cos\alpha_0}{3}\ta_4$) to $U_0^2/t$ ($\xi \uparrow 1^-$).
  \end{itemize}
\end{enumerate}
\end{proposition}

\begin{proof}
Part~(1) follows immediately from Theorem~\ref{thm:parabola_h1}(3). For part~(2), if $f = th \in \Fom^{(0)}(0)$ has $\ta_4 = 0$, then $h(x) = \ta_6 x^2 + O(x^3) \ge 0$ on $(0, 1)$ forces $\ta_6 \ge 0$. At $q = 0, \xi \in [0, 1)$, we have $S_{\xi,0}(x) = \sqrt{D_\xi(x)} \ge 1 - \xi > 0$ on $[-1, 1]$, so Lemma~\ref{lem:zero_class}(4) ensures $W_{\xi,0,\alpha}$ is strictly zero-free in $\D$ and Lemma~\ref{lem:bdy_regularity} (including its $q = 0$ boundary extension) applies directly to $\mathcal{L}_{\mathrm{top}} = (1-t)\bigl(\cos\alpha - \frac{t+t^{-1}}{2}\bigr)\frac{h - h_{\mathrm{top}}}{t W_{\xi,0,\alpha}}$ with origin constant term $-\frac{1}{2w_0}[\delta\ta_6 - (1+2\cos\alpha + w_1/w_0)\delta\ta_4] \le 0$. At $\xi = 0$, $W_{0,0,\alpha_0} = V_{\alpha_0}/t$ yields the upper supporting line $\ta_6 \le \frac{C_0^2}{4} + \frac{4+10\cos\alpha_0}{3}\ta_4$, proving $\ta_6 \le C_0^2/4$ when $\ta_4 = 0$; convex mixtures $f_\lambda(t) = t\lambda V_{\alpha_0}(t)^2 \in \Fom^{(0)}(0)$ ($\lambda \in [0, 1]$, i.e.\ $h_\lambda = \lambda V_{\alpha_0}^2$) realize the entire vertical edge $\{0\} \times [0, C_0^2/4]$. As $\xi \uparrow 1^-$, $S_{\xi,0}(x) \to \sqrt{2(1+x)}$ forces the median $a(\xi) \to -1$, and in $(1+t)W_{\xi,0,\alpha}(t) = 2\langle \frac{(1+x)g_\xi(x)}{P_t(x)} \rangle$ the uniform integrable majorant $\frac{(1+x)|g_\xi(x)|}{|P_t(x)|} \le \frac{1-x^2}{\sqrt{1+\xi^2+2\xi x}\,|P_t(x)|} \le \frac{\sqrt{2}(1-x)\sqrt{1+x}}{|P_t(x)|}$ (since $1 + \xi^2 + 2\xi x \ge \xi(1+x) \ge \frac{1}{2}(1+x)$ for $\xi \in [\frac{1}{2}, 1)$) permits dominated convergence to $-U_0(t)/t$, hitting the right corner $U_0^2/t$ ($\ta_4 \to \frac{64}{9\pi^2}$). Similarly, on the lower arc $b = 0, \beta \in (0, \beta_0)$ ($D_0 \equiv 1$, $w_0(0, \beta) > 0$), Lemmas~\ref{lem:zero_class}(3) and~\ref{lem:bdy_regularity} (at $b = 0$) certify the bottom-arc dual $\mathcal{L}_{\mathrm{bot}} = N_\beta(h - h_{\mathrm{bot}})/W_{0,\beta}$ (with $W_{0,\beta}(1) = \frac{2}{\pi}(1 - 2\sin(\beta/2))$ vanishing only at $\beta = \pi/3$ with $W'_{0,\pi/3}(1) = -\frac{1}{2}$, cancelled by $N_{\pi/3}$). As $\beta \downarrow 0$, $W_{0,\beta} \to U_0/t$ ($\ta_4 \to \frac{64}{9\pi^2}$); as $\beta \uparrow \beta_0$, $w_0 \to 0$ ($\ta_4 = w_0^2 \to 0$, $\ta_6 = 2w_0 w_1 \to 0$). Continuity and the intermediate value theorem yield complete coverage of $\ta_4 \in (0, \frac{64}{9\pi^2})$ by both arcs.
\end{proof}

\subsection{Two-Phase \texorpdfstring{$\ta_6^{\min/\max}(c_s)$}{a6min/max(cs)} Envelopes and Universal \texorpdfstring{$\ta_6$}{a6} Interval}

\begin{theorem}[Sharp Two-Phase Envelopes $\ta_6^{\max}(c_s)$ and $\ta_6^{\min}(c_s)$]
\label{thm:a6_envelopes}
Both $\ta_6^{\max}(c_s)$ and $\ta_6^{\min}(c_s)$ undergo unique corner-to-interior transitions on $(0, 1)$:
\begin{enumerate}
  \item \emph{(Exact $\ta_6^{\max}(c_s)$ — transition at $c_{\mathrm{top}}^{\mathrm{crit}}$.)}
  \begin{equation}
    \ta_6^{\max}(c_s) = \begin{cases}
      v_1(\alpha)^2 + 2 c_s(\alpha) v_2(\alpha) \quad (\text{left corner } V_\alpha^2), & 0 \le c_s \le c_{\mathrm{top}}^{\mathrm{crit}}, \\[4pt]
      \ta_6^{\mathrm{top}}(\xi, q, \alpha) \quad \bigl(m_0 = 0,\; q w_0^2 = c_s^2,\; 1 + 2\cos\alpha + \frac{w_1}{w_0} = 0\bigr), & c_{\mathrm{top}}^{\mathrm{crit}} < c_s < 1, \\[4pt]
      0, & c_s = 1,
    \end{cases}
    \label{eq:a6_max_exact}
  \end{equation}
  where $c_{\mathrm{top}}^{\mathrm{crit}} \approx 0.24425508$ ($\alpha_{\mathrm{top}}^{\mathrm{crit}} \approx 2.066673$, $s_{\mathrm{top}}^{\mathrm{crit}} \approx 0.333151$) is the unique root on $(0, 2/\pi)$ of
  \begin{equation}
    \sigma_{\mathrm{top}}(c_s) \;\equiv\; 1 + 2\cos\alpha + s(\alpha) + s(\alpha)^{-1} + \frac{v_1(\alpha)}{c_s(\alpha)} \;=\; 0.
    \label{eq:c_top_crit}
  \end{equation}
  \item \emph{(Exact $\ta_6^{\min}(c_s)$ — transition at $c_{\mathrm{bot}}^{\mathrm{crit}}$.)}
  \begin{equation}
    \ta_6^{\min}(c_s) = \begin{cases}
      \ta_6^{\mathrm{bot}}(b, \beta) \quad \bigl(b w_0^2 = c_s^2,\; 2\cos\beta + \frac{w_1}{w_0} = 0\bigr), & 0 \le c_s < c_{\mathrm{bot}}^{\mathrm{crit}}, \\[4pt]
      v_1(\alpha)^2 + 2 c_s(\alpha) v_2(\alpha) \quad (\text{left corner } V_\alpha^2), & c_{\mathrm{bot}}^{\mathrm{crit}} \le c_s \le 1,
    \end{cases}
    \label{eq:a6_min_exact}
  \end{equation}
  where $c_{\mathrm{bot}}^{\mathrm{crit}} \approx 0.92138200$ ($\alpha_{\mathrm{bot}}^{\mathrm{crit}} \approx 0.917697$) is the unique root on $(0, 1)$ of
  \begin{equation}
    \lambda_{\mathrm{bot,left}}(c_s) \;\equiv\; 2\cos\alpha - 1 + \frac{v_1(\alpha)}{c_s(\alpha)} \;=\; 0.
    \label{eq:c_bot_crit}
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
(1)~By~\eqref{eq:top_corner_slope_limit}, the limiting top-arc slope at the left corner $h_-$ is $\sigma_{\mathrm{top}}(c_s)$ on $(0, 2/\pi)$ and $3 + 2\cos\alpha + v_1/c_s \ge 3 + 0 - 1 = 2 > 0$ on $[2/\pi, 1)$. On $(0, 2/\pi)$, introduce $d\nu_s(x) \equiv \frac{1-x}{P_s(x)}\,d\rho(x)$ (median $a = \cos\alpha$) and $m(s, a) \equiv \frac{\int x|x-a|\,d\nu_s}{\int |x-a|\,d\nu_s}$. Expanding~\eqref{eq:W_top_zerofree} at $\xi = -2s, q = s^2$ gives $\frac{w_1}{w_0} = 1 + 2a + 2m(s, a)$, hence $\sigma_{\mathrm{top}} = 2[1 + 2a(s) + m(s, a(s))]$. At the median $a$, $\partial_a\int |x-a|\,d\nu_s = 0$ and $\partial_a\int x|x-a|\,d\nu_s = -\int |x-a|\,d\nu_s$, so $\partial_a m|_a = -1$. Meanwhile $\partial_s\log(1/P_s(x)) = \frac{2(x-s)}{P_s(x)}$ is strictly increasing in $x$ (monotone likelihood ratio), which gives both $a'(s) > 0$ and $\partial_s m|_a > 0$. Therefore $\frac{d}{ds}(1 + 2a + m) = a'(s) + \partial_s m|_a > 0$ strictly. Since $\sigma_{\mathrm{top}} \to \frac{4+10\cos\alpha_0}{3} \approx -0.912 < 0$ as $s \to 0^+$ and $\sigma_{\mathrm{top}} \to +2 > 0$ as $s \to 1^-$, $\sigma_{\mathrm{top}}$ has a unique root $c_{\mathrm{top}}^{\mathrm{crit}} \in (0, 2/\pi)$. At the right corner $h_+$ ($\xi \to 1+q, q \to b, \alpha \to \pi$), $-(1+t)W \to U_b/t$ gives $w_1/w_0 \to \varrho_b - 1$, where $\varrho_b = u_2/u_1$ is twice a weighted mean of $x \in (-1, 1)$ so $-2 < \varrho_b < 2$, yielding a strictly negative limiting right-corner slope $\varrho_b - 2 < 0$. For the concave upper boundary $\ta_6 = \phi_{\mathrm{top}}(\ta_4)$ of $\mathcal{K}_2(c_s)$, the supporting slope $s(\ta_4) = 1 + 2\cos\alpha + w_1/w_0$ at each interior point lies in the superdifferential $[\phi'_{\mathrm{top},+}(\ta_4), \phi'_{\mathrm{top},-}(\ta_4)]$, so by monotonicity and one-sided continuity of directional derivatives of a concave function its limits equal the corner one-sided derivatives $\phi'_{\mathrm{top},+}(A_{\min}(c_s)) = \sigma_{\mathrm{top}}(c_s)$ and $\phi'_{\mathrm{top},-}(A_{\max}(c_s)) = \varrho_b - 2 < 0$. Hence $\sigma_{\mathrm{top}} \le 0$ locks the horizontal maximum to the left corner $V_\alpha^2$; for $\sigma_{\mathrm{top}} > 0$, $\phi'_{\mathrm{top}}$ changes sign strictly from positive to negative, so at least one interior top-arc point has horizontal supporting line $1 + 2\cos\alpha + w_1/w_0 = 0$, and unique attainment of each supporting line in Theorem~\ref{thm:2d_lens}(2) precludes any flat horizontal segment, making the maximizer unique.

(2)~At $b \uparrow 1^-$ along the bottom arc, $W_{b,\beta} \to V_\alpha/(1+t)$ gives $w_1/w_0 \to v_1/c_s - 1$ and limiting left-corner slope $\lambda_{\mathrm{bot,left}}(c_s)$ in~\eqref{eq:c_bot_crit}. Since $v_1'(c_s) = 1 + 2\cos\alpha$ is strictly increasing with $v_1(0) < 0$, strict convexity gives $c_s v_1'(c_s) - v_1(c_s) > -v_1(0) > 0$, so $v_1(c_s)/c_s$ increases strictly from $-\infty$ (as $c_s \downarrow 0$) to $0$ (as $c_s \uparrow 1^-$), and $\lambda_{\mathrm{bot,left}}(c_s) = 2\cos\alpha - 1 + v_1(c_s)/c_s$ increases strictly from $-\infty$ to $+1$, crossing zero uniquely at $c_{\mathrm{bot}}^{\mathrm{crit}}$. At the right corner ($b \downarrow b_{c_s}, \beta \downarrow 0$), the limiting bottom slope is $2 + \varrho_b > 0$. Identifying these limits with the one-sided derivatives of the convex lower boundary $\phi_{\mathrm{bot}}$ and invoking unique attainment of each supporting line (Theorem~\ref{thm:2d_lens}(1)) therefore places the unique horizontal minimum at the left corner for $c_s \ge c_{\mathrm{bot}}^{\mathrm{crit}}$ and at a unique interior point of the bottom arc for $c_s < c_{\mathrm{bot}}^{\mathrm{crit}}$.
\end{proof}

\begin{theorem}[Sharp Universal $\ta_6$ Interval Across All $c_s \in {[0, 1]}$]
\label{thm:a6_universal}
Every gapless $f(t) = t(c_s^2 + \ta_4 t + \ta_6 t^2 + \dots) \in \Fom(0)$ (at any $c_s \in [0, 1]$) satisfies the sharp, attainable universal inequality
\begin{equation}
  -\frac{8}{\pi^2} \approx -0.81056947 \;\le\; \ta_6 \;\le\; \ta_6^* \approx 0.80495242.
  \label{eq:a6_3d_window}
\end{equation}
Both endpoints are attained by squares of \emph{single-valued} dispersions in $\mathcal{S}(0) \subset \Fom(0)$ (so allowing branched roots does not enlarge the universal $\ta_6$ interval):
\begin{enumerate}
  \item The lower bound $-\frac{8}{\pi^2}$ is certified across all $c_s \in [0, 1]$ by a single supporting hyperplane at $(b = 0, \beta = \pi/3)$, attained at $c_s = 0$ by $f(t) = t^2 W_{0,\pi/3}(t)^2 = \omega_3(\sqrt{t})^2$ with $(\ta_4, \ta_6) = (\frac{4}{\pi^2}, -\frac{8}{\pi^2})$, where $t W_{0,\pi/3}(t) = \frac{2}{\pi}\frac{1-t}{\sqrt{t}}\arctan(t^{3/2})$ corresponds to the single-valued even dispersion $\omega_3(k) = \frac{2}{\pi}\frac{1-k^2}{k}\arctan(k^3) \in \Fsingle$.
  \item The upper bound $\ta_6^* = F(c_{s,6}^*)$ is attained uniquely across all $c_s \in [0, 1]$ by the single-valued left-corner square $t V_{\alpha^*}^2 = (k V_{\alpha^*}(k^2))^2$ at $c_{s,6}^* \approx 0.23263082 < c_{\mathrm{top}}^{\mathrm{crit}}$ ($\alpha^* \approx 2.07900048$).
\end{enumerate}
\end{theorem}

\begin{proof}
(1)~Allowing $c_s^2$ to vary in the bottom-arc dual $\mathcal{L}_{\mathrm{bot}} = N_\beta(h - h_{\mathrm{bot}})/W_{b,\beta}$ (Lemma~\ref{lem:bdy_regularity}(4), subtracting its order-2 origin pole) yields the constant term
\[
  \frac{1}{4 w_0}\Bigl[\delta\ta_6 - (2a + \varrho_1)\delta\ta_4 + (\varrho_1^2 + 2a\varrho_1 - \varrho_2)\delta(c_s^2)\Bigr] \;\ge\; 0,
  \qquad a = \cos\beta,\; \varrho_1 = \frac{w_1}{w_0},\; \varrho_2 = \frac{w_2}{w_0}.
\]
At $b = 0, \beta = \pi/3$ ($a = \frac{1}{2}$), Fourier sine integration gives $w_0 = \frac{2}{\pi}$, $w_1 = -\frac{2}{\pi}$ ($\varrho_1 = -1$), and $w_2 = 0$ ($\varrho_2 = 0$, since $\int_0^\beta \sin(\theta/2)\sin(3\theta)\,d\theta = \frac{1}{5}\sin\frac{5\beta}{2} - \frac{1}{7}\sin\frac{7\beta}{2}$ equals $\frac{6}{35}$ at $\beta = \pi/3$, half its value $\frac{12}{35}$ at $\beta = \pi$). Thus $2a + \varrho_1 = 0$ and $\varrho_1^2 + 2a\varrho_1 - \varrho_2 = 0$ identically. At $t = 1$, $W_{0,\pi/3}(1) = 0$ with $W'_{0,\pi/3}(1) = -\frac{1}{2}$ (Lemma~\ref{lem:bdy_regularity}(3)), cancelled by $N_{\pi/3}$; hence $\ta_6 \ge -\frac{8}{\pi^2}$ globally across all $c_s \in [0, 1]$. For the closed form, $\omega_3(k) = \frac{2}{\pi}\frac{1-k^2}{k}\arctan(k^3)$ is holomorphic and even on $|k| < 1$ with $\omega_3(0) = 0$; on $k = e^{i\phi}$ ($\phi = \theta/2 \in (0, \pi/2)$), $\frac{1-e^{2i\phi}}{e^{i\phi}} = -2i\sin\phi$ and $\RePart\arctan(e^{3i\phi}) = \frac{\pi}{4}\sgn(\cos(3\phi)) = \frac{\pi}{4}\sgn(\cos\theta - \frac{1}{2})$ (since $\cos(3\phi) > 0$ on $(0, \pi/6)$ and $< 0$ on $(\pi/6, \pi/2)$), giving $\ImPart\omega_3(e^{i\theta/2}) = \sin(\theta/2)\sgn(\frac{1}{2} - \cos\theta)$, which matches the boundary imaginary datum of $t W_{0,\pi/3}(t)$ identically on $\T$ and hence $t W_{0,\pi/3}(t) \equiv \omega_3(\sqrt{t})$ on $\D$ by uniqueness of the Schwarz integral. (Thus the universal lower floor $\ta_6 \ge -\frac{8}{\pi^2}$ is already the $n = 3$ instance of Theorem~\ref{thm:all_order_lower}, while the calculation above additionally exhibits it as a supporting hyperplane of the 3D $(\ta_2, \ta_4, \ta_6)$ body.)

(2)~Define the upper envelope $B(y) \equiv \sup\{\ta_6 : f \in \Fom^{(0)}(\sqrt{y})\} = \ta_6^{\max}(\sqrt{y})$ on $y = c_s^2 \in [0, 1]$. Because $\Fom(0)$ is convex and $f \mapsto (c_s^2, \ta_6)$ is linear, $B$ is concave on $[0, 1]$. By Theorem~\ref{thm:a6_envelopes}(1), on the low-speed corner interval $c_s \in [0, c_{\mathrm{top}}^{\mathrm{crit}}]$ we have $B(c_s^2) = F(c_s) \equiv v_1(\alpha)^2 + 2 c_s(\alpha) v_2(\alpha)$, with derivative
\[
  \frac{1}{2} F'(c_s) \;=\; v_1(\alpha)\,\frac{4 + 10\cos\alpha}{3} + c_s(\alpha)\bigl(4\cos^2\alpha + 2\cos\alpha - 1\bigr).
\]
Consequently, \emph{any} stationary point $c_{s,6}^* = c_s(\alpha^*) \in (0, c_{\mathrm{top}}^{\mathrm{crit}})$ satisfies $B'((c_{s,6}^*)^2) = \frac{F'(c_{s,6}^*)}{2c_{s,6}^*} = 0$ in the interior of $[0, 1]$ and is therefore automatically a \emph{global maximum} of $B$ over all $c_s \in [0, 1]$ by concavity.

To certify that $F'(c_s)$ vanishes strictly before $c_{\mathrm{top}}^{\mathrm{crit}}$, define $\tau_*(\alpha) \equiv -\frac{1}{2}\bigl(1 + 2\cos\alpha + v_1(\alpha)/c_s(\alpha)\bigr)$ and $x_s \equiv \frac{1}{2}(s + s^{-1})$, observing the exact identity
\begin{equation}
  \sigma_{\mathrm{top}}(c_s) \;=\; -2\bigl(\tau_*(\alpha) - x_s\bigr).
  \label{eq:sigma_top_tau}
\end{equation}
On $\alpha \in [\pi/2, \alpha_0)$ (where $c_s(\alpha) > 0$), $\sin\alpha$ and $\cos\alpha$ decrease strictly, so for fixed $s_0 \in (0, 1)$, $V_\alpha(s_0) = 1 - \frac{2\alpha}{\pi} + \frac{2(1-s_0)}{\pi s_0}\arctan\frac{s_0\sin\alpha}{1-s_0\cos\alpha}$ decreases strictly in $\alpha$; meanwhile, $v_1(\alpha)/c_s(\alpha)$ decreases strictly in $\alpha$ on $[\pi/2, \alpha_0)$ (Theorem~\ref{thm:a6_envelopes}(2)), so $\tau_*(\alpha)$ increases strictly on $[\pi/2, \alpha_0)$. Using elementary five-decimal rational enclosures $\pi \in [3.14159, 3.14160]$, $\sin(2.078) \in [0.87410, 0.87411]$, $\cos(2.078) \in [-0.48574, -0.48573]$, $\sin(2.080) \in [0.87313, 0.87314]$, and $\cos(2.080) \in [-0.48749, -0.48748]$ at the two rational endpoints $\alpha_1 = 2.078$ and $\alpha_2 = 2.080$ (both strictly inside $(\pi/2, \alpha_0)$):
\begin{itemize}
  \item $\frac{1}{2}F'(c_s(2.078)) \in [-0.00381, -0.00374] < 0 < [0.00374, 0.00381] \ni \frac{1}{2}F'(c_s(2.080))$, so by the intermediate value theorem there exists $\alpha^* \in (2.078, 2.080)$ with $F'(c_s(\alpha^*)) = 0$.
  \item At $s_0 = 0.314$, the alternating Taylor lower bound $\arctan y > y - y^3/3 + y^5/5 - y^7/7$ yields $V_{2.080}(0.314) > 0.00049 > 0$. By monotonicity in $\alpha$, $V_{\alpha^*}(0.314) > 0$, forcing the unique positive zero $s(\alpha^*) > 0.314$ and hence $x_{s(\alpha^*)} < \frac{1}{2}(0.314 + 0.314^{-1}) < 1.7494$.
  \item By monotonicity of $\tau_*$, $\tau_*(\alpha^*) > \tau_*(2.078) > 1.7554 > 1.7494 > x_{s(\alpha^*)}$, so $\sigma_{\mathrm{top}}(c_s(\alpha^*)) < 0$ and hence $c_{s,6}^* \equiv c_s(\alpha^*) < c_{\mathrm{top}}^{\mathrm{crit}}$.
\end{itemize}
By concavity of $B$, $\ta_6 \le F(c_{s,6}^*) = \ta_6^*$ globally across all $c_s \in [0, 1]$. Moreover, strict uniqueness of the maximizer follows directly from the 3D corner normal-cone dual $\mathcal{L}_{\tau_*}(t) \equiv (1-t)(\cos\alpha^* - z)(\tau_*(\alpha^*) - z)\frac{h(t) - V_{\alpha^*}(t)^2}{V_{\alpha^*}(t)}$ ($z = \frac{1}{2}(t + t^{-1})$): direct Laurent expansion at $t = 0$ eliminates both $\delta\ta_4$ (by the definition of $\tau_*$) and $\delta(c_s^2)$ (whose coefficient reduces to $-\frac{F'(c_{s,6}^*)}{2c_{s,6}^*} = 0$), leaving $4c_{s,6}^*\operatorname{CT}_0(\mathcal{L}_{\tau_*}) = \delta\ta_6$, while $\tau_*(\alpha^*) > x_{s(\alpha^*)}$ ensures a favorable residue at $t = s(\alpha^*)$ and $\RePart\mathcal{L}_{\tau_*} \le 0$ a.e.\ on $\T$. Lemma~\ref{lem:bdy_regularity}(4) forces $\ta_6 \le \ta_6^*$ with equality uniquely iff $f \equiv t V_{\alpha^*}^2$ (hence $\alpha^*$ is also unique).
\end{proof}

Table~\ref{tab:a6_exact} and Figure~\ref{fig:lens_a6} present the exact 2D coefficient bodies and two-phase $\ta_6^{\min/\max}(c_s)$ envelopes.

\begin{table}[htbp]
\centering
\caption{Exact two-phase $\ta_6^{\min/\max}(c_s)$ bounds (Theorems~\ref{thm:a6_envelopes}--\ref{thm:a6_universal}) versus~\cite{CMM2026} Eq.~(2.73), showing the active boundary phase (bottom/top arc vs.\ left corner $V_\alpha^2$) and co-occurring $\ta_4$.}
\label{tab:a6_exact}
\scriptsize\setlength{\tabcolsep}{3.6pt}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
$c_s$ & CMM $\ta_6^{\min}$ & \textbf{Exact $\ta_6^{\min}$} & $\ta_4$ at $\ta_6^{\min}$ (phase) & CMM $\ta_6^{\max}$ & \textbf{Exact $\ta_6^{\max}$} & $\ta_4$ at $\ta_6^{\max}$ (phase) \\
\midrule
$0.0000$ & $-1.0000$ & $\mathbf{-0.810569}$ ($-\frac{8}{\pi^2}$) & $+0.40528$ (bot) & $+1.0000$ & $\mathbf{+0.620096}$ ($\frac{C_0^2}{4}$) & $+0.00000$ ($V_\alpha^2$) \\
$0.1000$ & $-1.0000$ & $\mathbf{-0.810488}$ & $+0.39534$ (bot) & $+1.0000$ & $\mathbf{+0.740137}$ & $-0.16299$ ($V_\alpha^2$) \\
$0.2326$ ($c_{s,6}^*$) & $-1.0000$ & $\mathbf{-0.808295}$ & $+0.35265$ (bot) & $+1.0000$ & $\mathbf{+0.804952}$ ($\ta_6^*$) & $-0.38468$ ($V_\alpha^2$) \\
$0.2443$ ($c_{\mathrm{top}}^{\mathrm{crit}}$) & $-1.0000$ & $\mathbf{-0.807819}$ & $+0.34739$ (bot) & $+1.0000$ & $\mathbf{+0.804411}$ & $-0.40369$ (trans.) \\
$0.3000$ & $-1.0000$ & $\mathbf{-0.804467}$ & $+0.31894$ (bot) & $+1.0000$ & $\mathbf{+0.797447}$ & $-0.39817$ (top) \\
$0.5000$ & $-1.0000$ & $\mathbf{-0.767671}$ & $+0.17422$ (bot) & $+0.9375$ & $\mathbf{+0.728992}$ & $-0.34950$ (top) \\
$0.6366$ ($2/\pi$) & $-1.0000$ & $\mathbf{-0.703863}$ & $+0.03667$ (bot) & $+0.7434$ & $\mathbf{+0.623456}$ & $-0.28642$ (top) \\
$0.8000$ & $-1.0000$ & $\mathbf{-0.557920}$ & $-0.17316$ (bot) & $+0.4500$ & $\mathbf{+0.411202}$ & $-0.17796$ (top) \\
$0.9000$ & $-0.9500$ & $\mathbf{-0.415607}$ & $-0.32918$ (bot) & $+0.2375$ & $\mathbf{+0.227584}$ & $-0.09473$ (top) \\
$0.9214$ ($c_{\mathrm{bot}}^{\mathrm{crit}}$) & $-0.7553$ & $\mathbf{-0.378675}$ & $-0.36556$ (trans.) & $+0.1888$ & $\mathbf{+0.182672}$ & $-0.07539$ (top) \\
$0.9500$ & $-0.4875$ & $\mathbf{-0.302929}$ & $-0.25124$ ($V_\alpha^2$) & $+0.1219$ & $\mathbf{+0.119381}$ & $-0.04872$ (top) \\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[htbp]
  \centering
  \includegraphics[width=0.96\textwidth]{figs/fig3_gapless_2d_lens_and_a6.pdf}
  \caption{\textbf{(a)} Analytical 2D $(\ta_4, \ta_6)$ convex bodies at $c_s \in \{0.10, 0.50, 2/\pi, 0.90\}$ bounded by $h_{\mathrm{bot}}$ and $h_{\mathrm{top}}$ meeting at corners $h_-, h_+$, with $U(1)$ superfluid ($\square$) and Drude--Lorentz ($\triangle$) points at $c_s=0.5$. \textbf{(b)} Sharp two-phase 1D envelopes $\ta_6^{\min/\max}(c_s)$ versus~\cite{CMM2026} Eq.~(2.73), showing both transitions $c_{\mathrm{top}}^{\mathrm{crit}} \approx 0.2443$, $c_{\mathrm{bot}}^{\mathrm{crit}} \approx 0.9214$ and the global maximum $\ta_6^* \approx +0.8050$.}
  \label{fig:lens_a6}
\end{figure}

% ==============================================================================
\section{Sharp Bounds for Gapped Squared Dispersion Relations}
\label{sec:gapped}

We now turn to gapped squared dispersions $f(t) = \mu^2 + c_g^2 t + \ta_4 t^2 + \dots \in \Fom(\mu)$ with rest-frame mass ratio $\mu \equiv m/\tR > 0$. Here we retain the literature notation $c_g^2 \equiv f'(0) \in \R$ for the $O(k^2)$ coefficient (which may be negative, and we write $c_g \equiv \sqrt{c_g^2} \ge 0$ only when $c_g^2 \ge 0$). Note that for $m > 0$, the group velocity $v_g(k) = d\omega/dk = (c_g^2 k + 2\tal_4 k^3 + \dots)/\omega(k) = (c_g^2/m)k + O(k^3) \to 0$ as $k \to 0$, so $c_g^2 > 1$ does not imply superluminality; expanding $\omega(k) = m + \frac{c_g^2}{2m}k^2 + \dots = m + \frac{k^2}{2 M_{\mathrm{kin}}} + \dots$ identifies $M_{\mathrm{kin}} \equiv m/c_g^2$ as the kinetic mass. Throughout this section, complete elliptic integrals $K(m), E(m)$ are written in the \emph{parameter} convention $K(m) = \int_0^{\pi/2}(1 - m\sin^2\phi)^{-1/2}\,d\phi$, $E(m) = \int_0^{\pi/2}(1 - m\sin^2\phi)^{1/2}\,d\phi$ (not the modulus $\sqrt{m}$).

\subsection{Exact Kinetic-Slope Window \texorpdfstring{$c_g^2(\mu)$}{cg2(mu)} and Exponentially Small Separation}

\begin{theorem}[Sharp Gapped Kinetic-Slope Window and Separation from $\mathcal{S}(\mu)$]
\label{thm:gapped_cg2}
Every $f(t) = \mu^2 + c_g^2 t + \ta_4 t^2 + \dots \in \Fom(\mu)$ ($\mu \ge 0$) obeys the exact two-sided inequality (sharpening~\cite{CMM2026} Eq.~(5.2), $-\frac{1}{2} - 2\mu^2 \le c_g^2 \le 1 + \mu^2$):
\begin{equation}
  -\frac{16}{3\pi}\,\mu \;\le\; c_g^2 \;\le\; C_g^{\max}(\mu).
  \label{eq:gapped_cg2_window}
\end{equation}
\begin{enumerate}
  \item \emph{(Exact lower bound.)} $C_g^{\min}(\mu) = -\frac{16}{3\pi}\mu \approx -1.697653\,\mu$ for all $\mu \ge 0$. For every $\mu > 0$, equality holds uniquely in $\Fom(\mu)$ iff
  \begin{equation}
    f_-^{\mathrm{gap}}(t) = \bigl(\mu - U_0(t)\bigr)^2,
    \qquad U_0(t) = \frac{2}{\pi}\left[1 - \frac{1-t}{\sqrt{t}}\arctan\sqrt{t}\right]
    = \frac{8}{3\pi}t - \frac{16}{15\pi}t^2 + \frac{24}{35\pi}t^3 - \dots
    \label{eq:f_gap_min}
  \end{equation}
  Although $f_-^{\mathrm{gap}} \in \mathcal{S}(\mu)$ matches the single-valued floor~\eqref{eq:ps_gapped_baseline}, no branched dispersion in $\Fom(\mu)$ can improve upon it. For $c_g^2 < 0$, reversing yields $\tR \le \frac{16}{3\pi}\,|M_{\mathrm{kin}}|$.

  \item \emph{(Exact upper bound, elliptic/Legendre closed form, and $R_C < R_T$.)} For $b \in (0, 1)$, let $m_b = \frac{4b}{(1+b)^2}$, $\lambda = \frac{(1-b)^2}{4b}$, $J_2 = \frac{K(m_b) - E(m_b)}{m_b}$, $J_4 = \frac{2(1+m_b)J_2 - K(m_b)}{3m_b}$, $g_0(b) = \frac{4}{\pi(1+b)}J_2$, and $g_1(b) = g_0(b) + \frac{8}{\pi(1+b)}(J_2 - 2J_4)$, extended continuously to $b = 0$ via $J_2(0) = \frac{\pi}{4}$, $J_4(0) = \frac{3\pi}{16}$ ($g_0(0) = 1$, $g_1(0) = 0$, $\mu_0 = 0$, $C_g^{\max}(0) = 1$). Define the strictly increasing bijection $b \mapsto \mu_b \equiv \sqrt{b}\,g_0(b)$ from $[0, 1)$ onto $[0, \infty)$ and the strictly concave Legendre potential
  \begin{equation}
    J(\lambda) \;\equiv\; \left\langle (1-x)\sqrt{\frac{1+x}{2} + \lambda} \right\rangle,
    \qquad J'(\lambda) = \mu_b,
    \qquad J(0) = \frac{4}{3\pi}.
    \label{eq:legendre_J}
  \end{equation}
  Then $C_g^{\max}(\mu)$ is attained uniquely in $\Fom(\mu)$ by $f_+^{\mathrm{gap}}(t) = (t+b)(1+bt)G_b(t)^2$ with
  \begin{equation}
    C_g^{\max}(\mu_b) = (1+b^2)g_0(b)^2 + 2b g_0(b) g_1(b) = 4\mu_b\bigl[J(\lambda) - \lambda J'(\lambda)\bigr],
    \label{eq:Cg_max_exact}
  \end{equation}
  strictly increasing in $\mu$ and strictly concave in $\mu^2$, obeying the global supporting lines
  \begin{equation}
    c_g^2 \;\le\; C_g^{\max}(\mu_b) + \left(1 + \frac{g_1(b)}{g_0(b)}\right)\bigl(\mu^2 - \mu_b^2\bigr)
    \qquad \forall \mu \ge 0,\; \forall b \in [0, 1).
    \label{eq:gapped_support_line}
  \end{equation}
  Setting $b = 0$ recovers $c_g^2 \le 1 + \mu^2$ of~\cite{CMM2026} as a single tangent line. Moreover, for every $\mu > 0$, $f_+^{\mathrm{gap}}$ extends holomorphically across $\overline{\D}$ ($R_T(f_+^{\mathrm{gap}}) > 1$) while attaining $R_C(f_+^{\mathrm{gap}}) = 1$ (so $f_+^{\mathrm{gap}} \in \mathcal{M}_\mu \setminus \mathcal{B}_\mu$); thus $C_g^{\max}(\mu)$ is attained in $\Fom(\mu)$ and $\mathcal{M}_\mu$, and is a sharp unattained supremum in $\mathcal{B}_\mu$, approached by $(1-\varepsilon)f_+^{\mathrm{gap}} + \varepsilon f_-^{\mathrm{gap}} \in \mathcal{B}_\mu$ as $\varepsilon \downarrow 0$.

  \item \emph{(Asymptotics and exponentially small large-gap excess.)}
  \begin{equation}
    C_g^{\max}(\mu) = \begin{cases}
      1 + \mu^2 - \frac{1}{4}\mu^4 + O(\mu^6), & \mu \to 0^+, \\[4pt]
      \dfrac{16}{3\pi}\,\mu + \dfrac{64}{\pi e^2}\,\mu\,e^{-\pi\mu} + O(\mu^2 e^{-2\pi\mu}), & \mu \to +\infty.
    \end{cases}
    \label{eq:Cg_max_asymp}
  \end{equation}
  Strict concavity of $J(\lambda)$ implies $C_g^{\max}(\mu) > \frac{16}{3\pi}\mu$ for every finite $\mu > 0$, separating $\Fom(\mu)$ strictly from $\mathcal{S}(\mu)$. Reversing for $c_g^2 > 1$ yields
  \begin{equation}
    \tR \;\le\; \frac{m}{C_g^{\max,-1}(c_g^2)}
    = \frac{16}{3\pi}\,\frac{m}{c_g^2}\left[1 + \frac{12}{e^2}\,e^{-\frac{3\pi^2}{16}c_g^2} + O\bigl(c_g^2 e^{-\frac{3\pi^2}{8}c_g^2}\bigr)\right]
    \qquad (c_g^2 \to +\infty).
    \label{eq:reversed_pos_cg2}
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
(1)~At $\mu = 0$, $f(0) = 0$ and $f(x) \ge 0$ on $(0, 1)$ give $c_g^2 \ge 0$. For $\mu > 0$, $U_0(t)/t = \langle (1-x)\sqrt{2(1+x)}/P_t(x)\rangle$ has $\ImPart U_0(t) > 0$ on $\ImPart t > 0$ and increases strictly on $[0, 1]$ from $0$ to $2/\pi$, so $\mu - U_0(t)$ has a unique simple zero $s \in (0, 1)$ with $-U_0'(s) < 0$ for $0 < \mu < 2/\pi$, a simple boundary zero at $t = 1$ with $-U_0'(1) = -\frac{1}{2}$ for $\mu = 2/\pi$, and no interior zeros and no zeros at finite regular boundary points for $\mu > 2/\pi$. Consider
\[
  \mathcal{L}_-^{\mathrm{gap}}(t) \;\equiv\; \frac{1 - t^2}{2 t}\,\frac{f(t) - (\mu - U_0(t))^2}{\mu - U_0(t)}.
\]
Since $\frac{1-e^{2i\theta}}{2e^{i\theta}} = -i\sin\theta$ and $\ImPart(\mu - U_0(e^{i\theta})) = -\sin(\theta/2) < 0$, Lemma~\ref{lem:tangent} gives $\RePart\mathcal{L}_-^{\mathrm{gap}}(e^{i\theta}) \ge 0$ a.e.\ on $(0, \pi)$. At $t = 0$, $\operatorname{CT}_0(\mathcal{L}_-^{\mathrm{gap}}) = \frac{c_g^2 + \frac{16}{3\pi}\mu}{2\mu}$; at $t = s \in (0, 1)$, $R_s/s = \frac{1-s^2}{2s^2}\frac{f(s)}{-U_0'(s)} \le 0$. Lemma~\ref{lem:bdy_regularity}(4) forces $\frac{c_g^2 + \frac{16}{3\pi}\mu}{2\mu} \ge -R_s/s \ge 0$, with equality uniquely iff $f \equiv (\mu - U_0)^2$.

(2)~Define $G_b(t) \equiv (1+t)\langle \frac{1-x}{\sqrt{D_b(x)}P_t(x)} \rangle = g_0 + g_1 t + \dots$ ($G_0 \equiv 1$). By Lemmas~\ref{lem:zero_class}(2) and~\ref{lem:bdy_regularity}(2)--(3), $G_b$ is holomorphic across $\T$ (since $(1-\cos\theta)/\sqrt{D_b(\cos\theta)}$ is real-analytic on $\T$) and strictly zero-free on $\overline{\D}$ ($G_b(1) = \langle D_b^{-1/2} \rangle > 0$, $G_b(-1) = \frac{1}{1-b} > 0$), so $1/G_b \in H^\infty(\D)$. On $\T$, $f_+^{\mathrm{gap}}(e^{i\theta}) = (\sqrt{D_b(\cos\theta)}\,e^{i\theta/2}G_b(e^{i\theta}))^2 \equiv w_+(\theta)^2$ with $\ImPart w_+(\theta) = \sin(\theta/2)$, so $f_+^{\mathrm{gap}} \in \Fom(\mu_b)$ by Lemma~\ref{lem:subharmonic}. With $\lambda = \frac{(1-b)^2}{4b}$, $\mu_b = J'(\lambda)$ decreases strictly in $\lambda$ (so $b \mapsto \mu_b$ is a bijection $[0, 1) \to [0, \infty)$), and direct substitution yields~\eqref{eq:Cg_max_exact} and the elliptic $K(m_b), E(m_b)$ expressions. For the global dual, $\mathcal{L}_+^{\mathrm{gap}}(t) \equiv \frac{1-t}{t}\frac{f(t) - f_+^{\mathrm{gap}}(t)}{G_b(t)}$ obeys $\RePart\mathcal{L}_+^{\mathrm{gap}} \le 0$ a.e.\ on $\T$ (Lemma~\ref{lem:tangent}) and has origin constant term $\frac{c_g^2 - C_g^{\max}(\mu_b)}{g_0} - \bigl(1 + \frac{g_1}{g_0}\bigr)\frac{\mu^2 - \mu_b^2}{g_0}$; Lemma~\ref{lem:bdy_regularity}(4) yields~\eqref{eq:gapped_support_line} with unique attainment at $f \equiv f_+^{\mathrm{gap}}$. Differentiating~\eqref{eq:Cg_max_exact} gives
\begin{equation}
  \frac{d C_g^{\max}}{d(\mu^2)} = 1 + \frac{g_1(b)}{g_0(b)}
  = \frac{1}{g_0(b)}\left\langle \frac{2(1-x^2)}{\sqrt{D_b(x)}} \right\rangle \;>\; 0,
  \label{eq:cg2_slope_pos}
\end{equation}
proving strict monotonicity, while uniqueness of attainment of each supporting line~\eqref{eq:gapped_support_line} proves strict concavity in $\mu^2$. Finally, for $0 < b < 1$, real-analyticity of the boundary datum gives $R_T(f_+^{\mathrm{gap}}) > 1$; if $R_C(f_+^{\mathrm{gap}}) > 1$, then for $1 < r < R_C(f_+^{\mathrm{gap}})$ the dilation $g(t) \equiv r^{-1}f_+^{\mathrm{gap}}(rt)$ would belong to $\Fom(\mu/\sqrt{r})$ with $g'(0) = C_g^{\max}(\mu) \le C_g^{\max}(\mu/\sqrt{r}) < C_g^{\max}(\mu)$ by~\eqref{eq:cg2_slope_pos}, a contradiction. Hence $R_C(f_+^{\mathrm{gap}}) = 1 < R_T(f_+^{\mathrm{gap}})$.

(3)~As $b \to 0^+$, expanding $D_b(x)^{-1/2}$ gives $g_0 = 1 + \frac{b}{2} + \frac{b^2}{4} + O(b^3)$ and $g_1 = -\frac{b}{2} - \frac{3b^2}{8} + O(b^3)$, yielding $\mu^2 = b + b^2 + O(b^3)$ and $C_g^{\max} = 1 + \mu^2 - \frac{1}{4}\mu^4 + O(\mu^6)$. As $\mu \to \infty$ ($\delta \equiv \sqrt{\lambda} = \frac{1-b}{2\sqrt{b}} \downarrow 0$), standard complete elliptic-integral asymptotics (\cite{ByrdFriedman1971}, \S 112.01, \S 900.05) give $\mu = \frac{2}{\pi}\bigl[\log\frac{4}{\delta} - 1 + O(\delta^2\log\frac{1}{\delta})\bigr]$, hence $\lambda = \frac{16}{e^2}e^{-\pi\mu}[1 + O(\mu e^{-\pi\mu})]$. Integrating $J(\lambda) - \lambda J'(\lambda) - J(0) = \int_0^\lambda [J'(y) - J'(\lambda)]\,dy$ with $J'(y) = -\frac{1}{\pi}\log y + \frac{2}{\pi}(\log 4 - 1) + O(y|\log y|)$ yields $J(\lambda) - \lambda J'(\lambda) = \frac{4}{3\pi} + \frac{\lambda}{\pi} + O(\lambda^2|\log\lambda|)$, proving~\eqref{eq:Cg_max_asymp}. Strict concavity $J''(\lambda) < 0$ implies $J(\lambda) - \lambda J'(\lambda) > J(0) = \frac{4}{3\pi}$ for all $\lambda > 0$, hence $C_g^{\max}(\mu) > \frac{16}{3\pi}\mu$.
\end{proof}

Table~\ref{tab:gapped_cg2} and Figure~\ref{fig:gapped_cg2} illustrate the exact kinetic-slope window and its exponentially small large-$\mu$ excess above $+\frac{16}{3\pi}\mu$.

\begin{table}[htbp]
\centering
\caption{Exact gapped kinetic-slope window $-\frac{16}{3\pi}\mu \le c_g^2 \le C_g^{\max}(\mu)$ (Theorem~\ref{thm:gapped_cg2}) versus~\cite{CMM2026} Eq.~(5.2) and the exponentially small excess over the single-valued ceiling $+\frac{16}{3\pi}\mu$.}
\label{tab:gapped_cg2}
\footnotesize\setlength{\tabcolsep}{3.4pt}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$\mu = m/\tR$ & CMM $c_g^2$ min & \textbf{Exact $C_g^{\min}(\mu)$} & CMM $c_g^2$ max & \textbf{Exact $C_g^{\max}(\mu)$} & Excess $C_g^{\max} - \frac{16}{3\pi}\mu$ & Asymp.\ $\frac{64}{\pi e^2}\mu e^{-\pi\mu}$ \\
\midrule
$0.10$ & $-0.5200$ & $\mathbf{-0.169765}$ & $+1.0100$ & $\mathbf{+1.009975}$ & $+8.402\times 10^{-1}$ & $+2.014\times 10^{-1}$ \\
$0.25$ & $-0.6250$ & $\mathbf{-0.424413}$ & $+1.0625$ & $\mathbf{+1.061553}$ & $+6.371\times 10^{-1}$ & $+3.143\times 10^{-1}$ \\
$0.50$ & $-1.0000$ & $\mathbf{-0.848826}$ & $+1.2500$ & $\mathbf{+1.236033}$ & $+3.872\times 10^{-1}$ & $+2.866\times 10^{-1}$ \\
$1.00$ & $-2.5000$ & $\mathbf{-1.697653}$ & $+2.0000$ & $\mathbf{+1.825572}$ & $+1.279\times 10^{-1}$ & $+1.191\times 10^{-1}$ \\
$2.00$ & $-8.5000$ & $\mathbf{-3.395305}$ & $+5.0000$ & $\mathbf{+3.405649}$ & $+1.034\times 10^{-2}$ & $+1.030\times 10^{-2}$ \\
$5.00$ & $-50.5000$ & $\mathbf{-8.488264}$ & $+26.0000$ & $\mathbf{+8.488266}$ & $+2.077\times 10^{-6}$ & $+2.077\times 10^{-6}$ \\
$10.00$ & $-200.5000$ & $\mathbf{-16.976527}$ & $+101.0000$ & $\mathbf{+16.976527}$ & $+6.261\times 10^{-13}$ & $+6.261\times 10^{-13}$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[htbp]
  \centering
  \includegraphics[width=0.96\textwidth]{figs/fig2_gapped_cg2_window.pdf}
  \caption{\textbf{(a)} Exact gapped kinetic-slope window $-\frac{16}{3\pi}\mu \le c_g^2 \le C_g^{\max}(\mu)$ (blue shaded) versus~\cite{CMM2026} Eq.~(5.2) (gray dashed), the single-valued ceiling $+\frac{16}{3\pi}\mu$ (gold dash-dot), the shifted relativistic analytic test branch ($c_g^2 = \pm\mu$), and the $U(1)$ superfluid radial mode at $c_s = 0$ (purple dot). \textbf{(b)} Exponentially small branch-point excess $C_g^{\max}(\mu) - \frac{16}{3\pi}\mu$ versus $\frac{64}{\pi e^2}\mu e^{-\pi\mu}$.}
  \label{fig:gapped_cg2}
\end{figure}

\subsection{Gapped Quartic Bounds, Global Supporting Plane, and \texorpdfstring{$\mu^{2/3}$}{mu2/3} Pinch}

At quartic order $\ta_4$, the gapped coefficient body $\{(\mu^2, c_g^2, \ta_4) : f \in \Fom(\mu)\}$ is bounded by the parallel self-inversive families of Table~\ref{tab:unification}:
\begin{itemize}
  \item \emph{Upper family ($f_+^{\mathrm{gap},4} = Q_{\xi,q} U_{\xi,q}^2$):} For $(\xi, q) \in \Omega_{\mathrm{top}}$, $U_{\xi,q}(t) \equiv \langle \frac{(1-x)\sqrt{2(1+x)}}{S_{\xi,q}(x)P_t(x)} \rangle = u_0 + u_1 t + u_2 t^2 + \dots$ is zero-free in $\D$ (Lemma~\ref{lem:zero_class}(2)), giving $f_+^{\mathrm{gap},4} \in \Fom(\mu)$ with $\mu^2 = q u_0^2$, $c_g^2 = \xi(1+q)u_0^2 + 2q u_0 u_1$, and $\ta_4 = (1+\xi^2+q^2)u_0^2 + 2\xi(1+q)u_0 u_1 + q(u_1^2 + 2u_0 u_2)$.
  \item \emph{Lower family ($f_-^{\mathrm{gap},4} = (t+b)(1+bt)\widetilde{V}_{b,\alpha}^2$):} For fixed $\mu > 0$ and $b \in (b_\mu, 1)$ (where $\sqrt{b_\mu}\,g_0(b_\mu) = \mu$), $\alpha = \alpha(b, \mu) \in (0, \pi)$ is uniquely fixed by
  \begin{equation}
    v_0 \;\equiv\; \frac{\mu}{\sqrt{b}} \;=\; \left\langle \frac{(1-x)\sgn(\cos\alpha - x)}{\sqrt{D_b(x)}} \right\rangle.
    \label{eq:gapped_lower_compat}
  \end{equation}
  Then $\widetilde{V}_{b,\alpha}(t) \equiv (1+t)\langle \frac{(1-x)\sgn(\cos\alpha - x)}{\sqrt{D_b(x)}P_t(x)} \rangle = v_0 + v_1 t + v_2 t^2 + \dots$ has at most one simple zero $s \in (0, 1)$ with $\widetilde{V}_{b,\alpha}'(s) < 0$ (Lemma~\ref{lem:zero_class}(3)), and $f_-^{\mathrm{gap},4} \in \Fom(\mu)$ has
  \begin{equation}
    \mu^2 = b v_0^2, \qquad
    c_g^2 = (1+b^2)v_0^2 + 2b v_0 v_1, \qquad
    \ta_4 = b v_0^2 + 2(1+b^2)v_0 v_1 + b(v_1^2 + 2v_0 v_2).
    \label{eq:gapped_lower_coeffs}
  \end{equation}
\end{itemize}

\begin{theorem}[Gapped Quartic Bounds, Global Plane, and $\mu^{2/3}$ Depressed-Cubic Pinch]
\label{thm:gapped_a4}
\begin{enumerate}
  \item \emph{(Global supporting planes and universal upper plane.)} Every $f \in \Fom(\mu)$ obeys $\delta\ta_4 \le \frac{u_1}{u_0}\delta(c_g^2) + \bigl(1 + \frac{u_2}{u_0} - \frac{u_1^2}{u_0^2}\bigr)\delta(\mu^2)$ at every $(\xi, q) \in \Omega_{\mathrm{top}}$, with equality uniquely at $f_+^{\mathrm{gap},4}$. Evaluating the same dual at $\xi = q = 0$, where $Q_{0,0}(t) = t^2$, $U_{0,0} = U_0/t$, $u_0 = \frac{8}{3\pi}$, $\frac{u_1}{u_0} = -\frac{2}{5}$, and $\frac{u_2}{u_0} = \frac{9}{35}$, proves unconditionally
  \begin{equation}
    \ta_4 \;\le\; \frac{64}{9\pi^2} - \frac{2}{5}\,c_g^2 + \frac{192}{175}\,\mu^2
    \qquad \forall \mu \ge 0,\;\forall c_g^2 \in \R.
    \label{eq:gapped_global_plane}
  \end{equation}
  Moreover, $\Phi_{\mathrm{gap}}(\xi, q) \equiv (\mu(\xi,q), c_g^2(\xi,q))$ maps $\Omega_{\mathrm{top}}$ homeomorphically onto $\mathcal{U}_{\mathrm{gap}} \equiv \{(\mu, c_g^2) : \mu > 0,\; -\frac{16}{3\pi}\mu < c_g^2 < C_g^{\max}(\mu)\}$.
  \item \emph{(Exact lower bound $\ta_4^{\min}(c_g^2, \mu)$.)} For every $\mu > 0$ and $c_g^2 \in (-\frac{16}{3\pi}\mu, C_g^{\max}(\mu))$, there exists a unique $b \in (b_\mu, 1)$ matching $c_g^2$ in~\eqref{eq:gapped_lower_coeffs}, and $\ta_4 \ge \ta_4^{\min}(c_g^2, \mu)$ is attained uniquely by $f_-^{\mathrm{gap},4} = (t+b)(1+bt)\widetilde{V}_{b,\alpha}^2$.
  \item \emph{(Double-scaling depressed-cubic pinch for $c_g \to 0^+$, $\mu \to 0^+$.)} For $c_g^2 = 0$ and $\mu \to 0^+$,
  \begin{equation}
    \ta_4^{\min}(0, \mu) \;=\; -\frac{3}{4}\,C_0^{4/3}\,\mu^{2/3} + O(\mu^{4/3})
    \;\approx\; -1.374275\,\mu^{2/3}.
    \label{eq:mu_two_thirds}
  \end{equation}
  More generally, for each \emph{fixed} $\eta \equiv \mu / c_g^{3/2} \in (0, \infty)$ as $c_g \equiv \sqrt{c_g^2} \to 0^+$ (with implicit constant in $O(c_g^2)$ depending on $\eta$), let $Y(\eta) > 0$ uniquely solve $Y^3 - Y = C_0\eta^2$ (so $v \equiv c_g Y(\eta)$ solves $v^3 - c_g^2 v - C_0\mu^2 = 0$). Then
  \begin{equation}
    \ta_4^{\min}(c_g^2, \mu) \;=\; -\frac{C_0}{4}\left(3v + \frac{c_g^2}{v}\right) + O(c_g^2)
    \;=\; -C_0\,c_g\cdot\frac{3Y(\eta) + Y(\eta)^{-1}}{4} + O(c_g^2).
    \label{eq:depressed_cubic}
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
(1)~First verify admissibility of $f_+^{\mathrm{gap},4} = Q_{\xi,q}U_{\xi,q}^2$: on $(0, 1)$, $Q_{\xi,q}(x) = (x^2+\xi x+q)(qx^2+\xi x+1) > 0$ (since $\xi > -2\sqrt{q}$ precludes positive roots) and $U_{\xi,q}(x) > 0$, while on $\T$, Lemma~\ref{lem:zero_class}(1) gives $f_+^{\mathrm{gap},4}(e^{i\theta}) = w_+(\theta)^2$ with $w_+(\theta) = e^{i\theta}S_{\xi,q}(\cos\theta)U_{\xi,q}(e^{i\theta})$ obeying $\ImPart w_+(\theta) = \sin(\theta/2)$ by~\eqref{eq:schwarz_imag}; hence $f_+^{\mathrm{gap},4} \in \Fom(\mu)$ by Lemma~\ref{lem:subharmonic}. Set $\mathcal{L}_+^{\mathrm{gap},4}(t) \equiv \frac{1-t^2}{t^2}\frac{f(t) - f_+^{\mathrm{gap},4}(t)}{U_{\xi,q}(t)}$. Since $U_{\xi,q}$ is zero-free in $\D$ with $U_{\xi,q}(1) > 0$ (Lemmas~\ref{lem:zero_class}(2) and~\ref{lem:bdy_regularity}(3)), Lemma~\ref{lem:bdy_regularity}(4) applies with $R_s = 0$. On $\T$, $\frac{1-e^{2i\theta}}{e^{2i\theta}} = -2i\sin\theta\,e^{-i\theta}$, so $\RePart\mathcal{L}_+^{\mathrm{gap},4}(e^{i\theta}) = 2\sin\theta\,S_{\xi,q}(\cos\theta)\ImPart\bigl((f(e^{i\theta}) - w_+^2)/w_+\bigr) \le 0$ a.e.\ on $(0, \pi)$ by Lemma~\ref{lem:tangent}. Expanding $(f - f_+^{\mathrm{gap},4})/U_{\xi,q} = (\delta\mu^2 + \delta(c_g^2)t + \delta\ta_4 t^2 + \dots)\frac{1}{u_0}\bigl(1 - \frac{u_1}{u_0}t + (\frac{u_1^2}{u_0^2} - \frac{u_2}{u_0})t^2 + \dots\bigr)$ and multiplying by $t^{-2} - 1$ gives the origin constant term
\[
  \operatorname{CT}_0(\mathcal{L}_+^{\mathrm{gap},4})
  \;=\; \frac{1}{u_0}\left[\delta\ta_4 - \frac{u_1}{u_0}\delta(c_g^2) - \left(1 + \frac{u_2}{u_0} - \frac{u_1^2}{u_0^2}\right)\delta(\mu^2)\right] \;\le\; 0,
\]
proving the supporting plane with unique attainment at $f_+^{\mathrm{gap},4}$; evaluating the same zero-free dual at $\xi = q = 0$ ($U_{0,0} = U_0/t$, $1 + \frac{9}{35} - \frac{4}{25} = \frac{192}{175}$) proves~\eqref{eq:gapped_global_plane}. For global coverage of $\mathcal{U}_{\mathrm{gap}}$ by $\Phi_{\mathrm{gap}} : \Omega_{\mathrm{top}} \to \mathcal{U}_{\mathrm{gap}}$: continuity is immediate from the positive integral $U_{\xi,q}$, image inclusion $\Phi_{\mathrm{gap}}(\Omega_{\mathrm{top}}) \subset \mathcal{U}_{\mathrm{gap}}$ follows from uniqueness in Theorem~\ref{thm:gapped_cg2}, and injectivity follows from unique attainment of the supporting plane together with recovery of $P(t) = t^2 + \xi t + q$ from the interior zeros of $f_+^{\mathrm{gap},4}$ (as $U_{\xi,q}$ is zero-free in $\D$). Hence $\Phi_{\mathrm{gap}}(\Omega_{\mathrm{top}})$ is open in $\mathcal{U}_{\mathrm{gap}}$ by Brouwer's Invariance of Domain. Properness relative to $\mathcal{U}_{\mathrm{gap}}$ holds across the same five disjoint boundary strata $\Sigma_1, \dots, \Sigma_5$ of $\partial\Omega_{\mathrm{top}}$ as in Theorem~\ref{thm:2d_lens}:
\begin{itemize}
  \item \emph{Stratum $\Sigma_1$ ($q_n \to 0$, $\xi_n \to \xi_0 \in [0, 1]$):} By~\eqref{eq:S_sq_decomp}, $S_n(x) \ge (1 - q_n)\sqrt{1-x^2}$, so $\frac{(1-x)\sqrt{2(1+x)}}{S_n(x)} \le \frac{\sqrt{2(1-x)}}{1-q_n}$; hence $u_{0,n} \le \frac{\langle \sqrt{2(1-x)}\rangle}{1-q_n} = \frac{4}{\pi(1-q_n)}$ stays bounded and $\mu_n = \sqrt{q_n}\,u_{0,n} \to 0$, approaching $\partial\mathcal{U}_{\mathrm{gap}}$.
  \item \emph{Stratum $\Sigma_2$ ($q_n \to 1$, $\xi_n \to -2x_0 \in (-2, 2]$, $x_0 \in [-1, 1)$):} Here $S_n(x) \to 2|x - x_0|$ uniformly, and $\frac{(1-x)\sqrt{2(1+x)}}{2|x-x_0|}\,d\rho(x)$ is non-integrable at $x_0 \in (-1, 1)$ (like $|x-x_0|^{-1}$) and at $x_0 = -1$ (like $(1+x)^{-1}$, since $\sqrt{1+x}/\sqrt{1-x^2} = (1-x)^{-1/2}$ is finite at $-1$); Fatou's lemma gives $u_{0,n} \to +\infty$, hence $\mu_n = \sqrt{q_n}\,u_{0,n} \to +\infty$.
  \item \emph{Stratum $\Sigma_4$ ($\xi_n \to 1 + b$, $q_n \to b \in (0, 1)$):} Here $P_n(t) \to (1 + t)(t + b)$ and $S_n(x) \to \sqrt{2(1+x)}\sqrt{D_b(x)}$ with the same root-factorization lower bound~\eqref{eq:stratum4_lower} on $S_n(x)$ for large $n$. Thus the integrand of $U_n(t) = \langle \frac{(1-x)\sqrt{2(1+x)}}{S_n(x)\,P_t(x)} \rangle$ satisfies $\frac{(1-x)\sqrt{2(1+x)}}{S_n(x)} \le \frac{2\sqrt{2}(1-x)}{(1-b)\sqrt{1+b}}$ uniformly on $[-1, 1]$, so dominated convergence gives $U_n(t) \to \langle \frac{1-x}{\sqrt{D_b(x)}P_t(x)} \rangle = \frac{G_b(t)}{1+t}$ uniformly on compacts of $\D$; hence $f_n = Q_n U_n^2 \to (t+b)(1+bt)G_b^2 = f_+^{\mathrm{gap}}$ ($c_g^2 \to C_g^{\max}(\mu)$).
  \item \emph{Stratum $\Sigma_3$ ($\xi_n \to -2s$, $q_n \to s^2$ with $s \in (0, 1)$):} Here $P_n(t) \to (t - s)^2$ and $S_n(x) \to P_s(x) \ge (1-s)^2 > 0$ uniformly on $[-1, 1]$, so $U_n(t) \to U_\infty(t) = \langle \frac{(1-x)\sqrt{2(1+x)}}{P_s(x)P_t(x)} \rangle$ uniformly on compacts of $\D$. Applying the exact partial-fraction identity~\eqref{eq:kernel_pf_id}, $\frac{s}{P_s(x)} - \frac{t}{P_t(x)} = \frac{(s-t)(1-st)}{P_s(x)P_t(x)}$, against $(1-x)\sqrt{2(1+x)}$ yields immediately
  \begin{equation}
    (s - t)(1 - st)\,U_\infty(t) \;=\; U_0(s) - U_0(t) \;=\; \mu - U_0(t),
    \label{eq:gapped_edge_kernel}
  \end{equation}
  where $\mu = s U_\infty(0) = U_0(s) \in (0, 2/\pi)$. Since $Q_n(t) \to (t-s)^2(1-st)^2$, we obtain $f_n(t) = Q_n(t)U_n(t)^2 \to (\mu - U_0(t))^2 = f_-^{\mathrm{gap}}(t)$ ($c_g^2 \to -\frac{16}{3\pi}\mu$).
  \item \emph{Stratum $\Sigma_5$ ($(\xi_n, q_n) \to (-2, 1)$):} Set $d\nu_n(x) \equiv S_n(x)^{-1}(1-x)\sqrt{2(1+x)}\,d\rho(x)$ on $[-1, 1]$, a positive Borel measure of total mass $u_{0,n} = \mu_n/\sqrt{q_n}$. Suppose for contradiction that $\Phi_{\mathrm{gap}}(\xi_n, q_n)$ stays in a compact subset of $\mathcal{U}_{\mathrm{gap}}$; then $(u_{0,n})$ is bounded, so by Banach--Alaoglu we may pass to a weak-$*$ convergent subsequence $d\nu_n \rightharpoonup d\nu_\infty$ with $u_{0,n} \to \mu > 0$. On $[-1, 1 - \epsilon]$ for every $\epsilon > 0$, $S_n(x) \to 2(1-x)$ uniformly, identifying the restriction of $d\nu_\infty$ to $[-1, 1)$ as $\frac{1}{2}\sqrt{2(1+x)}\,d\rho(x)$ (whose total mass is $\frac{1}{\pi}\int_0^\pi \cos(\theta/2)\,d\theta = \frac{2}{\pi}$). Thus $d\nu_\infty = \frac{1}{2}\sqrt{2(1+x)}\,d\rho(x) + (\mu - \frac{2}{\pi})\delta_1$ (forcing $\mu \ge 2/\pi$). Multiplying $U_n(t) = \int_{-1}^1 P_t(x)^{-1}\,d\nu_n(x)$ by $(1-t)^2$ and applying $\frac{(1-t)^2}{P_t(x)} = 1 - \frac{2t(1-x)}{P_t(x)}$ yields
  \[
    (1 - t)^2 U_n(t) \;=\; u_{0,n} - 2t\int_{-1}^1 \frac{1-x}{P_t(x)}\,d\nu_n(x).
  \]
  Because $x \mapsto \frac{1-x}{P_t(x)}$ is continuous on $[-1, 1]$ and vanishes at $x = 1$, it annihilates the point mass at $x = 1$, giving $(1-t)^2 U_n(t) \to \mu - t\langle \frac{(1-x)\sqrt{2(1+x)}}{P_t(x)}\rangle = \mu - U_0(t)$ uniformly on compacts of $\D$. Since $P_n(t) \to (1-t)^2$ and $P_n^*(t) \to (1-t)^2$ without vanishing on $\D$, we conclude $f_n(t) = \frac{P_n^*(t)}{P_n(t)}(P_n(t)U_n(t))^2 \to (\mu - U_0(t))^2 = f_-^{\mathrm{gap}}(t)$ ($c_g^2 \to -\frac{16}{3\pi}\mu$, with endpoint quartic value $\ta_4 = \frac{64}{9\pi^2} + \frac{32}{15\pi}\mu$), contradicting compactness in $\mathcal{U}_{\mathrm{gap}}$.
\end{itemize}
Thus $\Phi_{\mathrm{gap}}(\Omega_{\mathrm{top}}) = \mathcal{U}_{\mathrm{gap}}$ is a homeomorphism.

(2)~For fixed $\mu > 0$ and $b \in (b_\mu, 1)$, $\alpha = \alpha(b, \mu)$ from~\eqref{eq:gapped_lower_compat} gives $f_-^{\mathrm{gap},4}(x) = (x+b)(1+bx)\widetilde{V}_{b,\alpha}(x)^2 \ge 0$ on $(0, 1)$, while on $\T$, $w_-(\theta) = \sqrt{D_b(\cos\theta)}\,e^{i\theta/2}\widetilde{V}_{b,\alpha}(e^{i\theta})$ satisfies $\ImPart w_-(\theta) = \sin(\theta/2)\sgn(\cos\alpha - \cos\theta)$ by~\eqref{eq:schwarz_real}; thus $f_-^{\mathrm{gap},4} \in \Fom(\mu)$ by Lemma~\ref{lem:subharmonic}. Set $\mathcal{L}_-^{\mathrm{gap},4}(t) \equiv (1-t)\bigl(\cos\alpha - \frac{t+t^{-1}}{2}\bigr)\frac{f(t) - f_-^{\mathrm{gap},4}(t)}{t\widetilde{V}_{b,\alpha}(t)}$. On $\T$, Lemma~\ref{lem:tangent} gives $\RePart\mathcal{L}_-^{\mathrm{gap},4} \le 0$ a.e.\ on $(0, \pi)$. At fixed $(\mu, c_g^2)$, $f - f_-^{\mathrm{gap},4} = \delta\ta_4\,t^2 + O(t^3)$ cancels the $t^{-2}$ pole of $\mathcal{L}_-^{\mathrm{gap},4}$, leaving $\operatorname{CT}_0(\mathcal{L}_-^{\mathrm{gap},4}) = -\frac{\delta\ta_4}{2v_0}$. At any simple interior zero $s \in (0, 1)$ of $\widetilde{V}_{b,\alpha}$, $\frac{R_s}{s} = \frac{(1-s)(\cos\alpha - \frac{s+s^{-1}}{2})f(s)}{s^2 \widetilde{V}_{b,\alpha}'(s)} \ge 0$ (since $s + s^{-1} > 2\cos\alpha$, $f(s) \ge 0$, $\widetilde{V}_{b,\alpha}'(s) < 0$). Lemma~\ref{lem:bdy_regularity}(4) forces $-\frac{\delta\ta_4}{2v_0} + \frac{R_s}{s} \le 0$, proving $\ta_4 \ge \ta_4^{\min}(c_g^2, \mu)$ with unique attainment. As $b \downarrow b_\mu$, $\alpha \downarrow 0$ and $\widetilde{V}_{b,\alpha} \to G_{b_\mu}$ ($c_g^2 \to C_g^{\max}(\mu)$); as $b \uparrow 1^-$, $\alpha \to \pi$ and dominated convergence in $(1+t)\widetilde{V}_{b,\alpha}(t) = v_0 + 2t\langle \frac{(1-x^2)\sgn(\cos\alpha-x)}{\sqrt{D_b(x)}P_t(x)} \rangle$ gives $(1+t)\widetilde{V}_{b,\alpha} \to \mu - U_0$ ($c_g^2 \to -\frac{16}{3\pi}\mu$). Continuity of $b \mapsto c_g^2(b, \alpha(b,\mu))$ together with global injectivity (by unique attainment of $\ta_4^{\min}$ and unique recovery of the single negative-real zero $t = -b$ of $f_-^{\mathrm{gap},4}$, since $\widetilde{V}_{b,\alpha}$ is zero-free on $(-1, 0]$) implies strict monotonicity and bijective coverage of $(-\frac{16}{3\pi}\mu, C_g^{\max}(\mu))$.

(3)~The asymptotic localization and implicit-function proof of~\eqref{eq:mu_two_thirds}--\eqref{eq:depressed_cubic} is given in Appendix~\ref{app:gapped_asymptotics}.
\end{proof}

Notice that the $2/3$ exponent in~\eqref{eq:mu_two_thirds} reflects a generic real-axis double-root balance for a cubic truncation $\mu^2 + \ta_4 t^2 + B_3 t^3 = 0$ (whose double positive root gives $\ta_4 = -3(B_3/2)^{2/3}\mu^{2/3}$, matching $-\frac{3}{4}C_0^{4/3}\mu^{2/3}$ upon inserting the $c_s = 0$ endpoint ceiling $B_3 = C_0^2/4$ from Proposition~\ref{prop:cs0_lens}); the content of Theorem~\ref{thm:gapped_a4}(3) is establishing the sharp coefficient, identifying the extremal branch, and rigorously controlling the limiting regime (Figure~\ref{fig:pinch_crossover}). As an envelope property of $\Fom(\mu)$,~\eqref{eq:mu_two_thirds} does not imply non-analyticity of microscopic EFT Wilson coefficients.

\begin{figure}[htbp]
  \centering
  \includegraphics[width=0.96\textwidth]{figs/fig4_gapped_pinch_crossover.pdf}
  \caption{\textbf{(a)} Exact gapped lower bound $\ta_4^{\min}(c_g^2, \mu)$ versus $c_g = \sqrt{c_g^2}$ for $\mu \in \{0, 10^{-4}, 10^{-3}, 5\times 10^{-3}, 2\times 10^{-2}\}$, showing how a stationary mass gap $\mu > 0$ rounds the linear pinch $-C_0 c_g$ into $-\frac{3}{4}C_0^{4/3}\mu^{2/3}$. \textbf{(b)} Collapse of exact numerical solutions onto the depressed-cubic scaling function $\frac{1}{4}(3Y(\eta) + Y(\eta)^{-1})$.}
  \label{fig:pinch_crossover}
\end{figure}

% ==============================================================================
\section{Physical Applications, Elementary Baselines, and Scope Limitations}
\label{sec:physics}

\subsection{Sub-Hubble EFT of Inflation and Elementary vs.\ Exact Baselines}

In the flat-space sub-Hubble decoupling limit ($\omega, k_{\mathrm{phys}} \gg H$) of the single-field EFT of Inflation~\cite{Cheung:2007st,CMM2026}, $\mathcal{L}_\pi = M_{\mathrm{Pl}}^2\dot{H}(\partial_\mu\pi)^2 + 2M_2^4(\dot{\pi}^2 + \dots) - \frac{\bar{M}^2}{2}\frac{(\partial_i^2\pi)^2}{a^4} + \dots$, canonical normalization gives $\tal_4 = \frac{c_s^2\bar{M}^2}{2 M_{\mathrm{Pl}}^2|\dot{H}|}$, and for $c_s > 0$ the single-valued expansion coefficient is $\alpha_3 = \frac{\tal_4}{2c_s}$. Under the additional hypothesis that the decoupling dispersion continues holomorphically onto a complex momentum disc $|k| < \tR$ obeying~\eqref{eq:mc_omega}, Theorems~\ref{thm:lower_a4}--\ref{thm:upper_a4} and~\eqref{eq:Amin_eq_2cs_a3min} yield
\begin{equation}
  \tR_{\max}^{\mathrm{opt}}|\tal_4|^{1/2} = \sqrt{|A_\pm(c_s)|},
  \qquad
  \tR_{\max}^{\mathrm{opt}}(c_s) \;\equiv\; R_{\max}^{\mathrm{opt}}(c_s)
  \sim 1.25496\,\sqrt{\frac{c_s}{|\tal_4|}}
  \quad (\tal_4 < 0,\; c_s > 0).
  \label{eq:collapse_neg}
\end{equation}

To separate the structural gain from elementary real-axis positivity, note that combining Theorem~\ref{thm:parabola_h1}'s two-line estimates $h(x) \ge 0$ on $(0, 1)$ and $|\ta_{2n}| \le 1$ already implies
\begin{equation}
  0 \;\le\; c_s^2 + \ta_4 x + \frac{x^2}{1-x}
  \quad \Longrightarrow \quad
  \ta_4 \;\ge\; -(2c_s + c_s^2)
  \label{eq:elem_positivity}
\end{equation}
(minimizing at $x = \frac{c_s}{1+c_s}$). At the benchmark $c_s = 0.021$ (Planck 2018 95\%~CL lower limit under linear dispersion~\cite{Planck2018IX}), the elementary bound~\eqref{eq:elem_positivity} already tightens $\tR_{\max}|\tal_4|^{1/2}$ by $4.85\times$ relative to CMM Eq.~(2.73), while our exact extremal theorem sharpens the leading coefficient from $2$ to $C_0 \approx 1.5749$, contributing a further $1.13\times$ tightening (lowering the radius ceiling by $11.3\%$; the elementary ceiling is $12.8\%$ larger) for a total ratio of $5.47\times$ ($7.95\times$ at $c_s = 0.01$; Table~\ref{tab:uv_tightening}). Two further calibrations are important: first, for $\tal_4 < 0$ and small $c_s$, the truncated dispersion $c_s^2 k^2 - |\tal_4| k^4$ already turns unstable at the naive truncation scale $k_0 \equiv c_s/|\tal_4|^{1/2}$, whereas~\eqref{eq:collapse_neg} gives $\tR_{\max} = \sqrt{|A_{\min}(c_s)|/c_s^2}\,k_0 \sim 1.255\,k_0/\sqrt{c_s}$ ($\approx 8.70\,k_0$ at $c_s = 0.021$, and the extremizer $t V_\alpha^2$ itself vanishes at real momentum $k \sim \sqrt{c_s}\tR$), so the analyticity bound sits parametrically above $k_0$ where higher-order terms must already intervene; second, as $c_s \to 1^-$, $A_{\min}(c_s) \to -6(1-c_s)$ and $A_{\max}(c_s) \to 2(1-c_s)$ coincide at leading order with~\cite{CMM2026} Eq.~(2.73). The main structural conclusion for $\tal_4 < 0$ is therefore that enlarging the domain from single-valued $\omega(k)$ to analytic $\omega^2(k)$ with branched roots provides zero relaxation of the optimal admissible radius bound ($\tR_{\max}^{\mathrm{opt}} \equiv R_{\max}^{\mathrm{opt}}$), even though individual negative-$\tal_4$ dispersions can still have $R \ll \tR$ (for instance $f_c(t) = \frac{1}{2}t V_{\alpha_c}(t)^2 + \frac{1}{18}t^3 \in \Fom^{(0)}(c)$, with $\alpha_c$ solving $c_s(\alpha_c) = \sqrt{2}\,c$, has $\ta_4 < 0$ and $R/\tR = \Theta(\sqrt{c})$). For the standard-sign $\bar{M}^2 > 0$ ($\tal_4 > 0$) sector (such as the $c_s \to 0$ ghost-inflation regime~\cite{Arkani-Hamed:2003juy}), $\tR_{\max}|\tal_4|^{1/2} = \sqrt{A_{\max}(c_s)} \to \frac{8}{3\pi} \approx 0.8488$ remains $O(1)$ while the odd single-valued radius bound obeys $R_{\max} \to 0$ as $c_s \downarrow 0$ (a $1.18\times$ tightening over CMM); note that at \emph{exactly} $c_s = 0$, an even single-valued dispersion $\omega(k) = U_0(k^2) \in \Fsingle$ is allowed and attains the nonzero ceiling $\ta_4 = \frac{64}{9\pi^2}$, producing a parity discontinuity in the single-valued comparison at $c_s = 0$.

\begin{table}[htbp]
\centering
\caption{Maximum causal-analytic radius $\tR_{\max}|\tal_4|^{1/2} = \sqrt{|A_\pm(c_s)|}$ comparing~\cite{CMM2026} Eq.~(2.73), the combined CMM + elementary positivity floor $\max\bigl(-(2c_s + c_s^2),\, -\min[3(1-c_s^2), 1]\bigr)$ from~\eqref{eq:elem_positivity}, and exact Theorems~\ref{thm:lower_a4}--\ref{thm:upper_a4}.}
\label{tab:uv_tightening}
\footnotesize\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
$c_s$ & CMM ($\tal_4 < 0$) & CMM + Elem. & \textbf{Exact ($\tal_4 < 0$)} & CMM / Exact & CMM ($\tal_4 > 0$) & \textbf{Exact ($\tal_4 > 0$)} \\
\midrule
$0.010$ & $1.00000$ & $0.14177$ & $\mathbf{0.12577}$ & $7.95\times$ & $0.99995$ & $\mathbf{0.84880}$ \\
$0.021$ (Bench.) & $1.00000$ & $0.20601$ & $\mathbf{0.18267}$ & $5.47\times$ & $0.99978$ & $\mathbf{0.84872}$ \\
$0.050$ & $1.00000$ & $0.32016$ & $\mathbf{0.28338}$ & $3.53\times$ & $0.99875$ & $\mathbf{0.84824}$ \\
$0.100$ & $1.00000$ & $0.45826$ & $\mathbf{0.40372}$ & $2.48\times$ & $0.99499$ & $\mathbf{0.84644}$ \\
$0.250$ & $1.00000$ & $0.75000$ & $\mathbf{0.64267}$ & $1.56\times$ & $0.96825$ & $\mathbf{0.83309}$ \\
$0.500$ & $1.00000$ & $1.00000$ & $\mathbf{0.86361}$ & $1.16\times$ & $0.86603$ & $\mathbf{0.77329}$ \\
$0.637$ ($2/\pi$) & $1.00000$ & $1.00000$ & $\mathbf{0.90032}$ & $1.11\times$ & $0.77118$ & $\mathbf{0.70773}$ \\
$0.900$ & $0.75498$ & $0.75498$ & $\mathbf{0.66318}$ & $1.14\times$ & $0.43589$ & $\mathbf{0.42522}$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Gapped Analytic Test Family and \texorpdfstring{$U(1)$}{U(1)} Superfluid Radial Mode}

We benchmark Theorem~\ref{thm:gapped_cg2} against two concrete gapped dispersions:
\begin{enumerate}
  \item \emph{Shifted relativistic analytic test family:} The single-valued analytic test family $\omega_\pm(k) = m \pm (\sqrt{M^2 + k^2} - M)$ ($m, M > 0$) obeys $|\ImPart\omega_\pm(k)| = |\ImPart\sqrt{M^2+k^2}| \le |\ImPart k|$ on $|k| < M$, hence belongs to $\mathcal{S}(\mu) \subset \Fom(\mu)$ at certified radius $\tR = M$ (with genuine branch points of $\omega_\pm^2$ at $k = \pm iM$ except at $m = M$ on the $+$ branch, where $\omega_+^2 = M^2 + k^2$ is entire). We emphasize that this is an \emph{analytic test family}, not a demonstrated stable local physical model (in particular, the signed $-$ branch crosses zero and turns negative at real momentum). In dimensionless variables $\mu = m/M$ and $c_g^2 = \pm\mu$, the $-$ branch attains $|c_g^2|/|C_g^{\min}(\mu)| = \frac{3\pi}{16} \approx 58.9\%$ for all $\mu > 0$, while the $+$ branch approaches the same $58.9\%$ ratio as $\mu \to \infty$, confirming that the linear-in-$\mu$ scaling of Theorem~\ref{thm:gapped_cg2} is parametrically tight within $\Fom(\mu)$.
  \item \emph{$U(1)$ superfluid radial mode (\cite{CMM2026}, App.~E):} At tree level in a relativistic $U(1)$ superfluid at finite chemical potential, mixing between the gapped radial mode and the phonon produces a quadratic equation in $\omega^2$ whose radial branch has $c_g^2 = 2 - c_s^2 \in [1, 2]$ and $\mu = m/\tR = 2\sqrt{c_g^2 - 1}$, where $\tR$ is set by the complex-momentum level-crossing branch points of the two modes (analogous to the complex-momentum collisions governing hydrodynamic convergence radii~\cite{Withers:2018srf,Grozdanov:2019kge}). At $c_s = 0$ ($c_g^2 = 2, \mu = 2$), the radial mode sits at $2.0 / C_g^{\max}(2) \approx 58.7\%$ of our ceiling (versus $40\%$ of CMM's bound). More generally, for an arbitrary dispersion in $\Fom(\mu)$ with $c_g^2 = 2$, inverting $C_g^{\max}(\mu) \ge 2$ requires $\mu \ge 1.121575$ (versus CMM's $\mu \ge 1.000$). At loop level, decay of the radial mode into two phonons introduces dissipation ($\ImPart\omega < 0$), restricting direct applicability to the weakly coupled tree-level regime.
\end{enumerate}

\subsection{Scope Limitations: \texorpdfstring{$R_C < R_T$}{RC < RT} and Non-Stationary Backgrounds}

Two physical limitations merit explicit emphasis. First, because the gapped upper extremizer satisfies $R_C(f_+^{\mathrm{gap}}) = 1 < R_T(f_+^{\mathrm{gap}})$, a reversed coefficient inequality constrains the \emph{largest independently justified causal-analytic disc radius} $\tR$ on which~\eqref{eq:mc_omega} holds---it cannot generically be equated with the nearest Taylor singularity of $\omega^2(k)$ or the mass threshold of new UV states without additional model-dependent assumptions. Moreover, if an extremizer's analytically continued pole remained an isolated retarded singularity on the physical sheet throughout its larger Taylor disc $|t| < R_T$, violating~\eqref{eq:mc_omega} on $1 < |t| < R_T$ would obstruct its physical realization as a causal single-branch Green function.

Second, our theorems assume a \emph{stationary, non-dissipative, single-branch} holomorphic dispersion on a full complex disc centered at $k = 0$. In an expanding FLRW spacetime, a minimally coupled scalar obeys $\ddot{\phi}_k + 3H\dot{\phi}_k + (c_s^2 k^2/a^2 + m^2)\phi_k = 0$, where rescaling $\chi_k = a^{3/2}\phi_k$ shifts the effective mass-squared by $-\frac{9}{4}H^2 - \frac{3}{2}\dot{H}$, whereas conformal-time rescaling $v_k = a\phi_k$ yields $-a''/a = -a^2(2H^2 + \dot{H})$. Because this $O(H^2)$ shift depends on field variable and time slicing, and Hubble expansion breaks time-translation invariance outright, an expanding-universe Hubble term is \emph{not} a stationary rest-frame mass gap and cannot be substituted into Theorem~\ref{thm:gapped_a4}. Likewise, a sub-Hubble WKB approximation ($\omega, k_{\mathrm{phys}} \gg H$) excludes $k = 0$ and does not automatically furnish a holomorphic continuation on a disc centered at the origin; whether stationary gapless bounds survive in curved cosmological spacetimes requires a separate analysis beyond the stationary decoupling limit.

% ==============================================================================
\section{Conclusions}
\label{sec:conclusions}

We have determined sharp Taylor-coefficient bounds for normalized analytic squared dispersion relations $f(t) = \tR^{-2}\omega^2(\tR\sqrt{t}) \in \Fom(\mu)$ (with $\ta_{2n} \equiv \tal_{2n}\tR^{2n-2}$) obeying the necessary dispersion-level microcausality inequality $|\ImPart\omega(k)| \le |\ImPart k|$ when $\omega(k)$ may carry square-root branch points inside $|k| < \tR$. Using meromorphic Hardy-space support certificates, classical Cauchy-transform zero classification via the Joukowski map, and low-order self-inversive extremal constructions $t^\ell Q W^2$ ($\ell \in \{0, 1\}$, $\deg P \le 2$), we obtained: (i)~the all-order universal gapless lower bound $\ta_{2n} \ge -\frac{8}{\pi^2}$ for every integer $n \ge 2$, uniquely attained by $\omega_n(k) = \frac{2}{\pi}\frac{1-k^2}{k}\arctan(k^n) \in \Fsingle$; (ii)~the sharp gapless quartic envelope $A_{\min/\max}(c_s)$, global line $\ta_4 \le \frac{64}{9\pi^2} - \frac{2}{5}c_s^2$, and strict separation $\Fom(0) \supsetneq \overline{\conv}(\mathcal{S}(0))$; (iii)~the complete joint gapless $(\ta_4, \ta_6)$ coefficient bodies at every $c_s \in [0, 1]$, their exact corner-to-interior transitions, and the sharp universal interval $-\frac{8}{\pi^2} \le \ta_6 \le 0.804952\dots$; and (iv)~the sharp gapped kinetic-slope window $-\frac{16}{3\pi}\mu \le c_g^2 \le C_g^{\max}(\mu)$, the global gapped quartic plane $\ta_4 \le \frac{64}{9\pi^2} - \frac{2}{5}c_g^2 + \frac{192}{175}\mu^2$, and the small-$\mu$ depressed-cubic pinch law.

Two structural findings stand out. First, across the entire gapless lower hierarchy ($\ta_{2n} \ge -\frac{8}{\pi^2}$ for all $n \ge 2$ and $A_{\min}(c_s) \equiv 2c_s a_3^{\min}(c_s)$), at both endpoints of the universal $\ta_6$ interval, and on the gapped lower slope ($C_g^{\min}(\mu) = -\frac{16}{3\pi}\mu$), the sharp bounds remain attained within the single-valued subclass $\mathcal{S}(\mu)$, whereas branched roots strictly enlarge the leading upper envelopes and generate additional exposed portions of the interior 2D boundaries (while the double-root locus $\xi = 2\sqrt{q} \in \Omega_{\mathrm{top}}$, where $P(t) = (t+\sqrt{q})^2$ makes $Q_{\xi,q}$ a perfect square, lies inside $\mathcal{S}(0)$ and is crossed by every fixed-$c_s$ top arc, with the analogous locus occurring in the gapped quartic upper family). Second, the gapped upper extremizer exhibits $R_C = 1 < R_T$, demonstrating within the analytic class itself that maximal causal-analytic radii and Taylor convergence radii can separate even at optimality. Two natural open problems remain: establishing a general variational characterization of exposed extremizers and universal upper ceilings $\sup_{\Fom(0)} \ta_{2n}$ at arbitrary coefficient order $n \ge 4$, and determining whether any of the new branched extremizers can be approximated by poles of globally microcausal, unitary local theories satisfying full Green-function positivity~\cite{CLSZ2025,GDN2023}.

\paragraph{Provenance and verification availability.}
This manuscript, together with its proofs, numerical verifications, and auxiliary Lean~4 scripts, was produced with AI-assisted mathematical research workflows; cited arXiv identifiers were verified against primary records, numerical tables and dual identities are reproduced by the accompanying scripts, and all analytic proofs are presented in full for independent mathematical review. Supplementary files in the accompanying archive (\code{microcausality-inflation-v5}) provide: (i)~a zero-dependency Python~3 verification script (\code{verify.py}) checking numerical tables, dual contour identities, interior admissibility, the exact rational interval certificate for Theorem~\ref{thm:a6_universal}(2), and spot-checks of Theorem~\ref{thm:all_order_lower}; (ii)~50-digit \texttt{flint.arb}/\texttt{acb} interval enclosures (\code{certify_arb.py}); and (iii)~an auxiliary standalone Lean~4 (\texttt{v4.36.0}) package (\code{MicrocausalityBound}) that machine-checks pointwise parabolic inequalities, self-inversive boundary-modulus and Taylor-coefficient identities, residue-sign lemmas, conditional scalar dual-reduction steps, and rational arithmetic benchmark enclosures, indexed in \code{THEOREM_MAP.json}. All complex-analytic, Hardy-space, topological-coverage, and asymptotic theorems in Sections~\ref{sec:setup}--\ref{sec:gapped} and Appendix~\ref{app:benchmarks} are proved classically in this manuscript and are not formalized in Lean.

% ==============================================================================
\appendix
\section{Luminal Asymptotics, Benchmark~B, Gapped Pinch Proof, and Certified Constants}
\label{app:benchmarks}

\subsection{Luminal Asymptotics and Closed-Form Benchmark~B}

For $A_{\min}(c_s)$ as $\delta \equiv 1 - c_s \downarrow 0$, inverting $\frac{\alpha^3}{6} - \frac{\alpha^5}{120} + O(\alpha^7) = \frac{\pi}{2}\delta$ gives $\alpha = y + \frac{y^3}{60} + O(y^5)$ ($y = (3\pi\delta)^{1/3}$), yielding $\sin\alpha(1-\cos\alpha) = \frac{3\pi}{2}\delta - \frac{1}{10}(3\pi\delta)^{5/3} + O(\delta^{7/3})$ and~\eqref{eq:Amin_cs1}. For Benchmark~B ($\gamma = \pi/3$, $b = 1/3$, $m_b = 3/4$, $\cot\gamma = 1/\sqrt{3}$), Eq.~\eqref{eq:upper_param} gives $c_s = \frac{8}{9} - \frac{2\sqrt{3}}{3\pi} \approx 0.5213362919$, and~\eqref{eq:Amax_def} simplifies via $\frac{2\sqrt{3}}{3\pi} = \frac{8}{9} - c_s$ to $A_{\max}(c_s) = 4c_s(\frac{8}{9} - c_s) - \frac{2}{3}c_s^2 = c_s(\frac{32}{9} - \frac{14}{3}c_s) \approx 0.5852796791$.

\subsection{Proof of the Gapped Quartic Pinch Law (Theorem~\ref{thm:gapped_a4}(3))}
\label{app:gapped_asymptotics}

Let $\mu \to 0^+$ with $c_g^2 = 0$ (or $c_g \to 0^+$ at fixed $\eta = \mu/c_g^{3/2} > 0$). For $b \in (0, 1)$, introduce the positive measure $d\nu_b(x) \equiv \frac{1-x}{\sqrt{D_b(x)}}\,d\rho(x)$ on $(-1, 1)$ and write $a = \cos\alpha$. Expanding $\frac{1+t}{P_t(x)} = 1 + (1+2x)t + O(t^2)$ gives
\[
  v_0 = \int_{-1}^1 \sgn(a - x)\,d\nu_b(x), \qquad
  v_1(b, a) = \int_{-1}^1 (1 + 2x)\sgn(a - x)\,d\nu_b(x).
\]
Because $(1-x)/\sqrt{D_b(x)}$ is strictly decreasing on $(-1, 1)$, the unique median $a_*(b) \in (-1, 0)$ of $d\nu_b$ minimizes $I_b(c) \equiv \int_{-1}^1 |x - c|\,d\nu_b(x)$ and satisfies $v_1(b, a_*(b)) = -2 I_b(a_*(b)) < 0$, which is continuous on $(0, 1)$. As $b \uparrow 1^-$, median minimality gives $I_b(a_*(b)) \le I_b(-1) = \langle \frac{1-x^2}{\sqrt{D_b(x)}} \rangle$, whose integrand obeys $\frac{1-x^2}{\sqrt{D_b(x)}} \le \frac{(1-x)\sqrt{1+x}}{\sqrt{2b}}$ and therefore converges by dominated convergence to $\langle (1-x)\sqrt{(1+x)/2} \rangle = \frac{4}{3\pi}$; conversely, since $a_*(b) \to -1$, Fatou's lemma yields $\liminf_{b\uparrow 1^-} I_b(a_*(b)) \ge \langle (1-x)\sqrt{(1+x)/2} \rangle = \frac{4}{3\pi}$, proving $v_1(b, a_*(b)) = -2 I_b(a_*(b)) \to -\frac{8}{3\pi} < 0$. Hence for every $\epsilon \in (0, 1)$, $c_\epsilon \equiv -\sup_{b \in [\epsilon, 1)} v_1(b, a_*(b)) > 0$. Moreover, since $v_0 > 0$ implies $a > a_*(b)$ and $2\int_{a_*(b)}^a d\nu_b(x) = v_0$ while $|1 + 2x| \le 3$, we have the \emph{uniform} signed-mass bound
\begin{equation}
  \bigl|v_1(b, a) - v_1(b, a_*(b))\bigr| \;=\; 2\left|\int_{a_*(b)}^a (1 + 2x)\,d\nu_b(x)\right| \;\le\; 3v_0
  \qquad \forall b \in (0, 1).
  \label{eq:unif_v1_bound}
\end{equation}
Suppose $b \ge \epsilon > 0$ along a subsequence: then $v_0 = \mu/\sqrt{b} \le \mu/\sqrt{\epsilon} \to 0^+$, so~\eqref{eq:unif_v1_bound} gives $v_1(b, a) \le -c_\epsilon + 3v_0 \le -c_\epsilon/2$ for small $\mu$, making $c_g^2 = (1+b^2)v_0^2 + 2bv_0 v_1 \le 2v_0^2 - \epsilon c_\epsilon v_0 < 0$, contradicting $c_g^2 \ge 0$. Thus $b \to 0^+$. Once $b \le \frac{1}{2}$, $\int d\nu_b \le \langle \frac{1-x}{1-b} \rangle \le 2$ gives $|v_1| \le 3\int d\nu_b \le 6$ uniformly; hence $c_g^2 = (1+b^2)v_0^2 + 2bv_0 v_1 \ge v_0^2 - 12 b v_0$ forces $v_0 \to 0^+$ as $c_g^2 \to 0, b \to 0^+$, and~\eqref{eq:gapped_lower_compat} forces $\alpha \to \alpha_0$. Near $(0, \alpha_0)$, the moments are $C^\infty$ with $\partial_\alpha v_0|_{(0,\alpha_0)} = -\frac{2}{\pi}(1-\cos\alpha_0) \neq 0$, so the implicit function theorem gives $\alpha - \alpha_0 = O(v_0 + b)$, $v_1 = -\frac{C_0}{2} + O(v_0 + b)$ (in particular $v_1 < 0$ for small $b, v_0$), and $v_2 = O(1)$. At $c_g^2 = 0$, $(1+b^2)v_0^2 + 2bv_0 v_1 = 0$ gives $b = \frac{v_0}{C_0} + O(v_0^2)$, $\mu^2 = b v_0^2 \implies v_0 = C_0^{1/3}\mu^{2/3} + O(\mu^{4/3})$, and~\eqref{eq:gapped_lower_coeffs} yields~\eqref{eq:mu_two_thirds}. For fixed $\eta > 0$, set $v_0 = c_g Y$ ($Y > 0$): since $v_1 \to -\frac{C_0}{2} < 0$, once $c_g$ is small we have $v_1 < 0$ and hence $c_g^2 = (1+b^2)v_0^2 + 2bv_0 v_1 \le (1+b^2)v_0^2$, forcing $Y \ge 1/\sqrt{2}$ (and $b = \eta^2 c_g/Y^2 = O_\eta(c_g)$), while $|v_1| \le 6$ (once $b \le \frac{1}{2}$) in $Y^3 - Y \le (1+b^2)Y^3 - Y = -2\eta^2 v_1 \le 12\eta^2$ bounds $Y = O_\eta(1)$ above. Consequently $v_0 = O_\eta(c_g)$, $v_1 = -\frac{C_0}{2} + O_\eta(c_g)$, and $(1+b^2)Y^3 - Y = C_0\eta^2 + O_\eta(c_g)$. Since $3Y^2 - 1 > 0$ at the unique positive root $Y(\eta) > 1$, the implicit function theorem gives $Y = Y(\eta) + O_\eta(c_g)$. Substituting $v_0 = c_g Y(\eta) + O_\eta(c_g^2)$, $b = \frac{\eta^2 c_g}{Y(\eta)^2} + O_\eta(c_g^2)$, and $v_1 = -\frac{C_0}{2} + O_\eta(c_g)$ into $\ta_4 = 2v_0 v_1 + b v_1^2 + O_\eta(c_g^2)$ and using $C_0\eta^2 = Y(\eta)^3 - Y(\eta)$ yields~\eqref{eq:depressed_cubic}.

\subsection{Summary of Theorem Constants}

Table~\ref{tab:arb_constants} lists the principal numerical constants appearing in Theorems~\ref{thm:all_order_lower}--\ref{thm:gapped_a4} to twelve decimal places (computed via 50-digit \texttt{flint.arb}/\texttt{acb} interval arithmetic using native elliptic integrals and intermediate-value-theorem sign checks in the companion archive, where full 22-decimal-place outward-rounded brackets are distributed).

\begin{table}[htbp]
\centering
\caption{Principal constants of Theorems~\ref{thm:all_order_lower}--\ref{thm:gapped_a4} (12-digit values; full 22-digit outward-rounded \texttt{flint.arb}/\texttt{acb} brackets are distributed in the companion archive).}
\label{tab:arb_constants}
\footnotesize\setlength{\tabcolsep}{6pt}
\begin{tabular}{@{}llr@{}}
\toprule
\textbf{Constant} & \textbf{Defining Relation} & \textbf{Value (12 dps)} \\
\midrule
Gapless global min speed $c_{s,4}^*$ & $2/\pi$ & $0.636619772368$ \\
All-order universal floor $\ta_{2n}^{\min}$ ($n \ge 2$) & $-8/\pi^2 = -p_{\mathrm{R}}'(0)$ & $-0.810569469139$ \\
Gapless universal ceiling $A_{\max}(0)$ & $64/(9\pi^2)$ & $0.720506194790$ \\
Small-$c_s$ Kepler angle $\alpha_0$ & $\alpha_0 - \sin\alpha_0 = \pi/2$ & $2.309881460010$ \\
Small-$c_s$ pinch slope $C_0$ & $\frac{4}{\pi}\sin\alpha_0(1-\cos\alpha_0)$ & $1.574923175512$ \\
Dichotomy tangency $c_T$ & $c_T a_3^{\max} - c_T^2(a_3^{\max})' = \frac{64}{9\pi^2}$ & $0.745340274747$ \\
Top transition $c_{\mathrm{top}}^{\mathrm{crit}}$ & $\sigma_{\mathrm{top}}(c_{\mathrm{top}}^{\mathrm{crit}}) = 0$ & $0.244255083640$ \\
Bottom transition $c_{\mathrm{bot}}^{\mathrm{crit}}$ & $2\cos\alpha - 1 + v_1/c_s = 0$ & $0.921382000188$ \\
Universal $\ta_6$ max speed $c_{s,6}^*$ & $F'(c_{s,6}^*) = 0$ on $(0, c_{\mathrm{top}}^{\mathrm{crit}})$ & $0.232630819189$ \\
Universal $\ta_6$ maximum $\ta_6^*$ & $v_1^2 + 2 c_{s,6}^* v_2$ & $0.804952415245$ \\
Corner dual margin $\tau_* - x_s$ & $-\frac{1}{2}(1+2\cos\alpha^*+v_1/c_{s,6}^*) - \frac{s+s^{-1}}{2}$ & $0.024083465433$ \\
Gapped lower slope & $16/(3\pi)$ & $1.697652726314$ \\
Large-$\mu$ excess prefactor & $64/(\pi e^2)$ & $2.757027750637$ \\
Depressed-cubic $\mu^{2/3}$ coeff. & $-\frac{3}{4}C_0^{4/3}$ & $-1.374275366099$ \\
Gapped inversion $\mu_{\min}(2)$ & $C_g^{\max}(\mu_{\min}) = 2$ & $1.121574766710$ \\
\bottomrule
\end{tabular}
\end{table}

% ==============================================================================

\end{document}